\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Below Critical Mass, the 3D Quartic Quantum Field Allows Only Two Locally Normal Pure Phases},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Two pure phases of the 3D quartic field]{Below Critical Mass, the 3D Quartic Quantum Field Allows Only Two Locally Normal Pure Phases}
\author{Dave Goel}
\subjclass[2020]{Primary 81T08; Secondary 82B26, 60K35, 82B24}
\keywords{$\phi^4_3$ field, Gibbs states, pure phases, phase coexistence, translation invariance, Dobrushin states, reflection positivity, constructive quantum field theory}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\G}{\mathcal G}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25677890}{December 27, 2026, 07:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RNPXB.CGVZW}{mathpreprints.org/RNPXB.CGVZW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We study the locally normal Gibbs states of the three-dimensional continuum quartic field ($\phi^4_3$) at zero external field. These are the laws on all of space that satisfy the conditional equations of the model and are absolutely continuous, in every bounded region, with respect to the law on a large torus. For every positive coupling and every renormalized mass below the critical mass, we prove that each such state is a unique mixture of the two known ordered phases. Hence there are no other pure phases in this class, and no state in it breaks translation symmetry, for example by an interface that stays at a fixed place. At every real mass we also give a quantitative bound in finite volume. Take a locally normal law on a ball of radius $H$ that satisfies the conditional equations on every strictly interior ball. A fixed translation then changes its restriction to a fixed concentric ball, in total variation, by at most a constant times $1/\sqrt{\log H}$ for all large $H$. The proof compares a reverse martingale on spheres with the decay of angular modes. A pressure comparison on two flat charts bounds the normalization cost by a constant times the surface area, and a two-copy moment estimate identifies the translation invariant states.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RNPXB.CGVZW}{mathpreprints.org/RNPXB.CGVZW} and \href{https://github.com/david44hello/paper_ordered_phases_quartic_field/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 07:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25677890}{doi:10.5281/zenodo.25677890} (latest \href{https://doi.org/10.5281/zenodo.25677889}{25677889}) \textperiodcentered{} \href{https://github.com/david44hello/paper_ordered_phases_quartic_field/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_ordered_phases_quartic_field/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

The $\phi^4_3$ field is a random distribution on $\R^3$, the Euclidean form of a scalar quantum field with a quartic self-interaction. At zero external field below the critical mass it has two ordered phases, with opposite means. Can distant boundary conditions keep these two phases separated by an interface at a fixed location? In the three-dimensional Ising model on a lattice they can, at low temperature, as Dobrushin \cite{D} proved. For the continuum field Barashkov and Gunaratnam
\cite[Section~1.5(ii)]{BG} raised the possibility of such states, which would break translation invariance. We study this question in the class
of locally normal Gibbs solutions of \cite{G}, which we define below. The spatial
translations here are continuous.

\begin{itemize}
\item Below critical mass the existence of two ordered phases
is known \cite[Theorem~7.1 and Proposition~8.1]{G}. We show that
these exhaust the extreme locally normal Gibbs states.
\item We bound the effect of translating the observation region
inside a finite ball, uniformly over the locally normal solutions
there. This estimate applies also at and above the critical mass,
where whole-space uniqueness was proved in \cite{G}.
\end{itemize}

\paragraph{Conventions.}
Fix $\lambda>0$, a renormalized mass $\mu\in\R$ and zero external
field. For lattice mesh $\epsilon=2^{-m}$, $m\ge1$ integral, use the infinite cubic
lattice covariance $C_\epsilon=(1-\Delta_\epsilon)^{-1}$ relative
to volume $\epsilon^3$ at each site. The Laplacian is the
nearest-neighbor difference Laplacian with factor $\epsilon^{-2}$.
At even integer side $H\ge2$ use the periodic density proportional
to the exponential of minus
\[
 \frac{\epsilon}{2}\sum_{i\sim j}(\phi_i-\phi_j)^2+
 \int\left(\lambda\phi_i^4+\frac{r_\epsilon}2\phi_i^2\right)di,
 \qquad
 r_\epsilon=1+\mu-12\lambda C_\epsilon(0)
          +96\lambda^2\int_{\epsilon\mathbb Z^3} C_\epsilon(z)^3\,dz ,
\]
counting each edge once. Lattice integrals include the volume
weight. As in \cite[(1.2)]{G}, $\mu_c$ is the infimum of the
masses for which the zero-field periodic susceptibility
$\epsilon^3\sum_i\E[\phi_0\phi_i]$ is bounded uniformly over all
even integer sides and all sufficiently small dyadic meshes.

We embed lattice fields by $X(\psi)=\epsilon^3\sum_i\phi_i\psi(i)$
and use the Borel sigma fields of $H^{-3}$ on tori and
$H^{-3}_{\rm loc}$ on open sets. For each sufficiently large power-of-two side use the continuum
torus law obtained by taking the mesh to zero. Local normality of
a field law on $\R^3$ means absolute continuity in each bounded
region relative to such a torus, where one coordinate chart of the torus contains the region
together with a neighborhood of positive width, the buffer. For every bounded $C^2$ domain the conditional
law of the field inside given its open exterior must be the
common kernel of \cite[Theorem~1.1]{G} evaluated at the boundary
trace, almost surely. The trace is recovered by one-sided smears, that is, by averages of the
field on one side of the boundary, taken ever closer to it.
Write $\G$ for these locally normal Gibbs states and $P^\pm$
for their greatest and least elements in stochastic order. Here $P$ lies below $Q$ if
$\E_P F\le\E_Q F$ for every bounded smooth function $F$ of finitely many smears with nonnegative
tests that has bounded first derivatives and is increasing in each smear, as in
\cite[Section~8]{G}. The set $\G$ is convex, and its extreme points are the
pure phases. By \cite[Theorem~7.1 and Proposition~8.1]{G}, $\mu_c$ is
finite, these elements exist at every mass, and at zero field
they have opposite nonzero means for $\mu<\mu_c$ and coincide
for $\mu\ge\mu_c$.

\begin{theorem}\label{main:theorem}
For every $\lambda>0$ and $\mu<\mu_c$ at zero field, every
$P\in\G$ has the form
\[
                   P=\alpha P^++(1-\alpha)P^-,
                   \qquad 0\le\alpha\le1 .
\]
The coefficient is unique. In particular every state in $\G$
is invariant under all Euclidean isometries.
\end{theorem}

By \cite[Proposition~5.1]{G} this covers all local weak limits as
$\epsilon\downarrow0$ from lattice boxes exhausting $\R^3$ in
physical coordinates, with arbitrary mixtures of admissible
boundary values, which means values bounded by $\epsilon^{-1}$ in absolute value.
The theorem imposes no geometric condition on those values.

\paragraph{Finite balls.}
Let $B_u$ be the open ball of radius $u$ about the origin.
Take any $\mu\in\R$. Suppose a law $P$ on $B_H$ is locally
normal on interior charts and satisfies the same conditional
equations for every ball compactly contained in $B_H$, using
the open exterior within $B_H$. By Theorem~\ref{qt:bound}
there are $C,r_0\ge1$ depending only on $\lambda,\mu$ such that
for every $r\ge r_0$, $h\in\R^3$, $s=r+|h|+1$ and $H\ge64s$,
\[
  \left\|P|_{B_r}-(\tau_h P)|_{B_r}\right\|_{\rm TV}
       \le \frac{C|h|}{\sqrt{\log(H/s)}}.
\]
Here $\tau_h$ translates the field by $h$ and total variation
is the supremum over events. The stronger variance estimate
\eqref{qt:gradient} controls derivatives of expectations.

\paragraph{Structure of the argument.}
The translation invariant case follows from a separated-pair
estimate of Zhao \cite{Z}. For the general case we use the laws
of the field on spheres. A translation that changes a Gibbs
state can be detected by small rotations about distant centers.
Smooth a bounded local test by averaging its translates and
rotations in a small neighborhood of the identity. If its
expectation changes to first order under a translation, we
can detect the change by rotating its conditional expectation
given the exterior of a distant sphere. This conditional
expectation is a function of the boundary trace. At each dyadic
scale $R$ we take spheres of radii between $2R$ and $3R$ about
one fixed center at distance $R$. The predictions form a reverse
martingale. Their mean square increments sum to at most the
drop of the prediction variance between the concentric balls
$B_R$ and $B_{4R}$ about the origin. Thus we can sum these
costs even as the centers change with the scale.

Put each prediction in the phase of a complex exponential.
The angular estimate bounds the expectation of the sine of a
phase change under rotation by the loss in a transfer between
nearby spheres. Its first-order term retains the derivative
of the expected test. Subtracting generators about two opposite
centers gives a translation derivative. Sections~\ref{sl:section}
and~\ref{qt:section} implement this step, first taking finer
partitions at fixed radius and then optimizing the phase factor.

The transfer estimate uses reflection in a meridian, following
the second-reflection idea of \cite[Section~VI]{JJM}.
The coefficients in radial coordinates depend on the radius,
so the normalization has to be estimated as well. We put two
copies of the annulus together, reversing their time directions.
A thermal estimate controls the traces with constant coefficients.
To compare them with the varying coefficients we pass to two
flat charts, preserving the local scalar terms of the pressure.
The fixed-volume argument uses a change of measure on scale paths
inspired by \cite[Section~32.7]{GMscale}. We estimate separately
the cost of the collars where the charts end. In the flat charts
a reflection estimate has the direction needed to bound the
varying loss. This step and the angular estimate use different
reflections.

\paragraph{The quantitative comparison.}
Here is a guide to the estimates over a large dyadic range.
The reference for observations on the annulus is obtained from
a cylinder with time $t=R\log(r/R)$ and spatial sphere of
radius $R$. An outward copy from $R$ to $5R$ and a reversed
copy give a time circle of length $T=2R\log5$. In these units
the quartic coefficient on the outward arc is $\lambda e^{t/R}$.
The mass correction must vary along with it. The reference on
this circle need not represent a physical Gibbs state globally.
On the observation annulus its limiting law must dominate each
physical law up to a factor $\exp(CR^2)$.

Write $Z[p]$ for the loop integral with this profile and
$Z[\alpha]$ for the integral on the same circle with parameters
fixed at a single dilation $\alpha$. Two bounds enter separately.
Theorem~\ref{fr:all} bounds the thermal correction for the
constant parameters. For the geometric bound, write $Z$ with
the free transfer trace included at every finite ring count.
We show that
\[
  \frac1T\int_0^T \log Z[p(s)]\,ds-\log Z[p]\le C R^2,
  \qquad p(s)=\exp(\min(s,T-s)/R),
\]
in the upper limit as the latitude subdivision becomes fine.
It is proved in Lemma~\ref{pr:change}. Estimating the two
extensive terms separately to order volume would lose a factor
of $R$. We instead identify the local subtractions, use flat
reflection on the two charts and cancel the leading term by
averaging over the dilation. The two bounds allow a quantitative
test even on a very fine partition of the annulus, since the
normalization cost is charged once for the entire interval.

We approximate the field on two families of graphs, one built from latitude
rings and one with exact cubic charts (Section~\ref{chart:section}).
All estimates on the comparison of the two graph families are
at fixed physical volume. For the angular argument one first
fixes the radius and the observation slabs. Time and longitude
can be made continuous at each fixed latitude subdivision.
We then send the number of latitude rings to infinity before
using the bounds uniform in the radius. No particular rate of
smooth trace approximation is required.

\paragraph{Relation to earlier work.}
The specification, the comparison of states on buffered charts, the greatest and least states, their distinctness below the critical mass and uniqueness at and above it are taken from \cite{G}. New here are the classification of all states below the critical mass, the comparison of a localized pair estimate with arbitrary translation invariant states, the angular transfer on varying annuli with a normalization cost of the order of the area, and the estimate in finite balls. The classification and the finite-ball translation bound concern the continuum limit and give no such conclusion at fixed lattice mesh. We do not know whether the rate $1/\sqrt{\log H}$ is optimal.

The proof builds on the following works. The separated-pair estimate for periodic states is Lemma~6 of Zhao \cite{Z}. Related methods for finite spin systems are developed in \cite[Section~2 and Appendices~B.2--B.3]{Z} and \cite[Section~4.3 and Lemma~8.4]{J}. The surface comparison in Lemma~\ref{lem:area} follows the approach of \cite[(6.2)]{G}, and conditioning on invariant events has a precedent in \cite[Section~7.5]{G}. The high-mass comparison in Section~\ref{hm:section} and the barrier in Lemma~\ref{fr:flux} have precedents in \cite[(B.4)]{Z} and \cite[Lemma~4.2]{G}. The continuation in the mass in Section~\ref{cov:section} is shared with \cite{GC}, which uses it at the critical mass. We give it in full. Euclidean symmetry at high mass comes from Peroni and Weber \cite{PW}, and covariance domination from Ding, Song and Sun \cite{DSS}. The reflection in a meridian follows Jaffe, J\"akel and Martinez \cite[Section~VI]{JJM}, who trace their argument to Heifets and Osipov \cite{HO}. The scale process, the comparison by a change of measure and the passage from a fixed scale to the limiting law follow the method of Gubinelli and Meyer, in \cite[Proposition~4.9]{GM} for the sine-Gordon model and in the lecture supplement \cite[Section~32.7]{GMscale}. Our stopped polynomial approximation also keeps the scalar terms that are needed to recover the logarithm of the normalization.

\paragraph{Guide to the proof.}
Sections~\ref{cov:section} and~\ref{ti:section} treat covariance
and invariant states. The quantitative argument can be read first
in Sections~\ref{sl:section} and~\ref{qt:section}, taking the
observation law of Lemma~\ref{match:bulk} and the transfer of
Theorem~\ref{pr:paired} as inputs. To prove these inputs we
establish the thermal bound in Sections~\ref{fr:section}--\ref{rl:section},
compare regularizations in Sections~\ref{fp:section}--\ref{match:section}
and estimate the pressure differences in
Sections~\ref{tr:section}--\ref{fpres:section}.
Sections~\ref{tw:section} and~\ref{pr:section} give the angular
decay and the normalization of the paired transfer.
\section{Euclidean covariance of the conditional laws}\label{cov:section}

We use the quartic field in the notation of \cite[Section 1]{G}, with
fixed coupling $\lambda>0$, zero external field and variable real
renormalized mass $\mu$. An isometry $g$ of $\mathbb R^3$ acts on
fields by $(gX)(f)=X(f\circ g)$. On boundary distributions it acts by
the analogous change of surface tests.

\begin{lemma}\label{cov:lemma}
For each $\mu$, bounded $C^2$ domain $D$ and Euclidean isometry $g$,
the local reference laws on buffered charts are equivalent after
transport by $g$. For the common conditional kernels of
\cite[Proposition 5.1]{G},
\[
 K_{\mu,gD}(gs,\cdot)=g_*K_{\mu,D}(s,\cdot)
\]
for almost every trace $s$ on $\partial D$ under the reference law.
Thus $g$ carries the locally normal Gibbs states bijectively onto
themselves and fixes the greatest and least states.
\end{lemma}

\begin{proof}
Choose a torus of sufficiently large power-of-two side with charts
containing both domains and buffers. Write $T_\mu$ for its continuum
law. Fix $b>\mu_c(\lambda)$. Under the lattice torus law at $b$
take the atomic field $X_a$ and the random variable
$Q_a=\int(\phi_x^2-c_a)\,dx$ of \cite[proof of Proposition 3.2]{G}.
For every $A>0$,
\[
 \sup_a \mathbb E_b\exp(A|Q_a|)<\infty .
\]
Indeed, the logarithmic derivative in $u$ of
$\mathbb E_b\exp((b-u)Q_a/2)$ is $-\mathbb E_u Q_a/2$,
bounded on real compact intervals by \cite[Lemma 3.1]{G}.
Use $u=b\pm2A$. By tightness take a joint subsequential limit $J$
of $(X_a,Q_a)$, with coordinates $(X,Q)$. Uniform integrability,
the lattice change of mass, and convergence at each mass in
\cite[Proposition 3.2]{G} give
\[
 T_\mu(F)=
 \frac{\int F(X)\exp((b-\mu)Q/2)\,dJ}{\int\exp((b-\mu)Q/2)\,dJ}.
\]
Testing first on bounded continuous functions identifies the laws,
so the formula holds for bounded Borel tests. In particular all these
torus laws are equivalent. We do not need $Q$ to be a function of $X$.

For $\mu>\mu_c(\lambda)$, the infinite-volume law of
Peroni and Weber \cite[Theorems 1.1 and 1.10(i)]{PW} is Euclidean
invariant. Their coupling and mass are $4\lambda$ and $1+\mu$
as in \cite[proof of Proposition 3.2]{G}. The law is a local limit
of expanding tori. In particular, \cite[(1.19)--(1.20)]{PW}
identify the limits of the extended and atomic tests, first at
fixed sufficiently large side and then on expanding tori.
By \cite[Proposition 5.1 and (5.1)]{G} it uses
the common conditional kernels and is equivalent to $T_\mu$ on
each buffered chart. This proves local equivalence after transport
at $b$, hence at every mass by the preceding formula. The comparison
in \cite[(5.1)]{G} also allows different enclosing reference tori.

Use countably many determining trace coordinates as in
\cite[Lemma 3.3]{G} and transport their tests to the image surface.
The one-sided approximations using radial mollifiers commute with $g$.
Their limits in probability therefore agree after transport, by local
equivalence. A measurable version of the trace $S$ chosen at $b$ works
at every mass. Let $J_s$ denote the conditional law under $J$ given
$S=s$. Almost surely $J_s$ integrates $\exp(n|Q|)$ for every positive
integer $n$. Thus for any bounded interior test $F$,
\[
 A_D(z,s,F)=\int F(X|_D)\exp((b-z)Q/2)\,dJ_s
\]
is entire in $z$. At each real $\mu$ the ratio
$A_D(\mu,s,F)/A_D(\mu,s,1)$ represents $K_{\mu,D}F(s)$
by disintegration. Its denominator is positive. Use the corresponding
representation on $gD$.

Take a sequence of distinct masses above the threshold tending to $b$.
At each of them the invariant infinite-volume law identifies the two
ratios after transport. By equivalence this is true for almost every
base trace. Intersect the full sets for this sequence and a countable
determining class of interior tests. Cross-multiplication and the
identity theorem give the equality at every real mass, proving the
claim about kernels.

For a locally normal state local equivalence gives local normality of
its image. Transport the conditional equation for $D$ to $gD$ using
the kernel identity, then apply the inverse isometry for bijectivity.
The exceptional set can depend on $D$ and $g$. Since isometries preserve
nonnegative tests, they preserve the stochastic order of
\cite[Section 8]{G} and fix its greatest and least elements.
\end{proof}
\section{Translation invariant states}\label{ti:section}
Use the conventions of Goel~\cite{G} for the field on $\R^3$ with
quartic coefficient $\lambda>0$, renormalized mass $\mu$ and zero field.
Write $\G$ for the locally normal Gibbs states of that specification, also called DLR
states, and
$P^\pm$ for its greatest and least states. The term \emph{translation
invariant} refers to all translations of $\R^3$.
\begin{theorem}\label{ti:theorem}
For every real $\mu$ the translation invariant members of $\G$ are
precisely $tP^++(1-t)P^-$, $0\le t\le1$. Here $P^+=P^-$ for
$\mu\ge\mu_c$ by \cite[Theorem~7.1]{G}.
\end{theorem}
By \cite[Theorem 7.1]{G} only $\mu<\mu_c$ requires proof.
The main input is the separated marks estimate of
Zhao~\cite[Lemma 6]{Z}. Restricting both marks to an inner cube preserves
its moment bound. This allows a direct comparison with any two infinite
volume states, without identifying the limits of periodic measures.

\begin{lemma}[Surface comparison]\label{lem:area}
Let $T_L$ denote the continuum periodic law on the torus of side $L$,
a sufficiently large power of two. In a centered chart set
$D_L=(-L/4,L/4)^3$. For all $P\in\G$, on the field in $D_L$,
\[
 e^{-CL^2}T_L\ \le\ P\ \le\ e^{CL^2}T_L ,
\]
where $C$ is independent of $P,L$. In particular the relative entropy
of any two states restricted to a ball of radius $r\ge1$ is at most
$C' r^2$, uniformly in the center.
\end{lemma}
\begin{proof}
Use \cite[Proposition 5.1]{G} to realize $P$ by box limits.
At fixed $L$ and mesh $a$ condition both the enclosing box and the
lattice torus on the nearest exterior neighbors of $(-3L/8,3L/8)^3$.
For either law, the probability that any of these values lies outside
$[-1/a,1/a]$ tends to zero by \cite[Lemma 2.1]{G}. On the remaining
data cutting all spins in this intermediate cube to the same interval
costs $o(1)$ in total variation uniformly in those data, by the same
lemma. The resulting laws are mixtures of conditionals of the cut
torus by locality. Compare the inner boundary layer of $D_L$ under
any two such conditionals using \cite[Proposition 2.2]{G}, with $V$
the exterior neighbors just fixed. The layer consists of sites within
$D_L$ adjacent to its complement. It has a cover by $O(L^2)$ cubes of
fixed side $1/4$ uniformly in the fine mesh, separated from $V$ by at
least $1/4$. Thus both density ratios are at most $e^{CL^2}$. Given
this layer the laws farther inside coincide, so the bounds hold on
$D_L$, also after mixing. Remove the cuts and the exceptional data
at fixed $L$, pass to the limit on bounded nonnegative continuous
cylinders by \cite[Proposition 3.2]{G}, then to Borel sets by
determination on finite projections. For the entropy claim translate
the states and take a common $L$ comparable with $r$, with the ball in
the inner cube.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ti:theorem}]
\emph{The periodic input.}
From now on let $\mu<\mu_c$. Fix a power of two $R\ge1$ and
let $L$ tend to infinity through powers of two. For each $L>64R$
we first take the dyadic mesh $a$ to zero. With $g=4\lambda$ in
\cite{Z}, the bare mass is $b=1+\mu+a_a(1)$ in the notation of
\cite[(3.2)]{Z}, where the subscript denotes mesh. By \cite[(6.1)]{Z},
$|b-a_a^N(1)|$ is bounded independently of $L,a$, with $N=L^3$.
The mass identification in \cite[Section 7]{G} gives
$b_c(a)-1-a_a(1)\to\mu_c$, where $b_c(a)$ is the critical bare mass of the
infinite lattice at mesh $a$. Hence the spatial mean has second moment
bounded below by a fixed positive constant by \cite[(3.1)]{Z}, for
all large $L$ and then sufficiently fine meshes depending on $L$.
The divisibility condition of \cite[Proposition 5]{Z} holds since
$L/a$ is a multiple of $L$.

Partition the torus into cubes of side $R$ aligned with $D_L$.
Write $B$ for averaging on these cubes and $\tau$ for translation
by $3Re_1$. Set $K=B(\tau+\tau^*)B/2$.
For two independent zero-field periodic lattice fields $X,Y$, put
$U=(X+Y)/\sqrt2$ and $V=(X-Y)/\sqrt2$. Use lattice volume $a^3$ per
site throughout. For any $\gamma>0$, \cite[Lemma 6, (5.1)]{Z} gives
a $\theta>0$ depending on $R,\gamma$ and the fixed parameters, such that
\[
 \|\langle U,KV\rangle\|_{p}\le \gamma L^3,
 \qquad 2\le p\le\theta L^3,\quad p\ \text{even}.
 \tag{T1}\label{ti:moment}
\]
The side called $l$ there is exactly $R$ on this sequence.

\par\smallskip\noindent\emph{Localizing both marks.}
The same inequality holds with any kernel $0\le K'\le K$ entrywise.
Indeed every mixed monomial in $U,V$ has nonnegative expectation.
In these coordinates the single-site weight is even separately in
$U_x,V_x$. The remaining factors are
$\exp(a U_xU_y+a V_xV_y)$ over edges. Expanding shows the assertion
by parity and positivity, with absolute integrability at fixed mesh
and volume from the quartic tails. Expanding the even power on the
left of \eqref{ti:moment} now proves the comparison.

Choose $0\le w\le1$ smooth with compact support in $(0,1)^3$ and
$c_w=\int w>0$. For a block $A=z+[0,R)^3$ set
$w_A(x)=w((x-z)/R)$ and $X_A=R^{-3}X(w_A)$, likewise for $Y$.
Keep only oriented pairs $(A,A')$ with $A'=A+3Re_1$ and both
blocks in the inner half cube (up to faces). Write $\mathcal P$ for
this set. In \eqref{ti:moment} take
\[
 K'(x,y)=\frac1{2R^3}\sum_{(A,A')\in\mathcal P}
 \big(w_A(x)w_{A'}(y)+w_{A'}(x)w_A(y)\big).
\]
Indeed $0\le K'\le K$. By symmetry the random variable is
\[
 W=\langle U,K' V\rangle
   =\frac{R^3}{2}\sum_{(A,A')\in\mathcal P}
       (X_A X_{A'}-Y_A Y_{A'}).
 \tag{T2}\label{ti:smear}
\]
This expression involves only smooth tests strictly inside $D_L$.
At each fixed $L,p$, weak convergence and lower semicontinuity for
$|W|^p$ yield $\|W\|_{L^p(T_L\otimes T_L)}\le\gamma L^3$.
No uniform convergence as $p$ increases is required.

\par\smallskip\noindent\emph{Comparison of states.}
For translation invariant $P,Q\in\G$, Lemma~\ref{lem:area} gives
\[
 |\E_{P\otimes Q} W|
 \le \|W\|_{L^p(P\otimes Q)}
 \le e^{2CL^2/p}\gamma L^3 .
\]
Take the largest even $p\le\theta L^3$. Each summand in \eqref{ti:smear} has
the same expectation. Since
$|\mathcal P|=(L/(2R)-3)(L/(2R))^2$, letting $L\to\infty$ then
$\gamma\downarrow0$ proves
\[
 \E_P X_A X_{A+3Re_1}=\E_Q X_A X_{A+3Re_1},\qquad A=[0,R)^3 .
 \tag{T3}\label{ti:pair}
\]

\par\smallskip\noindent\emph{Identifying the extremes.}
The translation invariant members form a compact convex set
by \cite[Proposition 8.1]{G}. An extreme point of this set is
ergodic for translations. Indeed an invariant event modulo null
sets is measurable in the completion of the exterior of each fixed
bounded domain. Approximate its indicator in $L^1$ by bounded local
functions and translate their supports outside the domain, preserving
the errors by invariance. Conditioning on such an event of intermediate
probability and its complement would give two translation invariant
locally normal DLR states, since the conditional equations persist for
each domain. This contradicts extremality.

For an ergodic $P$ write $\E_P X(f)=m_P\int f$, using translation
invariance of the mean distribution. At fixed compact support the
second moment of a smear is bounded by a constant times the squared
supremum norm by Lemma~\ref{lem:area}, \cite[Lemma 3.1]{G} and
integration of its locally integrable pair bound. Thus, as dyadic
$R\to\infty$, both block variables in \eqref{ti:pair} converge in $L^2(P)$ to
$c_w m_P$. To see this, first smooth $X$ by a fixed nonnegative
compactly supported smooth function of integral one. The error in
the normalized block variable is $O(1/R)$ in $L^2$, by a smooth
partition of unity on unit cubes, the preceding local bound translated
to each cube, and $\|\nabla w_A\|_\infty=O(1/R)$. For the smoothed
field this is the mean ergodic theorem for cube averages, followed
by approximation of $w$ by step functions on subcubes. Translation
invariance handles the moving second block.

Take $Q=P^+$, which is translation invariant and extreme even in
$\G$ by \cite[Proposition 8.1]{G}. Equation \eqref{ti:pair} gives $m_P^2=m_+^2$.
If $m_P=m_+$ then $P\preceq P^+$ and equality of means imply
$P=P^+$. Indeed on every finite vector of nonnegative test smears
the two laws admit an ordered coupling by stochastic order
(the smooth increasing test criterion extends by approximation).
In that coupling each nonnegative coordinate difference has expectation
zero. These vectors determine the field law. The other sign gives
$P=P^-$ by the reversed comparison and spin symmetry.
The closed convex hull of these two points is already the segment
in the theorem, so the result follows by Krein--Milman.
\end{proof}
\section{Thermal normalization on product graphs}\label{fr:section}

Let the finite spatial graph have positive site weights $w_i$, total
weight $A$, and a nonnegative self-adjoint graph Laplacian $L_x$
in these weights, with nonpositive off-diagonal entries and zero
row sums. Assume its heat kernel with respect to the weights satisfies
\[
 0\le p_s^x(i,j)\le C_0(1+s^{-1})\quad(s>0).
\]
Time has nearest-neighbor spacing $\varepsilon$, periodic length
$P=b$ or $2b$, $1\le b\le2$, $b/\varepsilon$ even,
$\varepsilon\le 1/16$. Write $L=L_x-\Delta_\varepsilon$,
$\omega_{(t,i)}=\varepsilon w_i$ and $\int$ for summation with
weights $\omega$. All kernels on space-time use these weights.
Consider the uncut spins $X$, that is, real spins without a bound on their size, with action
\[
 \tfrac12\langle X,LX\rangle+
 \int \big(\lambda_x X_x^4 + r_x X_x^2/2\big)\,dx ,
 \qquad 0<\lambda_-\le\lambda_x\le\lambda_+ .
\]
Here and below $x$ as a site subscript denotes a space-time site.
Both the masses and the quartic coefficients are independent of
time. The partition function $Z_P(r)$ uses Lebesgue measure at every
site. Multiplying it by a factor per time step, the same at both
periods, has no effect on the result.

For $v\ge1$ let $C_{P,v}=(L+v)^{-1}$ and define the reference mass
\begin{equation}\label{fr:bare}
 r_{P,v}(x)=v-12\lambda_x C_{P,v}(x,x)
       +96\lambda_x\int\lambda_y C_{P,v}(x,y)^3\,dy .
\end{equation}
The pair means the two-point function $\E[X_xX_y]$ at zero field.
Write $\Gamma_{P,v}$ for the pair at this mass. The sole interacting
high-mass input here, proved in Lemma~\ref{hm:pair},
is that for all sufficiently large fixed $v$, uniformly
over the graphs in question,
\begin{equation}\label{fr:input}
 \sup_{x,y}|\Gamma_{P,v}(x,y)-C_{P,v}(x,y)|\le1,\qquad
 \sup_x\int \Gamma_{P,v}(x,y)\,dy\le 2/v .
\end{equation}
Only finitely many fixed reference masses will be needed. The local heat estimates
below depend only on $C_0$ and the displayed range of periods.

\begin{theorem}\label{fr:thermal}
Under the stated spatial heat bound, use the same spatial graph,
time spacing, quartic coefficients and time-independent bare
mass $r$ at both periods, with
$\|r-r_{b,v_0}\|_\infty\le D$ for some fixed $v_0\ge1$ and $D<\infty$.
Then
\[
       0\le 2\log Z_b(r)-\log Z_{2b}(r)\le C A .
\]
The constant is independent of the mesh, the size of the spatial
graph and $b$, for fixed input constants and mass bounds.
\end{theorem}
Lemma~\ref{rh:heat} verifies the spatial heat bound on latitude rings.
This is a finite graph result. Application to the continuous
longitude and time model requires convergence of this normalized
ratio and matching the counterterm in \eqref{fr:bare} up to bounded
terms. No estimate of the varying pressure is asserted here.

\subsection{Heat estimates and comparison of periods}

Write $p_s$ for the product heat kernel. For $s\le1$,
$p_s\le C s^{-3/2}$ and for $s\ge1$ it is bounded by a constant.
Indeed in time the bound $C(1+s^{-1/2})$ follows by Fourier series
and the quadratic lower bound on the lattice dispersion in the
basic frequency interval. The time kernel is also at most
$\varepsilon^{-1}$. For circular time distance $d>0$ the time kernel
is bounded by
\[
 C\min(s^{-1/2},\varepsilon^{-1})\min(1,s/d^2),\qquad 0<s\le1.
\]
Split the semigroup in half. At least one half has displacement
at least $d/2$. Use the supremum on the other and the second moment
of the lift of the time walk on the first. Thus with $C_v=C_{P,v}$,
\begin{equation}\label{fr:free}
 C_v(x,y)\le C/d\quad(d>0),\qquad
 \sup_x\int C_v(x,y)^2\,dy\le C v^{-1/2}.
\end{equation}
For the first bound integrate the product heat bound up to $d^2$
and thereafter, using the time improvement just given. For the
second integrate $s e^{-vs}p_s(x,x)$.
We also use
\begin{equation}\label{fr:jump}
 \sup_x\int C_v(x,y)^3 d(x,y)^{1/2}\,dy\le C ,
\end{equation}
where $d$ uses time only. To see this, order the three heat times
in the cube expansion, keeping the kernel at the shortest time $s$
and using the integrated supremum $C(1+s^{-1/2})$ for each of the
other two. This bounds the cube by
$C\int_0^\infty e^{-vs}(1+s^{-1})p_s(x,y)\,ds$.
The time walk gives $\int p_s(x,y)d(x,y)^{1/2}\,dy\le C s^{1/4}$,
proving \eqref{fr:jump}.

At equal $v$, for $x$ at time zero and $y$ in the representative
interval $[-b/2,b/2)$,
\[
 C_{b,v}(x,y)=C_{2b,v}(x,y)+C_{2b,v}(x,y+b),
\]
where $y+b$ shifts time alone. This follows by projection of the
walk. The last term is bounded by \eqref{fr:free}. The cube integral
in \eqref{fr:bare} changes by $O(1)$ since
$(a+c)^3-a^3-c^3=3ac(a+c)$ and both square rows are bounded.
The diagonal changes by $O(1)$ as well. For $v'\ge v\ge1$ at a
common period, the resolvent derivative and \eqref{fr:free} bound
the kernel change uniformly by $C(\sqrt{v'}-\sqrt v)$; the change
of the cube integral is at most a constant times that bound.
In particular
\begin{equation}\label{fr:common}
 r_{P,v}=r_{b,v_0}+(v-v_0)+O(1+\sqrt v),\qquad v\ge v_0 .
\end{equation}
The same estimates, with projection of the time walk onto the
circle, allow a reference computed on the infinite time line:
the omitted heat images have total resolvent bounded uniformly
on $[-P/2,P/2)$ by the time-walk tail used in \eqref{fr:free}
(with displacement at least $P/2$). The difference of the cube
integrals weighted by $\lambda_y$ is then bounded by
$3\lambda_+$ times this uniform bound times the periodic
square row integral, since for nonnegative
$a_i$ one has $(\sum a_i)^3-\sum a_i^3\le
3(\sum_{i\ne0}a_i)(\sum a_i)^2$.
\section{The high-mass pair}\label{hm:section}

Here we prove \eqref{fr:input}. More generally let $L$ be the
nonnegative Laplacian on any finite weighted graph, with volume
measure $dx$, whose Markov heat kernel satisfies
$p_s(x,y)\le A_0(1+s^{-3/2})$. Kernels and adjoints use $dx$.
Write $C=(L+v)^{-1}$, $v\ge1$. For $0<\lambda_x\le\lambda_+$
and $|d_x|\le B_0$ use the bare mass
\[
 r_x=v-12\lambda_x C(x,x)+96\lambda_x\int \lambda_z C(x,z)^3\,dz+d_x .
\]
The powers of kernel entries are pointwise. Products of operators
denote composition. Write $G$ for the pair at zero field in the
uncut model with this mass. Letters $c$ below denote constants
depending only on $A_0,\lambda_+,B_0$, and on fixed auxiliary
exponents when present.

\begin{lemma}\label{hm:pair}
For all sufficiently large $v$, uniformly in the graph,
\[
 \sup_{x,y}|G(x,y)-C(x,y)|\le c v^{-1/2},\qquad
 \sup_x\int G(x,y)\,dy\le 2/v,\qquad
 \sup_x\int G(x,y)^2\,dy\le c v^{-1/2}.
\]
\end{lemma}

\begin{proof}
Write $C_x=C(x,\cdot)$ and similarly for other kernels.
The heat representation gives
$\|C_x\|_p\le c_p v^{1/2-3/(2p)}$ for $1\le p<3$,
by interpolating the heat row norms and integrating. Ordering
the three times in the cube of the heat integral gives
\begin{equation}\label{hm:cube}
 C(y,z)^3\le c\int_0^\infty e^{-vs}(1+s^{-1})p_s(y,z)\,ds ,
 \qquad y\ne z .
\end{equation}
Indeed for each time above the shortest time $s$, the integrated
supremum is at most $c(1+s^{-1/2})$. We omit the diagonal before
applying this bound to increments. The increment is zero there,
whereas the displayed majorant would be infinite.

Fix $0<\alpha<1/4$. For $f=C_x$ the spectral theorem gives
\[
 \|(L+v)^\alpha f\|_2^2=[(L+v)^{-2+2\alpha}](x,x)
 \le c_\alpha v^{-1/2+2\alpha}
\]
by integrating the diagonal heat bound with weight
$s^{1-2\alpha}e^{-vs}/\Gamma(2-2\alpha)$. Thus
\begin{align*}
 \left\|\int p_s(\cdot,z)|f(z)-f(\cdot)|\,dz\right\|_2
 &\le \big[2\langle f,(I-e^{-sL})f\rangle\big]^{1/2}\\
 &\le c v^{-1/4}\min(1,(sv)^\alpha).
\end{align*}
With \eqref{hm:cube} this gives
\begin{equation}\label{hm:jump}
 \left\|\int C(\cdot,z)^3|f(z)-f(\cdot)|\,dz\right\|_2
 \le c v^{-1/4}.
\end{equation}

Use the second skeleton inequality \cite[Lemma~4.2]{J}.
In its counting coordinates the quartic coefficient at $x$ is
$\lambda_x$ times the site weight. Thus the sums there give precisely
integrals with the indicated weights. Integrating by parts in $X_x$
and dividing by the site weight yields
\begin{align*}
 (L+V-J)G&=I-\mathcal R,\\
 Jf(y)&=96\lambda_y\int\lambda_z G(y,z)^3(f(z)-f(y))\,dz,\\
 V_y&=r_y+12\lambda_y G(y,y)-96\lambda_y\int\lambda_z G(y,z)^3\,dz,\\
 0\le\mathcal R(y,w)&\le c\int F(y,z)G(z,w)\,dz,\\
 F(y,z)&=G(y,z)\int G(y,u)^2G(u,z)^2\,du\\
 &\quad+G(y,z)^2\int G(y,u)G(u,z)^2\,du .
\end{align*}
In particular $J$ is symmetric. Its off-diagonal entries are
nonnegative since $G\ge0$ entrywise by Griffiths.

Turn on $\lambda_x,d_x$ from zero along a line segment, always
using the displayed mass prescription with the current values.
At each fixed graph the moments are continuous, also at zero
by a Gaussian majorant near the starting point. Provisionally assume
$\sup|G-C|\le1$ and all row sums of $G$ at most one. The row
norms of $G$ in $L^2$ and $L^{8/3}$ are bounded by those of $C$
plus a constant by interpolation on $G-C$. Hence $|V-v|\le c$
since $|G^3-C^3|\le 3|G-C|(G^2+C^2)$ entrywise. At a maximum
of $G1$ the operator $L-J$ applied to $G1$ is nonnegative.
The equation applied to the constant vector gives
$(v-c)\max G1\le1$. This proves the row-sum bound for large $v$.
Now $\|G_x-C_x\|_2^2\le3/v$, hence $\|G_x\|_2\le c v^{-1/4}$.

We check that $F$ has bounded operator norm. Put $H(y,z)=G(y,z)^2$.
Its row and column norms in $L^{4/3}$ are bounded.
Thus $H$ maps $L^1$ to $L^{4/3}$ and $L^4$ to $L^\infty$,
and by interpolation $L^{4/3}$ to $L^2$ and $L^2$ to $L^4$.
Similarly $G$ maps $L^{4/3}$ to $L^4$ by its $L^2$ row and column
bounds. The first term of $F$ is symmetric and its row sum is at most
$\|G_y\|_2\|H H_y\|_2$. For the second term use
$\|H_y\|_{4/3}\|H G_y\|_4$ for the row sum and
$\|H_z\|_{4/3}\|G H_z\|_4$ for the column sum.
These bounds give the assertion by the Schur test.

Apply $J$ to $f=C_x$. The part with $C^3$ replacing $G^3$
is bounded in $L^2$ by $c v^{-1/4}$ by \eqref{hm:jump}.
The absolute difference kernel has bounded row and column sums by
the cubic difference estimate, controlling both the integral operator
and its diagonal subtraction. Thus $\|J C_x\|_2\le c v^{-1/4}$.
Finally
\[
 G-C=CJG-C(V-v)G-C\mathcal R .
\]
In the first term move $J$ onto the free row by symmetry. Use the two
row $L^2$ bounds with bounded $V-v$ in the second term, and with $F$
and positivity in the last term. The resulting bound is
$c v^{-1/2}$ for every entry. Both provisional inequalities are
strictly improved for large $v$, closing the proof by continuity.
\end{proof}
\section{Heat on the latitude graph}\label{rh:section}

On a sphere of radius $R\ge1$ let $s$ be meridian arc length from
the north pole, $\theta$ longitude and $r(s)=R\sin(s/R)$.
Take $n\ge2$ equal latitude cells of width $h=\pi R/n$, with centers
$s_i=(i-1/2)h$, $r_i=r(s_i)$ and
$w_i=\int_{(i-1)h}^{ih}r(s)\,ds$. Use a periodic longitude mesh
of step $\delta=2\pi/m$, $m\ge3$. The spatial site measure is
$\delta w_i$. With $\partial^\delta_\theta$ the forward difference
divided by $\delta$, define the graph Laplacian $L_x$ by the form
\[
 E(f)=\sum_\theta\delta\left(
 \sum_{i=1}^n \frac{w_i}{r_i^2}|\partial^\delta_\theta f_i|^2
 +\sum_{i=1}^{n-1}\frac{r(ih)}{h}|f_{i+1}-f_i|^2\right).
\]
The total spatial weight is $4\pi R^2$.

\begin{lemma}\label{rh:heat}
The spatial heat kernel relative to the site measure satisfies
$0\le p^x_u(y,z)\le C(1+u^{-1})$ uniformly in $R,n,m$.
\end{lemma}

\begin{proof}
Interpolate linearly in longitude on each ring to obtain $F_i$.
Interpolate these in $s$ between consecutive centers. On
$0\le s\le s_1$, with $g$ the longitude average of $F_1$, put
\[
 F(s,\theta)=g+(s/s_1)(F_1(\theta)-g)
\]
and use the reflected prescription at the other pole.
This gives a continuous piecewise Lipschitz function with finite
Dirichlet integral. The cap formula gives a bounded angular derivative
divided by distance to the pole at each fixed mesh.

Uniformly, $w_i$ is comparable to $h r_i$, and between consecutive
centers $r(s)$ is comparable to $r_i,r_{i+1}$ and $r(ih)$.
On a cap it is comparable to the distance from its pole.
For $p=1,2$ the $p$th power of the norm of a bilinear interpolant
on each rectangle between centers is comparable to the area times
the sum of the $p$th powers of the absolute vertex values, by rescaling
to the unit square and finite-dimensional norm equivalence.
Every ring occurs in such a strip. Jensen bounds the contributions
of the caps from above. Thus the continuous and graph norms of $F$
and $f$ are comparable for $p=1,2$.

Between centers, differentiating in one variable and interpolating
in the other bounds the Dirichlet integral by $C E(f)$.
On the north cap the radial term is bounded by
$C\int |F_1-g|^2\,d\theta\le C\int|\partial_\theta F_1|^2\,d\theta$.
The longitude term has the same bound since
$\int_0^{s_1}(s/s_1)^2\,ds/r(s)\le C$.
Both are covered by the first ring term since $w_1/r_1^2$ is
comparable to one. The same holds at the south pole.

The continuous inequality
\[
 \|F\|_2^2\le C\|F\|_1(\|\nabla F\|_2+\|F\|_2)
\]
has a uniform constant on these spheres. Indeed use balls of radius
$1/16$ about a maximal $1/16$-separated net. Doubled balls have
bounded overlap by area comparison and uniformly comparable
Euclidean coordinates. Use cutoffs there equal to one on the smaller
balls with uniformly bounded derivatives. On each chart apply
$\|u\|_2^2\le C\|u\|_1\|\nabla u\|_2$ on the plane, by splitting
the Fourier integral at frequency $a$ and optimizing
$C a^2\|u\|_1^2+a^{-2}\|\nabla u\|_2^2$. Sum using the overlap
bound for the $L^1$ factors and the global upper bound on each
derivative norm. Interpolation therefore gives on the graph
\[
 \|f\|_2^4\le C\|f\|_1^2(E(f)+\|f\|_2^2).
\]
For $f_u=e^{-u(L_x+1)}f$ the derivative of $\|f_u\|_2^2$ equals
$-2(E(f_u)+\|f_u\|_2^2)$, and $\|f_u\|_1\le\|f\|_1$.
Integration gives the $1$-to-$2$ norm at most $C u^{-1/2}$.
Duality and composition give the $1$-to-infinity bound $C/u$.
Remove the added one for $u\le1$ at bounded cost and apply Markov
contraction for $u\ge1$. Positivity follows from the graph form.
\end{proof}
\section{The strip at the reference mass}

Fix $P=b\in[1,2]$, $d=b/2$, with $v$ sufficiently large,
$0<\varepsilon\le1/16$ and $d/\varepsilon$ integral.
Write $\Gamma=\Gamma_{b,v}$. In the strip $D=\{0<t<d\}$ pin
both end planes to zero, keeping all diagonal terms. Write $G$ for
the resulting pair, with zero extension to the period. Conditional
independence after pinning gives this strip also by deletion of the
two time planes from the period. The two boundaries need not have
any spatial symmetry. By Griffiths, $0\le G\le\Gamma$ entrywise.

\begin{lemma}\label{fr:loss}
For $x=(t,i)$ with $0<t<d$ and $\rho(t)=\min(t,d-t)$, one has
\[
 0\le\Gamma(x,x)-G(x,x)\le C/\rho(t).
\]
\end{lemma}
\begin{proof}
Use the quadratic consequence of the prediction inequality
\cite[(A.4)]{Z}. For completeness the loss at $x$ is bounded above by
\[
 \sup_{F\ne0}\frac{\E[X_x F]^2}{\E F^2},
\]
where $F$ is a nonnegative linear combination of spins on the two
deleted planes and the expectation is periodic. Indeed use a source
$\alpha X_x$ in that inequality and minimize the log moment generating
function after subtracting an arbitrary nonnegative source on the
deleted set. Divide by $\alpha^2/2$ and take $\alpha\downarrow0$ at
fixed graph. By symmetry $\E e^Y\ge1+\E Y^2/2$ for these linear
forms and the covariance is strictly positive definite. Thus any
minimizing coefficients are $O(\alpha)$ by the choice of zero
subtraction. Minimizing the limiting quadratic form gives the
display. The finite graph argument of (A.4) applies to our site
weights: the spins are quartic ferromagnetic spins with arbitrary
positive site quartics and real masses. Equivalently pass the
finite-spin inequality to the block approximation, allowing all
spins of each deleted block as predictors. Averaging coefficients
within each block reduces the convex objective by symmetry of the
block. This leaves only the original nonnegative site coefficients.

Write $F=F_0+F_d$ according to the two planes. For $j=0,d$
reflect time in the midpoint of $t$ and $j$ and call the
reflection $\theta$. Periodic reflection positivity holds for
this axis and its antipode. For site reflections condition on the
fixed layers. For bond reflections expand the crossing factors
$\exp(w_i X X'/\varepsilon)$ in powers with nonnegative coefficients,
which gives sums of squares; finite quartic tails justify the
expansion. By Cauchy--Schwarz for this reflection,
\[
 \E[X_x F_j]^2\le
 \Gamma(x,\theta x)\,\E[F_j\,\theta F_j]
 \le \frac C{|t-j|}\E F_j^2 .
\]
The two variables on the same side used in the reflected form
are $X_x$ and $\theta F_j$. The second inequality uses
\eqref{fr:input}, \eqref{fr:free}, ordinary Cauchy--Schwarz and
stationarity. Sum the two estimates using $\E F_0 F_d\ge0$.
\end{proof}

Define the nonnegative jump kernel
$K(x,z)=96\lambda_x\lambda_z G(x,z)^3$, and on $D$ put
\begin{align*}
 \mathcal L f(x)&= L f(x)+
   \int_D K(x,z)(f(x)-f(z))\,dz+V(x) f(x),\\
 V(x)&=r_{b,v}(x)+12\lambda_x G(x,x)-\int_D K(x,z)\,dz .
\end{align*}
The kinetic term uses the prescribed endpoint values. Uniformly
for large $v$ we have
\begin{equation}\label{fr:stripest}
 V(x)\ge v-C/\rho(t),\qquad
 \int_D K(x,z)|t-t_z|^{1/2}\,dz\le C .
\end{equation}
Indeed the periodic expression for $V$ differs from $v$ by $O(1)$
by \eqref{fr:input}, \eqref{fr:free} and
$\int\Gamma(x,z)^2 dz\le 4\int C_v(x,z)^2 dz+2\int\Gamma(x,z)dz$
(split according as $\Gamma\le2C_v$ or not). The cube term with
a minus sign can only improve on deletion; use Lemma~\ref{fr:loss}
for the other term. For the second estimate use
$\Gamma^3\le8 C_v^3+4\Gamma$ and \eqref{fr:jump}. Here the time
difference in the strip equals the circular distance.

The first skeleton inequality, the upper bound for the subtracted
fourth moment in \cite[Lemma 4.2]{J}, and the equation of motion give
$\mathcal L G(\cdot,y)\le\delta_y$ in the strip with zero endpoint
values. Indeed the subtracted moment
$3G(x,x)G(x,y)-\E[X_x^3 X_y]$ is bounded by
$24\int_D\lambda_z G(x,z)^3G(z,y)\,dz$. This argument also shows that
\[
 u(t,i)=\varepsilon^{-1}\sum_j w_j G((t,i),(\varepsilon,j))
\]
satisfies $\mathcal L u\le0$ when extended by one at time zero
and zero at time $d$: the change of the time Laplacian exactly
cancels the source $\varepsilon^{-2}\mathbf1_{\{t=\varepsilon\}}$.

\begin{lemma}\label{fr:flux}
For a sufficiently large fixed $v$, $u(d-\varepsilon,i)\le C\varepsilon$
at every spatial site, uniformly for $1/2\le d\le1$,
$0<\varepsilon\le1/16$ and $d/\varepsilon$ integral.
\end{lemma}
\begin{proof}
Use $z=t/d$ and the barrier
\[
 B(t)=(1-z)(1+\sqrt z)
       +\tfrac12\big((1-z)-(1-z)^{3/2}\big).
\]
It is one at the driven end, zero at the other, positive inside,
uniformly $1/2$-Hölder, and $B(t)\le C(d-t)$ near the far end.
Direct differentiation gives
$-B''(t)\ge c(t^{-3/2}+(d-t)^{-1/2})$. The same lower bound,
with changed constant, holds for $-\Delta_\varepsilon B$:
integrate $-B''$ against the triangular second-difference kernel,
retaining its central half. This is valid also on the first and
last rows, since the triangular factor vanishes at the endpoints.

The jump term is bounded in absolute value by \eqref{fr:stripest}.
The negative potential contribution is at worst $-CB(t)/\rho(t)$.
Thus the second difference dominates near both ends with constants
independent of $v$. In the remaining closed subinterval $B$ is
bounded below uniformly and increasing $v$ sufficiently makes
$\mathcal L B>0$ there too. At a positive interior maximum of $u/B$
greater than one, subtract this maximum times $B$ from $u$.
The resulting function is nonpositive everywhere and zero at the
maximum, so its image there under $\mathcal L$ is nonnegative
by the signs of the off-diagonals. This contradicts the strict
supersolution inequality. Therefore $u\le B$, proving the result.
\end{proof}
\section{Information and change of mass}

\begin{lemma}\label{fr:mi}
Let $Y,Z$ be two disjoint lists of sites under a finite ferromagnetic
quartic spin law. If their joint density $p$ satisfies
$\partial_{y_i}\partial_{z_j}\log p\le J_{ij}$, then
\[
 I(Y;Z)\le \sum_{ij}J_{ij}\Cov(Y_i,Z_j).
\]
The coefficients use ordinary coordinate derivatives and counting sums.
\end{lemma}
\begin{proof}
For a function $f$ with nonnegative mixed derivatives between the two
lists, its joint expectation is at least its expectation under the
product of the marginals, for the polynomially bounded functions
used below. Indeed take two independent copies of the entire spin
system. Given their sums and absolute differences at every site,
the signs of the differences form a zero-field ferromagnetic Ising
model. Expand its edges by
$e^{J\sigma\tau}=e^{-J}(1+(e^{2J}-1)\mathbf1_{\{\sigma=\tau\}})$.
Given the selected edges, the component signs are independent fair
signs. To replace $Z$ of the first copy by $Z$ of the second, reverse
these signs in the $Z$ entries of the test only, one component at a
time. Given the other signs, the drop in expectation at a step is
half of
\[
 f(y^+,z^+)+f(y^-,z^-)-f(y^+,z^-)-f(y^-,z^+)\ge0 .
\]
Only entries from this component change, with $y^+\ge y^-$,
$z^+\ge z^-$. Integrate the mixed derivative on this rectangle.

Apply the comparison to $f=\sum_{ij}J_{ij}y_i z_j-\log p$.
The difference of the two expectations of $\log p$ is the sum
of the two directed relative entropies between joint and product
laws. One of them is $I(Y;Z)$. All log densities here have at most
polynomial growth at fixed graph by integrating out the other
coordinates, using the quartic potential to bound the integral
above and a fixed compact subset to bound it below.
\end{proof}

At mass $r_{b,v}$ take $Y,Z$ the slices at times $0,d$ in the circle
of length $b$. The two intervening strips are independent given
these slices. Differentiating the strip log normalizers in the
boundary values gives the connected pair at the facing interior
rows times the two boundary bonds. Covariance domination by the
zero-field pair \cite[Corollary 1.3 and Remark 1.5]{DSS} applies
with the endpoint values replaced by zero, keeping the quadratic
terms of their bonds. There is no direct edge between the two
slices. Consequently
\begin{align*}
 I(Y;Z)&\le 2\varepsilon^{-2}\sum_{i,j} w_i w_j
  G((\varepsilon,i),(d-\varepsilon,j))\,\Gamma((0,i),(d,j))\\
 &\le C\varepsilon^{-1}\sum_j w_j u(d-\varepsilon,j)\le C A .
\end{align*}
We used \eqref{fr:free}, \eqref{fr:input} and Lemma~\ref{fr:flux}.

For any common time-independent mass the two partition functions
are $\operatorname{Tr} B^2$ and $\operatorname{Tr} B^4$, respectively,
where $B$ is the transfer over $d$ with half the site action and
half the spatial energy on each end. It is a symmetric operator
with positive kernel. Quartic integrability gives the trace
identities by kernel composition. The first trace squared is at
least the second. Moreover $p(y,z)=B(y,z)^2/\operatorname{Tr}B^2$.
If $p_1,p_2$ are its marginals, Jensen's inequality and the operator
norm yield
\[
 e^{-I(Y;Z)/2}
 \le\int\sqrt{p(y,z)p_1(y)p_2(z)}\,dy\,dz
 \le\frac{\|B\|}{(\operatorname{Tr}B^2)^{1/2}}.
\]
Since $\operatorname{Tr}B^4\ge\|B\|^4$, this proves the desired
upper bound at the common mass $r_{b,v}$, using only the shorter
period for the information estimate.

\subsection{Interpolation to the physical mass}

We give the diagonal comparison without assuming any spatial
translation symmetry. Work on either period $P$ at a sufficiently
large reference $r_{P,v}$, and omit $P,v$ from $\Gamma$.
By \eqref{fr:input}, \eqref{fr:free} and the square row bound
used in \eqref{fr:stripest}, we may assume
\[
 B_0=\sup_x\int\Gamma(x,y)^2\,dy<1/(72\lambda_+),\qquad
 r_{P,v}(x)+12\lambda_x\Gamma(x,x)
       -96\lambda_x\int\lambda_y\Gamma(x,y)^3\,dy\ge v-C .
\]
Take $v$ large enough for the latter to be nonnegative.
For any fixed $a_0<\infty$ and any masses $\widetilde r$ with
$0\le r_{P,v}-\widetilde r\le a_0$ we claim that their zero-field
pair $\widetilde G$ satisfies
\begin{equation}\label{fr:low}
 0\le\widetilde G(x,x)-\Gamma(x,x)\le C_{a_0}.
\end{equation}
By Griffiths it suffices to decrease the whole mass uniformly by
$a$, $0\le a\le a_0$. In a uniform positive field of density $h$,
write $m_x,C(x,y)$ for the resulting mean and connected pair and
$M(a)=\max_x m_x$.

At $a=0$ take $x$ attaining the maximum. The equation of motion
has $L m(x)\ge0$. Insert \cite[Theorem 3.1]{J} for the third
moment, with site coefficients $\omega_y\lambda_y$ and nonnegative
fields $\omega_y h$. Its two negative terms give
\[
 h\ge
 \left(r_{P,v}(x)+12\lambda_x\Gamma(x,x)
       -96\lambda_x\int\lambda_y\Gamma(x,y)^3\,dy\right)M(0)
   +4\lambda_x(1-36\lambda_+ B_0)M(0)^3 .
\]
Thus $M(0)\le (h/(2\lambda_-))^{1/3}$. As in
\cite[Appendix B.3]{Z}, the Griffiths and GHS inequalities imply
\[
 0\le\partial_a m_x\le\int C(x,y)m_y\,dy\le M(a)m_x/h.
\]
Indeed $\int C(x,y)\,dy=\partial_h m_x\le m_x/h$ by concavity
and spin symmetry at zero field. Choose $h$ a fixed large constant
so $a_0 M(0)/h\le1/2$ uniformly. The differential inequality
for the maximum holds almost everywhere, and gives
$M(a)\le2M(0)$ throughout. The row bound also yields
$\|C\|_{2\to2}\le M(a)/h$ in volume weights.

\paragraph{Gaussian observation.}
Observe $Y_x=\sqrt a X_x+Z_x$ with independent centered Gaussian
noises of variances $1/\omega_x$, independent of $X$.
Conditioning restores the reference mass with a possibly signed
source. The regression $f_x(Y)=\E[X_x\mid Y]$ satisfies
\[
 0\le \partial_{Y_z} f_x =
 \sqrt a\,\omega_z \Cov(X_x,X_z\mid Y)
 \le\sqrt a\,\omega_z\Gamma(x,z)
\]
by FKG and \cite{DSS}. Since $(Y,X)$ is associated by its monotone
construction, the increasing function
$\sqrt a\int\Gamma(x,z)Y_z\,dz-f_x(Y)$ has nonnegative covariance
with $X_y$. Total covariance therefore gives
\[
 C(x,y)\le\Gamma(x,y)+a\int\Gamma(x,z)C(z,y)\,dz .
\]
Thus each row of $C$ has $L^2$ norm at most
$\sqrt{B_0}(1+a_0 M(a)/h)$.

By the two-copy Lebowitz inequality in the proof of
\cite[Theorem 3.1]{J},
\[
 0\le\partial_a\E_{a,h} X_x^2
 \le\int\big(C(x,y)^2+2m_xm_y C(x,y)\big)\,dy\le C_{a_0}.
\]
At zero decrement the second moment is at most
$\Gamma(x,x)+M(0)^2$ by GHS. Integrate and remove the field by
Griffiths to obtain \eqref{fr:low}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{fr:thermal}]
By \eqref{fr:common} choose $v$ large enough that $r_{b,v}\ge r$
everywhere, with a uniformly bounded difference, and large enough
for the information proof. Then choose $v'$ sufficiently large
that both reference profiles $r_{P,v'}$ dominate $r_{b,v}$ and $r$
with uniformly bounded differences. Interpolate the same mass
profile linearly from $r_{b,v}$ to $r$ on both periods. By
\eqref{fr:low} at $v'$ the diagonals along this interpolation are
within bounded distance of the two reference diagonals. The latter
differ by a bounded amount by \eqref{fr:input} and the free period
comparison. Differentiating $2\log Z_b-\log Z_{2b}$ pairs the
bounded mass change with the difference of the two diagonals,
integrated over the shorter circle: the factor two cancels the
half in the quadratic term because the longer circle has twice
the length and the expectations are time invariant. The change
is at most $C b A$. This proves the theorem.
\end{proof}
\section{Continuous longitude and time on the rings}\label{rl:section}

Use the rings of Section~\ref{rh:section} with time period $P=b,2b$,
$1\le b\le2$. Fix $n,R$ for the passage to the limit in this
section. The estimate obtained after passage is uniform in both.
The coefficients $0<\lambda_-\le\lambda_i\le\lambda_+$ and $d_i$
are constant on each ring, with $|d_i|\le D_0$. Take
$\delta=2\pi/m\downarrow0$ and $\varepsilon\downarrow0$ with
$b/\varepsilon$ even and $\varepsilon\le R\delta$.
Use $L$ from the finite graph and the free mass one.
Denote by $C_\infty$ its resolvent $(L+1)^{-1}$ with the time
circle replaced by the line, and let
\begin{equation}\label{rl:line}
 J_i=\int \lambda_y C_\infty(x,y)^3\,dy,\qquad
 r_i=1-12\lambda_i C_\infty(x,x)+96\lambda_i J_i+d_i ,
\end{equation}
for $x$ on ring $i$. Both periods use these same coefficients.
They obey the bounded difference hypothesis in
Theorem~\ref{fr:thermal} by the heat comparison of periods.
Indeed the time line heat images omitted in the representative
interval have total density bounded by $C s^{1/2}$ for $s\le1$.
Split the walk at $s/2$, using the probability of displacement
at least $P/4$ on one part and the periodic heat supremum on the
other. For larger $s$ use the periodic supremum. Multiplication
by the spatial heat bound and integration against $e^{-s}$ give
a bounded resolvent difference. For the cube sum, at each point
the difference between the cube of the periodized sum and the sum
of the cubes is at most three times the sum of omitted terms times
the square of the periodized sum. Its integral is bounded by
\eqref{fr:free}.

In continuous longitude and time, use the same definitions with
derivatives in place of differences. Write $J_i^c$ for the
continuous line cube integral. Wick powers below are relative to
the free line field, defined by Fourier truncation in longitude.
On a time circle let $\E_P^0$ denote the free periodic expectation.
Use the interaction
\begin{equation}\label{rl:interaction}
 V_P=\int_0^P dt\int_0^{2\pi}d\theta\sum_i w_i
 \left\{\lambda_i{:X_i(t,\theta)^4:}
       +(48\lambda_i J_i^c+d_i/2){:X_i(t,\theta)^2:}\right\}.
\end{equation}
Let $\omega_{k,j}$ be the $n$ positive frequencies at longitude
index $k\in\mathbb Z$, the eigenvalues of
\[
 \Omega_k=(B+k^2 D)^{1/2},\qquad
 D=\operatorname{diag}(r(s_i)^{-2}).
\]
Here $r(s_i)$ denotes the distance to the polar axis in
Section~\ref{rh:section}, distinct from the bare mass $r_i$ in
\eqref{rl:line}. The matrix $B$ is one plus the meridian part of
$L_x$ in orthonormal coordinates $\sqrt{w_i}X_i$.
Define the circle integral
\[
 \mathcal Z_P=
 \left(\prod_{k\in\mathbb Z}\prod_{j=1}^n
         (1-e^{-P\omega_{k,j}})^{-1}\right)\E_P^0 e^{-V_P}.
\]
The product counts a sine and cosine for each strictly positive
frequency index $k$. It is the free transfer trace by the geometric
series on each Gaussian chaos. Equivalently the free path law on
the time circle is obtained by sewing the free stationary
Ornstein--Uhlenbeck kernels, as follows mode by mode from the
periodized covariance below.

\begin{lemma}\label{rl:limit}
The discrete difference $2\log Z_b(r)-\log Z_{2b}(r)$ converges to
$2\log\mathcal Z_b-\log\mathcal Z_{2b}$. Consequently
\[
 0\le 2\log\mathcal Z_b-\log\mathcal Z_{2b}\le C\,4\pi R^2
\]
with $C$ independent of $n,R,b$ for fixed coefficient bounds.
\end{lemma}

\begin{proof}
All estimates in the convergence proof may depend on the fixed
rings and $R$. Use the $m$ basic longitude frequencies, counting
the Nyquist mode just once when present. Replace $k^2$ in $\Omega_k$
by $4\delta^{-2}\sin^2(k\delta/2)$ and denote an eigenvalue of the
result by $\omega$. Write $\eta=2\varepsilon^{-1}
\operatorname{arsinh}(\varepsilon\omega/2)$.
Uniformly on the basic set,
\[
 c(1+|k|)\le \eta\le\omega\le C(1+|k|).
\]
This follows from the bound on $\varepsilon/\delta$ and
$D\ge R^{-2}I$. For this scalar mode the free line time kernel
relative to time weight $\varepsilon$ is
\[
 \frac{\exp(-\eta |t|)}{2\omega\sqrt{1+\varepsilon^2\omega^2/4}} .
\]
Substitution in the difference equation verifies the unit impulse.
The periodic kernel is its sum over time images.

\paragraph{Free normalization.}
The product over the $P/\varepsilon$ time frequencies of
$\varepsilon^2\omega^2+4\sin^2(\pi j\varepsilon/P)$ equals
$4\sinh^2(P\eta/2)$, by factoring the product over the roots of
unity. Coordinate changes and all factors per time step cancel
between the two periods. Thus the contribution of this mode to
the difference of free log integrals is $\log\coth(b\eta/2)$.
It is summably bounded in the longitude index and tends to
$\log\coth(b\omega_{k,j}/2)$ for the corresponding limiting frequency,
using ordered eigenvalues. The limit is exactly the free product
contribution in the statement.

\paragraph{Line counterterm.}
For any pair of rings the longitude covariance coefficients are
bounded by $C e^{-c|t|}/(1+|k|)$ on the line by the mode formula,
including the fixed changes of spatial weights. Low-mode matrix
kernels converge to the continuous ones at any converging times
by matrix functional calculus. The high-frequency tail tends
to zero in longitude $L^3$ uniformly after factoring out the
exponential, by Hausdorff--Young with exponent $3/2$ on the cyclic
grid or the circle. Here the angular integral uses $\delta$ per
point and the Fourier constants are independent of $m$.
Consequently $J_i\to J_i^c$, by truncating the time tails and using
ordinary Riemann convergence on the finite Fourier sums. Likewise
the periodic minus line variance at each point converges without
any further subtraction, by exponential summability of nonzero
time images.

\paragraph{Interaction under the free loop.}
Let $V_P^{\rm grid}$ be \eqref{rl:interaction} with grid integrals,
$J_i$ and grid line Wick powers. Expanding the Wick polynomials
gives the finite interaction relative to free mass one for
\eqref{rl:line}, up to a scalar per time step identical for both
periods. Denote by $V_{P,N}^{\rm grid}$ the same expression
using only $|k|\le N$ both in the field and its Wick subtraction.
Write $V_{P,N}$ for the continuous counterpart.

We have, in the respective free periodic laws, for $p\ge2$,
\[
 \|V_P^{\rm grid}-V_{P,N}^{\rm grid}\|_p
       \le C p^2 N^{-1/4},
 \qquad \|V_P-V_{P,N}\|_p\le C p^2 N^{-1/4}.
\]
To see this, first use Wick powers relative to the periodic law.
At each fixed time the variance of the difference of two nested
cutoffs for the integral of degree $j$ on one ring is $j!$
times the double integral of the difference of the corresponding
$j$th powers of the covariance. The cross covariance is the
smaller cutoff. The covariance tail has $L^2$ norm $O(N^{-1/2})$
and the entire covariances have bounded $L^6$ norms by
Hausdorff--Young with exponent $6/5$. Thus the difference of
powers through degree four has $L^1$ norm $O(N^{-1/2})$.
Changing from periodic to line Wick products introduces only
lower-degree terms with coefficients polynomial in the bounded
image variances, whose tails are exponentially small. Sum over
the finitely many rings and integrate in time by the triangle
inequality. This proves the $L^2$ estimates and defines $V_P$
by completeness. Gaussian hypercontractivity on chaoses through
degree four gives the displayed bounds.

For fixed $N$, $V_{P,N}^{\rm grid}$ converges in law to $V_{P,N}$.
For each fixed Gaussian time coordinate the second moment of
its increment is bounded by $C_N |t-s|$ on grid points
by the mode formula. Linear interpolation preserves this bound,
using the squared fraction of a step within a grid interval.
Gaussian fourth moments then give tightness of the finite list
of paths. Their finite-dimensional laws converge by the same
formula. The Wick subtractions at fixed cutoff converge and the
integrations are Riemann sums. This proves convergence in law
of the full interactions by the tail estimates.

Finally both cutoff interactions are bounded below by
$-C\log^2(2N)$, by minimizing the quartic at each point and using
the variance bound $C\log(2N)$. For large $y$ choose
$N=\lfloor\exp(c\sqrt y)\rfloor$ with $c$ small enough that
this lower bound is at least $-y/2$. The tail estimate with
$p=\lceil y\rceil$ gives probability at most
$\exp(-c' y^{3/2})$ that either full interaction in its respective
law is less than $-y$. This applies even beyond the largest grid
frequency, with the truncation then exact. Hence the exponentials
are uniformly integrable and their expectations converge.
Together with the free normalization and Theorem~\ref{fr:thermal}
this proves the assertion.
\end{proof}

The same argument gives weak convergence for finite lists of smooth
bulk smears at fixed rings by including them in the finite-frequency
approximation. It also allows bounded continuous time variation of
the coefficients in the interaction, with uniformly positive leading
terms and the same time profile in the grid limit. This concerns only
the fixed-ring limit. No identification as the number of rings tends
to infinity is asserted.
\begin{theorem}\label{fr:all}
Let $\mathcal Z_T$ be the partition function of Section~\ref{rl:section} on a time
circle of length $T$, with coefficients that do not depend on time. For every $T\ge1$,
\[
 0\le 2\log\mathcal Z_T-\log\mathcal Z_{2T}\le C\,4\pi R^2
\]
with the same uniformity as in Lemma~\ref{rl:limit}.
\end{theorem}
\begin{proof}
Set $N=\lfloor T\rfloor$ and $b=T/N\in[1,2]$. At fixed rings use
the same lattice spacings and line counterterms for $b,2b,T,2T$,
with $b/\varepsilon$ even. For the symmetric transfer $B$ over
$b/2$ the log difference at $T$ is
$2\log\operatorname{Tr}B^{2N}-\log\operatorname{Tr}B^{4N}$.
It is nonnegative and decreases with $N$ by convexity of
$s\mapsto\log\operatorname{Tr}((B^2)^s)$ for $s\ge1$, by scalar
H\"older on the eigenvalues. The value at one is bounded by
Theorem~\ref{fr:thermal}. Send the meshes to zero at fixed $T$.
The convergence proof of Lemma~\ref{rl:limit} applies to the
fixed pair $T,2T$ as well, with intermediate constants allowed
to depend on $T$. The bound passed from $b,2b$ is uniform.
\end{proof}
\section{Finite parts on the physical cylinder}\label{fp:section}

Let $R\ge1$ and use $d\tau\,d\sigma_R(y)$ on
$\mathbb R\times S_R^2$, where $\sigma_R$ is surface area. Let $C$ be
the Green kernel of $1-\partial_\tau^2-\Delta_{S_R^2}$ on this cylinder.
Fix the first point at $(0,x)$, $|x|=R$, and abbreviate
$C=C(0,x;\tau,y)$. For the second point set
\[
 p=e^{\tau/R},\qquad z=p y,\qquad
 D^2=4R^2\sinh^2(\tau/(2R))+|x-y|^2,\qquad
 E_a=\frac{\exp(-a\sqrt p\,D)}{4\pi D},\qquad a>0 .
\]
Here $a$ is a dilation factor. It is unrelated to a lattice spacing.
The Euclidean distance between $a x$ and $a z$ is $a\sqrt p\,D$.
The factors $\sqrt a$ and $\sqrt{a p}$ multiplying the Euclidean
field at the two points give $E_a$ from the Euclidean mass-one
covariance. Define
\[
 B_R(a)=\lim_{(\tau,y)\to(0,x)}(E_a-C),\qquad
 J_R(a)=\int_{\mathbb R\times S_R^2}
       \big(p^{3/2}E_a^3-C^3\big)\,d\tau\,d\sigma_R(y).
\]

\begin{lemma}\label{fp:main}
Both expressions exist, the last integral absolutely. They are
independent of $x$ and satisfy
\[
 B_R(a)=B_R(1)+\frac{1-a}{4\pi},\qquad
 J_R(a)=J_R(1)-\frac{\log a}{16\pi^2},\qquad
 |B_R(1)|+|J_R(1)|\le c R^{-2}
\]
with an absolute constant $c$.
\end{lemma}

\begin{proof}
Write $U=e^{-D}/(4\pi D)$, $\gamma$ for the angle from $x$ to $y$,
$A=(\cosh(\tau/R)+\cos\gamma)/2$, and $\Delta$ for the cylinder
Laplacian. From $D^2=2R^2(\cosh(\tau/R)-\cos\gamma)$ we get
\[
 |\nabla D|^2=A,\qquad
 \Delta D=2A/D-D/(4R^2)
\]
away from the first point. Thus, distributionally,
\[
 (1-\Delta)U=\delta_{(0,x)}+F,\qquad
 F=\left(1-A-\frac{1+D}{4R^2}\right)U .
\]
The point mass has coefficient one by the unit flux of
$1/(4\pi D)$ in normal coordinates, since $D$ equals geodesic
distance up to a cubic error there with a quadratic error in
its derivative.

The change of variables $q=2R\sinh(\tau/(2R))$, $\rho=|x-y|$
gives, after azimuthal integration,
\[
 d\tau\,d\sigma_R(y)
   =\frac{2\pi\rho\,d\rho\,dq}{\sqrt{1+q^2/(4R^2)}},
 \qquad 0\le\rho\le 2R,\quad D^2=q^2+\rho^2 .
\]
This is bounded by the Euclidean volume element in cylindrical
coordinates. As $|1-A|\le D^2/(4R^2)$, it follows that
$\|U\|_2\le c$ and $\|F\|_2\le c R^{-2}$. Also every row of the
resolvent has squared $L^2$ norm
\[
 \frac1{16\pi R^2}\sum_{j\ge0}
 \frac{2j+1}{(1+j(j+1)/R^2)^{3/2}}\le c .
\]
Indeed apply the spherical harmonic addition formula and integrate
the square of the line kernel $e^{-\omega|\tau|}/(2\omega)$,
where $\omega^2=1+j(j+1)/R^2$. Split the sum at $R$.
Hence $U-C=(1-\Delta)^{-1}F$ is continuous and
$\|U-C\|_\infty\le cR^{-2}$. For continuity, nearby rows converge
in $L^2$ by strong continuity of the isometries on the cylinder.
The identity follows by uniqueness of the distributional $L^2$
solution, or by the same Fourier expansion. In particular
\[
 \int |U^3-C^3|\le c R^{-2}.
\]
Taking the diagonal limit in $E_a-U$ proves the assertion for $B_R$.

For the cubic integral use
\[
 dz=p^3\,d\tau\,d\sigma_R(y),\qquad
 p^{3/2} E_a^3\,d\tau\,d\sigma_R(y)
   =\frac{e^{-3a|z-x|}}{(4\pi |z-x|)^3}\,dz .
\]
Near the diagonal $p=1+O(D/R)$, so $p^{3/2}E_a^3-U^3=O_{a,R}(D^{-2})$.
The change of variables just given proves integrability of the
first term away from the diagonal, and the same property for
$U^3$ follows from the $q,\rho$ formula. Subtraction at $a=1$
now gives
\[
 J_R(a)-J_R(1)
   =\frac1{16\pi^2}\int_0^\infty
        \frac{e^{-3a s}-e^{-3 s}}s\,ds
   =-\frac{\log a}{16\pi^2},
\]
by integrating the derivative in $a$ on the interval between $1$
and $a$.

Finally compare $p^{3/2}E_1^3$ with $U^3$ outside $D<\eta$.
For the first integral the Euclidean exclusion can equivalently
be $|z-x|<\eta$ up to $o(1)$ as $\eta\downarrow0$: the symmetric
difference lies in radii $\eta(1+O(\eta/R))$ by $|z-x|=\sqrt p D$
and the smooth inverse near $x$. In the $q,\rho$ formula the integral
of $U^3$ with $D\ge\eta$ differs from the same Euclidean integral
by at most
\[
 \int_{\mathbb R^3}\frac{e^{-3|w|}}{(4\pi |w|)^3}
    \left(\frac{|w|^2}{8R^2}+\mathbf1_{\{|w|>2R\}}\right)dw
 \le cR^{-2}.
\]
Here we used $1-(1+s)^{-1/2}\le s/2$. Let $\eta\downarrow0$
and use the bound on the integral of $|U^3-C^3|$. Rotations give
independence of the base point.
\end{proof}

\paragraph{Residual mass.}
For the conversion using the frozen mass-one line subtraction,
consider the proposed residual
\[
 d_R(a)=\frac1{4R^2}-1+a^2(1+\mu)-12\lambda a B_R(a)
                                  +96\lambda^2 a^2 J_R(a).
\]
Then on each compact subinterval of $(0,\infty)$,
\[
 d_R(a)=-1+a^2(1+\mu)-\frac{3\lambda}{\pi}a(1-a)
                   -\frac{6\lambda^2}{\pi^2}a^2\log a+O_\lambda(R^{-2}).
\]
The error and every fixed number of its $a$ derivatives are
$O(R^{-2})$ there, since it is a polynomial in $a$ of degree at
most two. The cubic conversion uses the Euclidean volume at the
second point together with the field rescaling at both points.
Using $p E_a^3$ would leave the factor $(|z|/R)^{-1/2}$ in
the Euclidean integral. A subtraction weighted by a varying
coupling at the second point must be converted separately.
This computation concerns continuum kernels. It does not establish
convergence of the approximations or identify the resulting Gibbs law.
\section{Changing the subtraction in a varying pressure}\label{pm:section}

Work first at finite mesh with the product graph and spatial heat
bound of Section~\ref{fr:section}. Use a period $P\ge1$, time
mesh $0<\varepsilon\le1/16$ with $P/\varepsilon$ integral, total spatial
weight $A$, and physical time units. Write $C$ for the mass-one
line Green function, $\gamma_i=C((0,i),(0,i))$ and $C_P$ for the
periodic Green function. A scalar function $k$ of time is
$P$-periodic and satisfies $0<k_-\le k\le k_+$. Use its sampled
values and extend them periodically to the whole line. Define
\[
 B_i(s)=\sum_j w_j C((0,i),(s,j))^3,\qquad
 J_i=\varepsilon\sum_{s\in\varepsilon\mathbb Z} B_i(s).
\]
At site $x=(t,i)$ consider either of the mass prescriptions
\begin{align*}
 r^0_x&=1-12k(t)\gamma_i+96 k(t)^2 J_i+d_x,\\
 r^1_x&=1-12k(t)\gamma_i+
     96k(t)\varepsilon\sum_{s\in\varepsilon\mathbb Z}B_i(s)k(t+s)+d_x,
 \qquad |d_x|\le D.
\end{align*}
Use quartic density $k(t)X_x^4$. In the log partition function
$\mathcal F$ for the comparison of two masses use the centered
quadratic $(X_x^2-\gamma_i)/2$ for the mass changes. Equivalently
$\mathcal F(r)=\log Z_P(r)+\int r_x\gamma_i\,dx/2$ up to constants
independent of $r$. The centering of this comparison matters as
the spatial mesh is removed.

\begin{lemma}\label{pm:comparison}
If $k$ is Lipschitz with constant at most $K$ and $k'$ has bounded
variation on the time circle, then
\[
 \|r^1-r^0\|_\infty\le c\|k'\|_\infty,\qquad
 \int |r_x^1-r_x^0|\,dx\le c A\, |Dk'|(\mathbb R/P\mathbb Z).
\]
Also
\[
 |\mathcal F(r^1)-\mathcal F(r^0)|
       \le c\int |r^1-r^0|\,dx .
\]
Constants are independent of $P$, the meshes and spatial volume
for fixed $D,K,k_-,k_+$ and heat bound. The last inequality
continues to hold for any two masses within bounded distance of
$r^0$ with the corresponding dependence of the constant.
\end{lemma}

\begin{proof}
The spatial heat bound and the time walk give the space-time
heat estimate $c(1+s^{-3/2})$ on the line and on every period
$P\ge1$. For the line use the Fourier integral in the basic
frequency interval. For the period use the Fourier sum, bounding
the zero mode by one and the remaining sum by a constant times
$s^{-1/2}$ in time. The proof of \eqref{hm:cube} on the line at
mass one gives
\[
 \varepsilon\sum_s |s|^j B_i(s)\le c_j,\qquad j=1,2 .
\]
Indeed the absolute moments of the displacement of the time walk
after heat time $u$ are at most $(2u)^{j/2}$. Integrate against
$c e^{-u}(1+1/u)\,du$. This proves the supremum bound.

For the integral use $B_i(s)=B_i(-s)$. For $s$ a nonnegative
integer multiple of $\varepsilon$,
\[
 \varepsilon\sum_{t\bmod P}|k(t+s)+k(t-s)-2k(t)|
     \le s^2 |D k'|(\mathbb R/P\mathbb Z).
\]
In fact the second difference is the integral of
$(s-|t-z|)_+$ against the periodically extended second derivative.
The triangular weights over the whole time lattice, multiplied by
$\varepsilon$, sum to $s^2$ at any fixed $z$, by exact linear
interpolation between mesh translates. This remains true when the
triangle wraps around the period, counting all images. Apply the
second moment estimate.

For the pressure estimate, along the segment between the masses,
\[
 \sup_x|\mathbb E X_x^2-\gamma_i|\le c.                              \tag{M}
\]
Here are the details for time-dependent coefficients. The difference
between $C_P$ and $C$ in the central time interval is a uniformly
bounded sum of omitted images. For heat time $u\le1$, a displacement
of at least $P/2$ on the line requires a displacement of at least
$P/4$ on one of two half walks. The second moment on that half and
the periodic supremum on the other give a time density at most
$c u^{1/2}$. Multiply by the spatial heat bound and integrate.
For $u\ge1$ use the heat supremum and exponential factor. Thus
the diagonal difference is bounded. The difference between the
periodic cube and the sum of the cubes of its images is bounded
by three times the omitted sum times the square of the periodic
kernel. Its row integral is bounded by the uniform square row
estimate, also after multiplying by the bounded periodic $k$ at
the second point.

Hence each interpolated mass differs by a bounded function from
the mass in Lemma~\ref{hm:pair} at $v=1$ with site quartics
$k(t)$. The change from $1$ to $v$ in that mass is
$v-1+O(1+\sqrt v)$ by integrating the diagonal bound for the
squared resolvent, then using the square row bound in the difference
of cubes. Choose a fixed large $v$ so the reference lies above every
interpolant by a uniformly bounded nonnegative amount. The proof of
\eqref{fr:low} uses only the heat and reference pair bounds, the
finite ferromagnet inequalities and the maximum principle. It uses
no time symmetry and applies to these site quartics. Together with
Lemma~\ref{hm:pair} and the free diagonal comparisons this gives (M).
Differentiate $\mathcal F$ along the segment and use (M).
\end{proof}

\paragraph{Application to the reflected annulus.}
Take $P$ comparable to $R$, $A=4\pi R^2$ and
$k(t)=\lambda g(v(t)/R)$ with $g$ smooth positive on a fixed
compact interval and $v$ a triangular wave with one rising and
one falling segment of slopes $\pm1$ per period $P$, possibly
shifted and clipped between two levels. Then
$\|k'\|_\infty+|Dk'|(\mathbb R/P\mathbb Z)\le c/R$.
Replacing the local cubic by the weighted line cubic therefore
costs $O(R)$ in the centered pressure, uniformly over these profiles.
The same cost covers an $O(R^{-2})$ change of the bounded residual
mass throughout the annulus. Frozen pressures change by at most
this order for the latter alteration as well.

For the latitude graph the conclusion passes to continuous longitude
and time at fixed ring count by the proof of Lemma~\ref{rl:limit}.
In the weighted cube term use the same longitude truncation
and time tail bound with the extra bounded continuous factor
$k(t+s)$. The resulting coefficient converges uniformly in $t$
by its common modulus of continuity and the integrable cubic row
at fixed ring count. Centered mass changes then use exactly the
line Wick square of \eqref{rl:interaction}. This estimates pressures.
Discarding a small but nonzero residual is not justified for the
identification of the field at fixed $R$.
\section{A scale expansion on a finite graph}\label{sc:section}

We give a fixed-volume convergence argument suitable for comparing
different graphs. We use the idea of a change of measure on scale
paths as in \cite[Section~32.7]{GMscale}. Here the pair bound
allows us to stop a polynomial expansion. We prove the estimates
we need, including the constants in the log integral.

Use the graph of Lemma~\ref{hm:pair}, with uniformly bounded total
volume. In this section through the convergence criterion, constants
may depend on this volume bound, the heat bound and the coefficient
bounds. Write $\int_i$ for integration in graph volume and use
the corresponding real $L^2$ structure for gradients and Brownian
motions. Put
\[
 C_s=(1+s+L)^{-1},\quad H_s=C_s^2,\quad C=C_0,\quad
 Q_s=C-C_s,\quad D_s(i)=Q_s(i,i).
\]
The square defining $H_s$ denotes composition. Powers of entries
are pointwise. Use the density proportional to $\exp(-U-W)$
against $N(0,C)$, where
\begin{equation}\label{sc:action}
 \begin{split}
 U(x)&=\int_i\big(\lambda_i{:x_i^4:}_C+b_i{:x_i^2:}_C\big),\\
 W(x)&=48\int_{ij}\lambda_i\lambda_j C(i,j)^3{:x_i^2:}_C,\qquad
 0<\lambda_-\le\lambda_i\le\lambda_+,\quad |b_i|\le B_0 .
 \end{split}
\end{equation}
Wick ordering at a site uses the indicated diagonal. The bare
mass is $1-12\lambda_i C(i,i)+96\lambda_i\int_j\lambda_j C(i,j)^3+2b_i$.

\paragraph{Three polynomials.}
Let $T_{s,t}$ denote averaging after addition of a centered Gaussian
of covariance $C_s-C_t$, $t\ge s$, with $C_\infty=0$. Define
\begin{equation}\label{sc:polynomials}
 \begin{split}
 P_s&=T_{s,\infty}U,\\
 R_s&=T_{s,\infty}W-\tfrac12(T_{s,\infty}U^2-P_s^2),\\
 S_s&=-\int_s^\infty T_{s,t}
              \langle\nabla P_t,H_t\nabla R_t\rangle\,dt,\qquad
 V_s=P_s+R_s+S_s .
 \end{split}
\end{equation}
At each fixed graph the coefficients under the last integral are
$O((1+t)^{-2})$. These polynomials have degrees at most four, six
and eight and terminal values $U,W,0$. With
$\mathcal A_s=\partial_s+\tfrac12\operatorname{Tr}(H_s\nabla^2)$
and $(p_s,r_s,z_s)=(\nabla P_s,\nabla R_s,\nabla S_s)$, Gaussian
differentiation and the product rule give
\[
 \mathcal A_sP_s=0,\qquad
 \mathcal A_sR_s=\tfrac12\langle p_s,H_s p_s\rangle,\qquad
 \mathcal A_sS_s=\langle p_s,H_s r_s\rangle .
\]
In particular the error is
\begin{equation}\label{sc:error}
 \mathcal A_s V_s-\tfrac12\|C_s\nabla V_s\|_2^2
 =-\langle p_s,H_s z_s\rangle-\tfrac12\langle r_s+z_s,H_s(r_s+z_s)\rangle .
\end{equation}

Write $P_s(x)=\int_i P_{s,i}(x_i)$, where
$P_{s,i}(a)=\lambda_i{:a^4:}_{D_s(i)}+b_i{:a^2:}_{D_s(i)}$.
Modulo constants,
\begin{equation}\label{sc:R}
 \begin{split}
 R_s(x)&=48\int_{ij}\lambda_i\lambda_j
       \big(C(i,j)^3 x_i^2-C_s(i,j)^3 x_i x_j\big)\\
 &\quad-\frac12\sum_{\ell=1}^2\frac1{\ell!}
      \int_{ij} C_s(i,j)^\ell
        P_{s,i}^{(\ell)}(x_i)P_{s,j}^{(\ell)}(x_j).
 \end{split}
\end{equation}
Indeed the Gaussian covariance of two translated polynomials
contracts their averaged derivatives of order $\ell$ with
$C_s(i,j)^\ell/\ell!$ for $\ell\ge1$. The third derivatives here
are $24\lambda_i x_i$ and the fourth derivatives are constant.
The first line thus has the precise subtraction needed for the
cube of the Green function.

\paragraph{Scale norms.}
Fix $m=128$, $\alpha=1/(4m)$, $\delta=1/100$, $\rho=9/(2m)$.
Denote the heat kernel by $h_u$. For $s\ge1$ put
\[
 M_s(x)^m=\|x\|_m^m+\int_0^{1/s}(su)^{-\alpha m}
      \int_{ij} h_u(i,j)|x_i-x_j|^m\,\frac{du}{u},
 \qquad N_s(x)=1+s^{-1/4}M_s(x).
\]
In particular $M_s$ is decreasing in $s$.
The estimates below hold with constants uniform in the graph:
\begin{align}
 \sup_i D_s(i)&\le c\sqrt s,\qquad
 \sup_i\int_j C_s(i,j)^\ell\le c s^{(\ell-3)/2}
                      \quad(\ell=1,2),\label{sc:rows}\\
 \sup_i\int_j(C(i,j)^3-C_s(i,j)^3)&\le c\log(2s),\qquad
 \left\|\int_j C_s(i,j)^3|x_i-x_j|\right\|_{L^m(di)}
       \le c M_s(x).\label{sc:increment}
\end{align}
For \eqref{sc:rows} use the free row bound of
Lemma~\ref{hm:pair} and $\partial_s D_s(i)=H_s(i,i)$.
Differentiate the cube and use
$\sup_{ij}|H_t(i,j)|\le c(1+t)^{-1/2}$ by the free square rows.
The row integral of the absolute derivative is at most $c/(1+t)$.
For the last estimate apply \eqref{hm:cube} and Jensen on the heat
row. Up to $1/s$ use H\"older with measure $du/u$ and weight
$(su)^\alpha$ against the increment in $M_s$. Above $1/s$ use
contraction and the exponential tail. For $2\le a\le m$ we also have
\begin{equation}\label{sc:smooth}
 \|H_s g\|_\infty+M_s(H_s g)\le c_a s^{-2+3/(2a)}\|g\|_a .
\end{equation}
For the supremum integrate the heat $a$-to-infinity bound against
$u e^{-(1+s)u}du$. For $w=H_s g$ bound $m-2$ powers of each
increment by $2\|w\|_\infty$. The remaining integrated square is
$2\langle w,(I-e^{-uL})w\rangle\le c s^{-4}\min(1,su)\|g\|_a^2$
by the spectral theorem and the volume bound. This gives
\eqref{sc:smooth}.

For later use, if $Y$ is a centered Gaussian with covariance bounded
by $Q_s$ in operator order, then
\begin{equation}\label{sc:normal}
 \E M_s(Y)^m\le c s^{m/4}.
\end{equation}
Indeed its diagonal is bounded by $c\sqrt s$.
The expected integrated quadratic increment against $h_u$ is
at most $2\operatorname{Tr}((I-e^{-uL})Q_s)
\le c\sqrt s\min(1,\sqrt{su})$. For the small-$u$ bound use
$Q_s\le s C^2$ in operator order. By the heat trace, the number
of eigenvalues of $L$ below $A\ge1$ is at most $cA^{3/2}$.
Splitting the dyadic spectral sum at $1/u$ gives
$\operatorname{Tr}((I-e^{-uL})C^2)\le c\sqrt u$.
The Gaussian moment formula uses the supremum variance for
$m-2$ powers and this integrated second moment for the rest.
Here $\alpha m=1/4<1/2$.

\begin{lemma}\label{sc:gradient}
For $s\ge1$, writing $N=N_s(x)$ and $\ell_s=\log(2s)$, we have
\begin{align*}
 \|p_s(x)\|_{m/3}&\le c s^{3/4} N^3,\\
 \|r_s(x)\|_{m/5}&\le c s^{1/4}\ell_s N^5,\\
 \|z_s(x)\|_{m/7}&\le c s^{-1/4+\rho}\ell_s N^7 .
\end{align*}
If $M_s(x)\le s^{1/4+\delta}$, the absolute error in
\eqref{sc:error} is at most $c s^{-3/2+\rho+10\delta}\ell_s^2$,
integrable at infinity since $\rho+10\delta<1/2$, and
$\|\nabla V_s(x)\|_{m/7}\le c s^{3/4+3\delta}$.
\end{lemma}

\begin{proof}
The local derivative of order $\ell$ of $P_{s,i}$ has norm
in $L^{m/(4-\ell)}$ at most $c s^{(4-\ell)/4} N^{4-\ell}$,
with the infinity convention at $\ell=4$.
Use H\"older and the symmetric row bounds on \eqref{sc:R}.
A gradient of the term at $\ell=1,2$ has power
$(7-2\ell)/4+(\ell-3)/2=1/4$ and degree at most five.
For the first line, split the gradient into the row difference
times $x_i$ and the increment $x_i-x_j$ against $C_s(i,j)^3$.
Both are bounded by \eqref{sc:increment}. This proves the first
two gradient estimates.

For any direction $w$ the same argument gives
\begin{align*}
 \|(\nabla^2 P_s)w\|_{m/7}
     &\le c s^{1/2}N^2\|w\|_{m/5},\\
 \|(\nabla^2 R_s)w\|_{m/7}
     &\le c N^4\|w\|_{m/3}+c\ell_s\|w\|_m+c M_s(w).
\end{align*}
Indeed for $\ell=1,2$ the Hessian power is
$(6-2\ell)/4+(\ell-3)/2=0$ and at most four factors remain.
If $w$ is evaluated at the integrated site, apply H\"older there
before the kernel bound. The first line of \eqref{sc:R} acts by
the same difference and increment estimates, now on $w$.

The derivative of $\langle p_t,H_t r_t\rangle$ is
$(\nabla^2P_t)H_t r_t+(\nabla^2R_t)H_t p_t$. For the first term
use $\|H_t\|_{a\to a}\le t^{-2}$. For the second also use
\eqref{sc:smooth} at $a=m/3$, which costs the exponent $\rho$.
The resulting $L^{m/7}$ norm is at most
$c t^{-5/4+\rho}\ell_t N_t^7$. In $T_{s,t}$ the added Gaussian
has covariance at most $Q_t$, so by \eqref{sc:normal} and
$M_t(x)\le M_s(x)$ the averaged seventh power is at most
$c N_s(x)^7$. Integrating gives the last gradient bound. In fact
the integral from $T\ge s$ onward is bounded by
$c T^{-1/4+\rho}\ell_T N_s(x)^7$. Inserting the three bounds in
\eqref{sc:error} proves the remaining statements.
\end{proof}
\section{Comparison by stopping the scale process}\label{sc:stop}

Let $\Phi$ have the law of \eqref{sc:action}, and let $B$ be an
independent Brownian motion in the weighted $L^2$ space. Use
\[
 X_s=C_s(s\Phi+B_s).
\]
Fix once and for all the continuous function $\chi$ on
$[0,\infty)$ equal to one up to $1/16$, zero from $1/8$ on, and
linear in between. On every graph put
$\chi_q(x)=\chi(q^{-1/4-\delta}M_q(x))$.

\begin{lemma}\label{sc:approx}
At every sufficiently large $q$ the probability with density
proportional to $\chi_q e^{-V_q}$ against $N(0,Q_q)$ differs from
the law of $X_q$ by $o_q(1)$ in total variation. Also
\begin{equation}\label{sc:log}
 \log \E_C e^{-U-W}
 =-V_q(0)+\log \E_{Q_q}\!\left[\chi_q e^{-(V_q-V_q(0))}\right]+o_q(1),
\end{equation}
where the expectation subscripts denote Gaussian covariances.
Both errors tend to zero uniformly under the fixed-volume bounds
of Section~\ref{sc:section}.
\end{lemma}

\begin{proof}
\emph{The true pair.}
We need a bound on the entire pair $G$:
\begin{equation}\label{sc:pair}
                       \sup_{i,j}|G(i,j)-C(i,j)|\le c .
\end{equation}
Take the reference mass of Lemma~\ref{hm:pair} with $d=0$ at a
large fixed $v$. It exceeds the bare mass in \eqref{sc:action}
by $v-1+O(\sqrt v+\log(2v)+1)$ by
\eqref{sc:rows}--\eqref{sc:increment}. Thus the required
decrement is between zero and some fixed $a_0$. Denote the
reference pair by $\Gamma$. The proof of \eqref{fr:low} applies
on this graph. Indeed the maximum argument and the Gaussian
observation there use only the graph Laplacian, bounds on the
site quartics, the square row of $\Gamma$ and
\[
 r_i^{\rm ref}+12\lambda_i\Gamma(i,i)
    -96\lambda_i\int_j\lambda_j\Gamma(i,j)^3\ge v-c .
\]
The last two conditions follow from Lemma~\ref{hm:pair} and its
proof. In particular under the uniform decrement $a_0$ with the
positive field of that proof, the mean is bounded by $M\le c$,
the connected pair $C_h$ has bounded $L^2$ rows and
$C_h\le\Gamma+a_0\Gamma C_h$ entrywise. By Griffiths comparison
and Cauchy--Schwarz,
\[
 0\le G(i,j)-\Gamma(i,j)
    \le M^2+a_0\|\Gamma(i,\cdot)\|_2\|C_h(j,\cdot)\|_2\le c .
\]
Lemma~\ref{hm:pair} and the bounded change of free resolvent
prove \eqref{sc:pair}. No time symmetry enters this argument.

\paragraph{Control under the true law.}
For $a\ge1$ and $a\le s\le2a$, the two kernels $T=sC_s$ and
$T=a\partial_s(sC_s)$ are bounded entrywise in absolute value
by $A=c(a C_a+a^2 C_a^2)$ by heat integration.
This majorant has bounded row sums, and $A C A\le c Q_a$ in
operator order by spectral calculus. Thus each linear test on
$\Phi$ given by a row of $A$ has second moment at most $c\sqrt a$
by \eqref{sc:pair}. For every fixed even $p$,
\[
               \sup_i \E |(T\Phi)_i|^p\le c_p a^{p/4}.
\]
Indeed use positivity of the even mixed moments to take the
majorant, then use zero-field Gaussian moment domination for
a nonnegative linear test. Equivalently the log moment generating
function along that test has second derivative bounded by the
zero-field variance by \cite{DSS}, which gives the same estimate
with constants depending on $p$.

For $0<u\le1/a$ the averaged second increment of $T\Phi$ against
$h_u$ is
\[
 2\operatorname{Tr}((I-e^{-uL})T^2G)\le c\sqrt a\,(au).
\]
For $C$ in place of $G$ use $I-e^{-uL}\le uL$, $LC\le I$ and
$\operatorname{Tr}(T^2)\le c a^{3/2}$ by the free square rows.
For the difference, pair the absolute kernel of
$(I-e^{-uL})T^2$ with the bounded kernel $G-C$.
Its absolute row norm is at most $c u a$ since $LT^2$ has
absolute row norm at most $ca$, by expanding $T^2$ and using
$LC_s=I-(1+s)C_s$. Cauchy--Schwarz between second and
$(2m-2)$nd moments on probability times the finite heat measure
bounds the averaged $m$th increment by $c a^{m/4}(au)^{1/2}$.
It follows that $\E M_a(T\Phi)^m\le c a^{m/4}$.
The fundamental theorem of calculus and Minkowski, using the
derivative estimate, give the same moment bound for
$\sup_{a\le s\le2a} M_a(sC_s\Phi)$.

For the Brownian part write
$C_s B_s=C_a B_s-\int_a^s C_r^2 B_s\,dr$.
For fixed $a\le r\le2a$, $C_a B_s$ and $a C_r^2 B_s$ are
martingales in $s$ with terminal covariances at $2a$ bounded by
$c Q_a$. Use \eqref{sc:normal}, Doob's inequality for the
convex norm $M_a$ and Minkowski. Altogether
\[
 \E\sup_{a\le s\le2a} M_s(X_s)^m\le c a^{m/4}.
\]
By dyadic summation, with probability $1-o_q(1)$ the true law
satisfies
\begin{equation}\label{sc:typical}
 M_q(X_q)\le q^{1/4+\delta}/16,\qquad
 M_s(X_s)<s^{1/4+\delta}\quad(s\ge q).
\end{equation}

\paragraph{The trial process.}
Under the free law, meaning $\Phi\sim N(0,C)$, the joint Gaussian
process has independent increments since for $s\le t$ its cross
covariance is $C_s(stC+sI)C_t=Q_s$. Its law is that of
$\int_0^s C_r\,dZ_r$ for standard Brownian motion $Z$.
On a fixed graph $X_s\to\Phi$ almost surely. The true law is
therefore the terminal tilt of this path law by $\exp(-U-W)$.

At $q$ start the trial law from the probability in the lemma
and run
\[
                dX_s=C_s\,dZ_s-H_s\nabla V_s(X_s)\,ds
\]
until $M_s(X_s)\ge s^{1/4+\delta}$, and thereafter set the drift
to zero. The polynomial coefficients are smooth and the stopping
region bounded on every compact time interval at fixed graph.
Before stopping, Lemma~\ref{sc:gradient} and \eqref{sc:smooth}
give
\[
 M_s(H_s\nabla V_s(X_s))
       \le c s^{-5/4+3\delta+21/(2m)} .
\]
The exponent is less than $-1$. For a later scale the norm of
this increment is only smaller. The noise from $q$ to $2a$, for
$a\ge q$, has covariance at most $c Q_a$. Applying
\eqref{sc:normal} and Doob on $[q,2a]$ in $M_a$, then summing
over $a=2^j q$, shows that with probability $1-o_q(1)$ the noise
has $M_s$ norm at most $s^{1/4+\delta}/4$ for all $s\ge q$.
The starting value contributes at most $s^{1/4+\delta}/8$ and
the integrated drift less than $s^{1/4+\delta}/4$ for $q$ large.
Thus the trial law avoids stopping with probability $1-o_q(1)$.

\paragraph{Comparison on the infinite interval.}
Let $D$ mean no stop. Relative to the free path law from $q$,
Girsanov's formula and It\^o's formula give the trial density
on $D$ as
\[
 \frac{\chi_q(X_q)}{\E_{Q_q}[\chi_q e^{-V_q}]}
 \exp\left\{-U(\Phi)-W(\Phi)+
 \int_q^\infty
 \left(\mathcal A_s V_s-\tfrac12\|C_s\nabla V_s\|_2^2\right)(X_s)\,ds
 \right\}.
\]
Indeed the stochastic exponential integrates $-\nabla V_s$
against the free increments and subtracts half its bracket.
The initial potential cancels. For justification, stop additionally
on leaving a fixed coordinate ball. Up to this extra stop the
bracket to infinity has a deterministic finite bound at each
fixed graph by bounded polynomial coefficients and
$\int_q^\infty\|C_s\|^2\,ds<\infty$. Thus the density formula is
valid on paths never leaving the ball and satisfying $D$.
Exhaust the balls. All three processes have bounded coordinates
on the half-line almost surely at the fixed graph. For the trial
process use Gaussian martingale convergence and the integrable
drift estimate above. This localization does not require a
graph-uniform exponential bound on the bracket.

On $D$ the error integral is uniformly $o_q(1)$ by
Lemma~\ref{sc:gradient}. The true expectation of
$\chi_q(X_q)\mathbf1_D$ and the trial probability of $D$ are
both $1-o_q(1)$ by the preceding estimates. Integrating the
density on $D$ therefore gives \eqref{sc:log}. Comparing the
densities on $D$ and bounding the two exceptional probabilities
gives total variation convergence, also after projection to $q$.
\end{proof}
\section{A fixed-volume convergence criterion}\label{gl:section}

Let $(M,\nu)$ be a compact metric space with finite Borel measure.
Identify graphs with partitions into cells of vanishing maximal
diameter, with graph volumes given by the cell masses of
$\nu_N=w_N\nu$, where $w_N\to1$ uniformly. Embed graph functions
as cell constants. For operator convergence, use the isometry into
$L^2(\nu)$ multiplying this embedding by $\sqrt{w_N}$, and extend
operators by zero off the range. The projections onto the ranges
converge strongly to the identity by approximation by continuous
functions.

\begin{theorem}\label{gl:theorem}
Assume the uniform heat and coefficient bounds of
Section~\ref{sc:section}. Suppose the embedded heat kernels converge
in $L^2(\nu\otimes\nu)$ at every positive time to those of a
strongly continuous symmetric Markov semigroup. Assume the
$\lambda_i,b_i$ of \eqref{sc:action} converge in measure.
Then the field laws on any finite list of strongly converging
$L^2$ smears converge to a common limit determined by these data.
For each sufficiently large fixed $q$ the quantity
\[
 \log \E_{Q_q}\big[\chi_q(x)
       \exp\{-(V_q(x)-V_q(0))\}\big]
\]
also converges to a finite common limit, with the same continuous
cutoff function on every graph as in Lemma~\ref{sc:approx}.
\end{theorem}

\begin{proof}
We suppress the graph index. At fixed $s\ge0$, $C_s$ converges
in kernel $L^p$ for $1\le p<3$. The integral of the heat kernel
over times below $\eta$ has row $L^p$ norm at most
$c_p\eta^{1-(3/2)(1-1/p)}$ by interpolation. At larger times
use the heat convergence and domination. This works equally for
the isometric embeddings and the cell kernels as $w_N\to1$
uniformly. Thus $H_s=C_s^2$ converges in trace norm. Its diagonal
converges in $L^1$ by the squared row formula. Integrating from
zero to $s$ proves trace norm convergence for $Q_s$ and $L^1$
convergence for $D_s$, hence convergence of $D_s$ in every
finite $L^p$ by boundedness. The entrywise difference
$C(i,j)^3-C_s(i,j)^3$ converges in $L^1$: factor out the bounded
kernel $Q_s$, which converges in measure, and use convergence of
the quadratic factors in $L^1$.

Couple the random inputs $Z_q$ of law $N(0,Q_q)$ by applying the
positive square roots on the common space to a single white noise,
then undoing the weight factors. The variables converge in mean
square in $L^2$. Indeed positive trace norm convergence gives
Hilbert--Schmidt convergence of the roots, by operator norm
convergence on a finite-dimensional subspace and the trace bound
on its complement. The coupled fields converge in all finite
$L^p$ norms of space and probability by interpolation with their
higher Gaussian moments using the uniform diagonal bound. The
same applies jointly to an independent increment of covariance
$C_q-C_t$ for any fixed $t\ge q$.

In the integral for $M_q(Z_q)^m$, all terms with $u\ge\eta>0$
converge in $L^1$ of probability by the heat convergence and
the moment bounds. The expected contribution below $\eta$ is
$O_q(\eta^{1/2-\alpha m})$ by the proof of \eqref{sc:normal}.
Thus the norms converge in probability, as do the cutoffs.

\paragraph{The cubic difference operator.}
At fixed $t\ge q$ consider Gaussian inputs $Z$ coupled as above
with covariance bounded by $Q_t$. We need convergence in
$L^p$ of probability and space, for every finite $p\ge2$, of
\[
 \int_j \lambda_i\lambda_j C_t(i,j)^3 (Z_i-Z_j).
\]
Truncate all three heat times below by $\eta$. The truncated
kernels are bounded and converge in every finite $L^p$.
The discarded positive kernel is bounded by
$c\int_0^\eta (1+1/u)h_u(i,j)\,du$ by the ordered-time argument.
By the Gaussian increment bound in \eqref{sc:normal}, with $p$
in place of $m$ for the moment estimate, the discarded action
has norm at most
$c_{p,t}\int_0^\eta (1+1/u)u^{1/(2p)}\,du$ by Minkowski and
Jensen. This proves the assertion. The same argument after
pairing with $Z$ proves convergence of the corresponding quadratic
forms. It never evaluates a continuum cube at a coincident pair.

\paragraph{Centered polynomials.}
The formulas for $P_q$ and \eqref{sc:R} now give convergence of
$P_q(Z_q)-P_q(0)$ and $R_q(Z_q)-R_q(0)$ in probability.
Indeed after symmetrization the first line of \eqref{sc:R}
involves the preceding difference form and the row of
$C^3-C_q^3$ multiplied by the bounded coefficients. For
$p_t(Z)$ and $r_t(Z)$ the same formulas give convergence in
every finite $L^p$ of space and probability. Here a kernel
converging in $L^1$ with uniformly bounded absolute row and
column integrals acts convergently on these random inputs.
Truncate the inputs to a common bound, use kernel $L^1$
convergence and interpolation, and control the discarded tails
by higher input moments and the row and column bounds.

For $S_q(Z_q)-S_q(0)$ use \eqref{sc:polynomials}. At each
$t\ge q$ add the same independent increment of covariance
$C_q-C_t$ to $Z_q$ and to zero. The preceding convergence
and convergence of $H_t$ give convergence in $L^1$ of the
difference of the integrands, also after averaging over the
independent noise. The bounds in Lemma~\ref{sc:gradient} and
\eqref{sc:normal} give domination on bounded $t$ intervals.
The tail beyond $T\ge q$ is bounded in $L^1$ by
$c_q T^{-1/4+\rho}\log(2T)$ by integrating the gradient tail
in the proof of Lemma~\ref{sc:gradient} along the segment
from zero to $Z_q$. This proves convergence of the centered
third polynomial.

On the support of the cutoff, each of the three polynomials
after subtraction at zero is bounded by $c_q$ by the segment
argument and Lemma~\ref{sc:gradient}. Hence the cutoff density
in the statement converges in $L^1$. Its limiting integral is
positive by \eqref{sc:normal} for large $q$. Both the claimed
logarithm and the normalized laws in this coupling therefore
have common limits at fixed $q$.

\paragraph{Removing the scale.}
The true pair has uniformly bounded operator norm by
\eqref{sc:pair} and the volume bound. For any strongly
converging sequence of tests $f_N$,
\[
 \E|\langle X_q-\Phi,f_N\rangle|^2
 \le c\|(I-q C_q)f_N\|_2^2+q\|C_q f_N\|_2^2 .
\]
Take the upper limit over graphs first. Resolvent convergence
gives the continuum expression on the right. The second term
is $O(1/q)$ and the first tends to zero by strong continuity
of the limiting heat semigroup. Compare bounded Lipschitz
tests of the finite list of smears using Lemma~\ref{sc:approx}
and then let $q\to\infty$. This proves the Cauchy criterion
across families. The second moment bound gives tightness on the
finite lists, completing the proof.
\end{proof}
\section{Convergence of subtracted log integrals}\label{vac:section}

Work at fixed total volume, with finite weighted graphs converging to a
common heat semigroup as in the scale comparison. Write $\int_i$ for
integration against the graph volume measure, with indices on an
integral indicating all the variables integrated there. Let $L$ be the
nonnegative graph Laplacian, $p_t$ its symmetric Markov heat kernel and
\[
 C=(1+L)^{-1},\qquad K=(1+q+L)^{-1},\qquad Q=C-K,\qquad D_i=Q_{ii}.
\]
All powers of individual entries below are pointwise. Assume the
embedded heat kernels converge strongly in $L^2$ for fixed positive
time and $0\le p_t\le c(1+t^{-3/2})$. Assume $b_i,\lambda_i$ converge
in measure and are uniformly bounded, $\inf_i\lambda_i$ uniformly
positive, and
\begin{equation}\label{vac:energy}
 \langle\lambda,L\lambda\rangle\le c .
\end{equation}
All constants in this section may depend on the volume. For a
Gaussian of covariance $C$ define
\begin{align*}
 U(X)&=\int_i(\lambda_i{:X_i^4:}_C+b_i{:X_i^2:}_C),\\
 W(X)&=48\int_{ij}\lambda_i\lambda_j C_{ij}^3{:X_i^2:}_C,\qquad
 F=\log\mathbb E_C e^{-U-W}.
\end{align*}
Wick ordering uses the indicated diagonal. Use the local scalar sums
\[
 A_2=\int_{ij}\lambda_i^2 C_{ij}^4,\qquad
 A_3=\int_{ijk}\lambda_i^3 C_{ij}^2 C_{jk}^2 C_{ki}^2.
\]

\paragraph{Scale inputs.}
Use the stopped comparison with its full constants. Write $V_q$
for the sum of the first three coefficients of the formal expansion
\[
 -\log\mathbb E_K\exp\{-hU(x+Y)-h^2 W(x+Y)\},\qquad Y\sim N(0,K),
\]
evaluated at $h=1$. This defines polynomials at finite graph and
requires no summability of the series. These are precisely the three
polynomials of the scale expansion. Indeed applying
$\partial_q+\tfrac12\operatorname{Tr}((1+q+L)^{-2}\nabla^2)$ to the
formal negative logarithm gives one half the squared gradient in
the covariance $(1+q+L)^{-2}$. The first three terminal coefficients
at infinity are $U,W,0$. Comparing powers gives the triangular
system for the scale polynomials with the same terminal constants.

The two inputs used here are
\begin{equation}\label{vac:inputs}
 F=-V_q(0)+
 \log\mathbb E_Q\left[\chi_q(X)\exp\{-(V_q(X)-V_q(0))\}\right]+o_q(1)
\end{equation}
uniformly on the family, and convergence of the second term for
every sufficiently large fixed $q$ to a finite common value.
Use the same continuous cutoff of the scale norm on every graph,
with the two thresholds of the stopped comparison. For the latter
claim use the proof of the fixed-scale convergence criterion,
centering the third polynomial at zero. In the integral on a
bounded interval of scales, use zero as another initial input
and the same coupling of the Gaussian increments. The increment
covariance $C_q-C_t$ is bounded by $Q_t$ in operator order, as
for the argument with the random initial input. For the tail,
integrate the gradient along the segment from zero to that input.
The integrable gradient bound gives the same vanishing error as
for centering at an independent copy. The other terms are already
centered at zero. This proves the stated convergence under the
same graph hypotheses.

\begin{lemma}\label{vac:lemma}
Under the graph hypotheses above, with the two scale inputs
of \eqref{vac:inputs},
\[
                         F-12 A_2+288 A_3
\]
has a finite limit depending only on the common limiting heat
semigroup, volume measure and coefficients.
\end{lemma}

\begin{proof}
It suffices by \eqref{vac:inputs} to prove convergence of
$V_q(0)+12 A_2-288 A_3$ for each large fixed $q$. The uniform
$o_q(1)$ then gives the Cauchy criterion across the graph families.

\paragraph{The three coefficients.}
Set $\beta_i=b_i-6\lambda_i D_i$. At covariance $K$, the Wick
coefficients of $U$ at degrees four and two are $\lambda,\beta$.
The constant is the first coefficient below. Write $V_q(0)=P+S+T$,
where direct contraction gives
\begin{align*}
 P&=\int_i(3\lambda_iD_i^2-b_iD_i),\\
 S&=-48\int_{ij}\lambda_i\lambda_j C_{ij}^3 D_i
       -\int_{ij}\beta_i\beta_j K_{ij}^2
       -12\int_{ij}\lambda_i\lambda_j K_{ij}^4,\\
 T&=\tfrac43\int_{ijk}\beta_i\beta_j\beta_k K_{ij}K_{jk}K_{ki}
     +12\int_{ijk}\lambda_i\beta_j\beta_k K_{ij}^2 K_{ik}^2\\
 &\quad+96\int_{ijk}\beta_i\lambda_j\lambda_k
       \left(K_{ij}K_{ik}K_{jk}^3-K_{ij}^2 C_{jk}^3\right)\\
 &\quad+288\int_{ijk}\lambda_i\lambda_j\lambda_k
                        K_{ij}^2 K_{jk}^2 K_{ki}^2 .
\end{align*}
In fact $S=\mathbb E_K W-\operatorname{Var}_K(U)/2$ and
$T=-\operatorname{Cov}_K(U,W)+\mathbb E_K(U-\mathbb E_K U)^3/6$.
For three Wick factors of degrees $r,s,t$, the numbers of lines
between each pair are determined by the three degrees. The
multiplicity is $r!s!t!$ divided by the product of the factorials
of those three line counts. The degree triples $222,422,442,444$
give the four positive coefficients after permutations and division
by six. These identities allow coincident sites.

\paragraph{Kernel bounds.}
Constants may depend on fixed $q$. The heat representation gives
uniformly bounded square rows for $C,K$, convergence in $L^2$ of both
kernels, and convergence of $Q$ and $D$ in every finite $L^p$ with
a uniform supremum bound. For the diagonals use
$Q=\int_0^q(1+s+L)^{-2}\,ds$ and squared rows.
Set $r=2^{-j}$ for $j\ge0$. Decompose $C=\sum_r C_r$ by integrating
$e^{-t}p_t$ on $[r^2/4,r^2)$, extending the top interval to infinity.
Use the analogous slices of $K$ with the extra factor $e^{-qt}$.
For $1\le m\le4$ assign a product of $m$ slices to its smallest
scale $r$ and denote the resulting piece of $C^m$ by $H_{m,r}$.
Then
\begin{equation}\label{vac:dyadic}
 0\le H_{m,r}\le c_m r^{1-m} C_r,\quad
 \|H_{m,r}\|_\infty\le c_m r^{-m},\quad
 \sup_i\int_j H_{m,r}(i,j)\le c_m r^{3-m}.
\end{equation}
Indeed $\|C_r\|_\infty\le c/r$, the sum of the larger slices
has the same bound and each row integral of $C_r$ is at most
$c r^2$. All these bounds apply also to $K$.
Every finite truncation thus converges by heat convergence
and boundedness. We use absolutely summable integrated tails.

For later use, the heat representation and \eqref{vac:energy} imply
\begin{align}
 \int_{ij} C_r(i,j)(\lambda_i-\lambda_j)^2 &\le c r^4,\label{vac:diff}\\
 \int_{ij} C_r(i,j)(D_i+D_j-2Q_{ij}) &\le c_q r^3,\label{vac:Q}\\
 \int_{ij} C_r(i,j)\int_k(K_{ik}-K_{jk})^2 &\le c_q r^3.\label{vac:K}
\end{align}
For \eqref{vac:diff} use $1-e^{-tL}\le t L$ as a form. For
the other two, the corresponding heat integrands are twice
$\operatorname{Tr}((1-e^{-tL})Q)$ and
$\operatorname{Tr}((1-e^{-tL})K^2)$ with operator powers.
Both are $O_q(\sqrt t)$ for $0<t\le1$ since the two covariance
operators are bounded above by $c_q(1+L)^{-2}$. Indeed there
are at most $c M^{3/2}$ eigenvalues below $M\ge1$ by the heat
trace, so splitting the spectral sum at $1/t$ proves the bound.

\paragraph{Terms of order two.}
In $S$ replace $K_{ij}^4$ by $C_{ij}^4-4C_{ij}^3 Q_{ij}$ up to
convergent terms with at most two powers of $C$ and bounded
remaining factors. The mixed cubic terms combine after symmetrization
into
\[
 -24\int_{ij}\lambda_i\lambda_j C_{ij}^3
                        (D_i+D_j-2Q_{ij}).
\]
Their absolute contribution at scale $r$ is $O_q(r)$ by
\eqref{vac:dyadic} and \eqref{vac:Q}. The remaining quartic
integral together with $12 A_2$ is
$6\int_{ij}(\lambda_i-\lambda_j)^2 C_{ij}^4$, also summable
by \eqref{vac:diff}. Thus $P+S+12 A_2$ converges.

\paragraph{Terms of order three.}
In the term with coefficient 96 the replacement of $K_{jk}^3$
by $C_{jk}^3$ costs a convergent integral: the difference is
bounded by $c_q C_{jk}^2$, with the integral over $i$ of
$K_{ij}K_{ik}$ bounded. For tails in either remaining factor
use the vanishing square row norm of its small-scale part.
Symmetrizing in $j,k$ leaves
\[
 -48\int_{ijk}\beta_i\lambda_j\lambda_k
                C_{jk}^3(K_{ij}-K_{ik})^2 ,
\]
whose tail is controlled by \eqref{vac:K}. For a fixed truncation
of the cubic kernel, $L^2$ convergence suffices in the other
two factors. The terms with coefficients $4/3$ and 12 converge
by the same square row bounds and truncation.

Finally take the triangle of squared kernels. When the three
edge scales are $r\le s\le t$, the integrated absolute bound
is $c rs/t^2$: use the supremum on the largest scale and integrate
the remaining two edges as a tree. Its sum at fixed $t$ is
bounded. Replacing each $K^2$ by $C^2$ in turn gives a convergent
difference, because the changed edge is bounded by $c_q C$
and therefore gains its own scale, at most $t$, in that estimate.
For the remaining triangle use
\[
 \frac{\lambda_i^3+\lambda_j^3+\lambda_k^3}{3}
          -\lambda_i\lambda_j\lambda_k
 =\frac{\lambda_i+\lambda_j+\lambda_k}{6}
   \big((\lambda_i-\lambda_j)^2+(\lambda_j-\lambda_k)^2+
                         (\lambda_k-\lambda_i)^2\big).
\]
Each difference is controlled by the two tree differences.
For a tree edge at scale $r$ its integrated estimate with
the squared difference is $O(r^3)$ instead of $O(r)$, by
\eqref{vac:dyadic} and \eqref{vac:diff}. This gains at least
a factor $t^2$ in the upper bound after summing the smaller scales.
By symmetry the average of the three local cubes gives precisely
$A_3$. Thus $T-288 A_3$ converges, proving the claim.
\end{proof}

\paragraph{Cancellation in a pressure comparison.}
On a common graph any fixed signed combination of the $F$'s for
which the corresponding sums of the squares and cubes of the
quartic coefficients vanish at every site has a common limit under
the hypotheses above. On a time-translation invariant cylinder
one can also subtract the time average of the constant-profile
pressures, using the same period. Both scalar row sums are independent
of time. The scalar terms therefore cancel exactly before passing to
the limit. For a continuum of frozen parameters this uses uniform
convergence on a compact parameter set, which follows by the
sequential criterion if the hypotheses hold along every convergent
parameter sequence with uniform bounds. Neither conclusion estimates
the dependence of the finite part on increasing volume.
\section{Two approximations on one compact space}\label{chart:section}

For this section fix $R$ large. Constants in the convergence
arguments may depend on $R$. Use physical time and write
\[
 L_0=R\log 5,\qquad T=2L_0,\qquad p(t)=\exp(\min(t,T-t)/R).
\]
Let the manifold be the product of the time circle of length $T$
and $S_R^2$, with cylinder metric $c$ and volume $dc$.
Choose a fixed width $\ell>0$ and $L_0>10\ell$. Let $f$ be a
smooth positive periodic function of time equal to $p$ off the
$\ell$-neighborhoods of $0,L_0$. One can smooth the two corners
of $\min(t,T-t)$ inside those neighborhoods with bounded first
and second derivatives, giving a positive uniform lower bound on
$f$ and first and second derivatives of $f$ of order $O_\ell(1/R)$.
Use
\[
                g=f^2 c,\qquad dm=f^3 dc .
\]
In each of the two open arcs away from the neighborhoods,
$z=p(t)y$ with $y\in S_R^2$ gives an isometry into a separate
Euclidean annulus, since $|dz|^2=p(t)^2 c$. On the second arc
one uses reversed time. We will need both copies to have ordinary
cubic grids on the support of a change of coefficients. The
fixed widths below can be enlarged independently as long as
successive boundaries have fixed positive separations.

\begin{lemma}\label{chart:graphs}
There are two graph families satisfying the heat hypotheses
of Theorem~\ref{gl:theorem}, with limit given by the nonnegative
metric Laplacian $L_g$ on $L^2(dm)$.
\begin{enumerate}
\item The product ring graph of Section~\ref{rh:section} with
the time grid, site volumes multiplied by $f_i^3$ and conductances
by $\sqrt{f_i f_j}$ at the two endpoints. The three mesh sizes
tend to zero.
\item The intrinsic Voronoi graphs constructed below, with
ordinary cubic grids of dyadic spacing $h\downarrow0$
on both arcs at time distances greater than $3\ell$ from the
corners. In either such region its volumes are $h^3$ and the
conductances are $h$ on the six nearest-neighbor edges.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Ring graph.}
Use cells centered at the grid points, with meridian cells as in
Section~\ref{rh:section}. Their masses for $dm$ agree with the
modified site volumes up to a ratio tending to one uniformly.
At $f=1$ the product heat upper bound follows from
Lemma~\ref{rh:heat} and the time heat bound. It gives the Nash
inequality
\[
 \|v\|_2^{10/3}\le C\|v\|_1^{4/3}
                   (\mathcal E(v)+\|v\|_2^2)
\]
for the graph energy $\mathcal E$. Indeed split the square norm
using the heat operator of the Laplacian plus one at time $s$.
The two terms are bounded by $s(\mathcal E(v)+\|v\|_2^2)$ and
$C s^{-3/2}\|v\|_1^2$, then optimize. Comparison transfers this
inequality to the changed weights. Differentiating the square
norm under the semigroup as in Lemma~\ref{rh:heat} gives the
required $C(1+s^{-3/2})$ heat bound.

Bounded square norm and energy give compactness in $L^2(dm)$
of the cell extensions, with limits in $H^1$. Indeed use the
spatial interpolants of Lemma~\ref{rh:heat} and interpolate
linearly in time. The time derivative is bounded in $L^2$ by
the corresponding graph differences using the same spatial
norm comparison. The interpolants thus have bounded $H^1$ norm.
Their $L^2$ distance squared from the cell extensions is at most
the energy times a constant times the largest of the squares
of the time step, meridian step and $R$ times the longitude step.
On a rectangular strip, compare the interpolated value with the
cell value by at most three successive edges, integrate the square
bound and use the weight comparisons of Lemma~\ref{rh:heat}.
Each edge enters boundedly many times. On a cap the additional
difference from the ring average is controlled by the same circle
Poincar\'e estimate multiplied by the squared meridian step.
Compact Sobolev embedding gives the assertion.

On samples of smooth functions supported away from the poles the
graph Laplacian converges uniformly to $L_g$. The centered
meridian fluxes give $-r^{-1}\partial_s(r\partial_s)$ with
$r=r(s)$ of Section~\ref{rh:section}, and longitude gives
$-r^{-2}\partial_\theta^2$, both with factor $f^{-2}$.
Taylor expansion of the time differences with conductance factor
$\sqrt{f_i f_j}$ gives $-f^{-3}\partial_t(f\partial_t)$.
These tests are dense in $H^1$. Near each pole use a cutoff
rising from zero to one between meridian distances $\eta^2$ and
$\eta$ linearly in log distance. Its energy is $O(1/|\log\eta|)$
since the area element is $O(s\,ds\,d\theta)$ there. Apply this
to smooth functions and approximate the cutoff by smooth ones.

For any sequence of right sides converging weakly in $L^2$, the
solutions for the graph Laplacian plus one have bounded square
norm and energy. Test against the preceding samples and pass to
any strongly converging subsequence. The limit is the unique
weak solution for $1+L_g$ by density. This proves convergence
of the entire sequence, including when right sides in the common
space are first projected using the embeddings of
Theorem~\ref{gl:theorem}.

\paragraph{A graph with two exact cubic charts.}
Use a maximal $h$-separated set in the \emph{quotient metric}
of $g$, seeded by the points of the two dyadic cubic grids in
the charts at time distances greater than $2\ell$ from the
corners. For small $h$ the seed points are mutually separated
by at least $h$: each has a Euclidean neighborhood of fixed
radius and the two sets have a fixed positive gap. Take intrinsic
Voronoi cells in $g$, with their metric volumes as site weights.
For distinct centers $i,j$ with common face $A_{ij}$ use
conductance
\[
                    c_{ij}=\frac{|A_{ij}|_g}{d_g(i,j)} .
\]
In the smaller charts of the statement no additional centers
are possible for sufficiently small $h$, since every point there
is within $\sqrt3 h/2$ of a prescribed vertex. All distances
involving relevant cells there are Euclidean, giving the stated
cubic weights.

Each cell contains the metric ball of radius $h/2$ and lies in
the closed ball of radius $h$. Neighbors lie within $2h$ and
their number is bounded by packing. To check the face geometry,
use normal coordinates $v$ at $i$ and let $a$ be the coordinate
of $j$. In $|v|\le3h$,
\[
 \nabla_v\frac{d_g(v,i)^2-d_g(v,j)^2}{2|a|}
                    =\frac{a}{|a|}+O(h).
\]
This follows from smoothness of squared distance near the diagonal
and its quadratic Taylor part $|v-a|^2$ jointly at zero, since
$|a|\ge h$. The bisector is a graph with bounded slope over its
orthogonal projection. Each face has area $O(h^2)$ and normal
within $O(h)$ of $a/|a|$ in these coordinates. Triple ties have
zero surface measure. Indeed in normal coordinates at a tie,
the three equal-length vectors to distinct nearest sites cannot
be collinear, so the bisector gradients are independent there.
These facts give the usual face flux formula by the divergence
theorem for sets of finite perimeter, or locally by intersection
of the smooth sublevel sets, whose boundaries meet pairwise in
sets of surface measure zero.

For cell constants $F$ with graph values $v_i$ the total variation
is at most $\sum_{\{i,j\}} |A_{ij}|_g |v_i-v_j|$, bounded by
$C\mathcal E(v)^{1/2}$ by Cauchy--Schwarz. Indeed
$\sum_j |A_{ij}|_g^2/c_{ij}$ over nonempty faces of positive area
is bounded by a constant times the volume of cell $i$.
On the fixed compact manifold apply the three-dimensional
bounded variation inequality
$\|U\|_{3/2}\le C(\operatorname{TV}(U)+\|U\|_1)$ to $|F|^4$.
Each jump is bounded by
$4(|v_i|^3+|v_j|^3)|v_i-v_j|$, giving
\[
 \|F\|_6^4\le C\|F\|_6^3(\mathcal E(v)^{1/2}+\|F\|_2).
\]
This proves the Nash inequality by interpolation and thus the
heat bound. Bounded energy and square norm give compactness in
$L^1$ by the bounded variation compactness theorem, hence in
$L^2$ by the $L^6$ estimate.

For a smooth test $\psi$ the integral of $L_g\psi$ over cell $i$
is the sum of its negative outward fluxes over the faces.
The directional difference across a face agrees with the metric
normal derivative there up to $O(h)$ by the normal estimate and
Taylor expansion. The integrated discrepancy per face is
$O(h|A_{ij}|_g)$ and antisymmetric. Paired against $v_i$ and
summed this gives an error at most $C h\mathcal E(v)^{1/2}$
by the same face bound. Thus the resolvent solutions for weakly
converging right sides converge strongly also for this graph.
Every subsequential limit solves the continuum equation in
distributions, with uniqueness in $L^2$ by elliptic regularity.

\paragraph{Heat convergence.}
For either graph family the weak-to-strong assertion for varying
right sides implies operator norm convergence of the embedded
resolvents by compactness of the limit resolvent. Otherwise
extract a weakly convergent subsequence of unit norm witnesses.
Continuous functional calculus with value zero on the added
zero eigenspace now gives operator norm convergence of each
positive-time heat operator. To improve this to Hilbert--Schmidt
convergence at time $u$, factor at $u/2$ and subtract the two
products. The half-time operators have uniformly bounded
Hilbert--Schmidt norms by integrating the time-$u$ diagonal,
and the limit inherits the bound by finite-rank testing.
This proves the required strong kernel convergence.
\end{proof}
\section{Matching the physical annuli}\label{match:section}

Continue in the geometry of Section~\ref{chart:section}. Let $a(t)$
be a positive Lipschitz time profile on the circle of length $T$.
Use the latitude model in physical cylinder units, with quartic
$\lambda a(t)$ and residual quadratic coefficient $d_R(a(t))/2$
in the convention of Section~\ref{fp:section}. Both the Wick
ordering and the cube subtraction are computed on the infinite
time line at mass one. The cube uses the coefficient at its base
point twice. The physical profile is $a=p$. For comparison with it
we will also use profiles equal to $p$ except inside compact
subsets of the exact charts with fixed positive buffers.

Use $Y$ for the cylinder field and write $Y=\sqrt f\,X$.
In each exact chart the physical smears of $X$ use Euclidean
volume. In particular a smear with test $\psi(z)$ there is the
smear of $Y$ with test $f^{5/2}\psi(fy)$ in cylinder volume.
Write
\[
 d_\infty(c_0)=-1+c_0^2(1+\mu)-\frac{3\lambda}{\pi}c_0(1-c_0)
                         -\frac{6\lambda^2}{\pi^2}c_0^2\log c_0 .
\]

\begin{theorem}\label{match:theorem}
On the two graphs of Lemma~\ref{chart:graphs} one can choose the
following actions with identical limiting coefficients in the sense
of Theorem~\ref{gl:theorem}.
\begin{enumerate}
\item On the transformed ring graph use the stated action on $Y$,
expressed in $X$.
\item On the other graph use exactly the infinite cubic lattice
subtractions on smaller annuli inside the exact charts, with
quartic $\lambda c_0$, $c_0=a/p$, and residual mass
$d_\infty(c_0)$ against free mass one. Thus for $a=p$ one has
the action of \cite[(1.1)]{G} at zero field on these annuli.
When comparing two profiles differing only in their interior,
the remaining bare action can be kept fixed.
\end{enumerate}
Here the infinite cubic subtractions also use the quartic at the
base point twice. Consequently the normalized laws have the same
limits on finite lists of bulk smears. This includes first taking
continuous longitude and time at fixed ring count, then increasing
that count. All these conclusions at fixed geometry hold along
uniformly converging sequences of profiles with common Lipschitz
and positive upper and lower bounds.
\end{theorem}

\begin{proof}
\emph{The ring mass.}
Let $F$ be the free mass-one line covariance and $F_T$ its
periodization in time, using first the graph kernels. For the
untransformed ring space use volume $dc$, with site indices in
graph formulas. The specified bare mass is
\[
 1+d_R(a_i)-12\lambda a_i F(i,i)
              +96\lambda^2 a_i^2\int_{\rm line} F(i,j)^3\,dc_j .
\]
The transformation gives volume $dm_i=f_i^3 dc_i$, kinetic
Laplacian $L_N$ as in the first graph of
Lemma~\ref{chart:graphs}, and quartic $k_i=\lambda a_i/f_i$.
The free mass-one term together with the kinetic term induces
$L_N+V_N$, where, writing $L_c$ for the product graph Laplacian,
\[
 V_N(i)=f_i^{-5/2}[(1+L_c)\sqrt f]_i
 \longrightarrow V=f^{-5/2}(1-\partial_t^2)\sqrt f
\]
uniformly. This follows by matching the off-diagonal entries
and evaluating on constants. Put
\[
 C_N=(1+L_N)^{-1},\qquad
 K(i,j)=\frac{F(i,j)}{\sqrt{f_i f_j}},\qquad
 K_T(i,j)=\frac{F_T(i,j)}{\sqrt{f_i f_j}} .
\]
Here $K_T$ is the kernel of $(L_N+V_N)^{-1}$ in volume $dm$.
For $K$ on a period use the nearest time lift from the first
point, splitting symmetric ties when needed.
The transformed bare mass is
\[
 1-12k_i C_N(i,i)+96 k_i\int k_j C_N(i,j)^3\,dm_j+e_i
\]
with the exact remainder
\begin{equation}\label{match:ring}
 \begin{split}
 e_i={}& V_N(i)-1+ f_i^{-2} d_R(a_i)
                         +12 k_i(C_N(i,i)-K(i,i))\\
 &+96\left(k_i^2\int_{\rm line} F(i,j)^3\,dc_j
                  - k_i\int k_j C_N(i,j)^3\,dm_j\right).
 \end{split}
\end{equation}
Thus $b_i=e_i/2$ in \eqref{sc:action}.

\paragraph{Limits of the differences.}
We show that $e_i$ stays bounded and converges in measure at
fixed $R$. In the continuum expressions below, differences of
singular integrals are taken with a common exclusion of a shrinking
neighborhood of the first point.
The resolvent identity gives
$C_N-K_T=C_N(V_N-1)K_T$. The kernels on the right have uniformly
bounded square rows by the heat bound and the weight change, and
converge strongly in $L^2$ by Theorem~\ref{gl:theorem}'s kernel
estimates and Lemma~\ref{chart:graphs}, including the product
case $f=1$. Thus the difference is uniformly bounded, and its
diagonal converges in $L^1$ by the row product formula.
The limiting row product is continuous: the resolvents send
$L^2$ to $H^2$ by elliptic regularity on this smooth compact
space, hence to a H\"older space by Sobolev embedding, giving
continuity of the rows in $L^2$.

The omitted images in $F_T-F$ are uniformly bounded and converge
in $L^1$, including the diagonal separately. Indeed for heat time
$s\le1$ their time heat densities sum to at most $C_R\sqrt s$
as in Section~\ref{rl:section}. Multiply by the spatial supremum
$C(1+s^{-1})$ and integrate against $e^{-s}$, using boundedness
above time one. For each fixed positive heat time the line and
periodic time kernels converge by the Fourier formula, uniformly
on compact displacements, using the quadratic lower bound for
the dispersion. The omitted images beyond displacement $B$ have
sum tending uniformly to zero at fixed heat time by splitting the
walk in half, using the periodic supremum on one half and the
tail bound $O(s/B^2)$ on the other. Spatial heat kernels converge
in $L^2$ by integrating the product heat kernel in the second
time variable. Their diagonals converge in $L^1$ by the squared
half-time row formula. This proves the image assertions, including
$L^1$ convergence of the sum of the individual cubed omitted
resolvent images by their uniform bound and tail control.

For the cubic bracket in \eqref{match:ring}, keep those omitted
images separately. On the nearest period the conversion from
$F^3 dc_j$ to $K^3 dm_j$ introduces $(f_i/f_j)^{3/2}$, differing
from one by at most a constant times the circular time separation.
The change from $K^3$ to $C_N^3$ now costs a bounded difference
kernel times quadratic factors converging in $L^1$.
Replacing the second $k_i$ by $k_j$ costs one time displacement
as well. To justify convergence with this extra displacement,
use \eqref{hm:cube} for $C_N$ with the shortest heat time below
$\eta$. In the time coordinate the two jump rates of $L_N$ are
$\varepsilon^{-2}f_i^{-3}\sqrt{f_i f_{i\pm1}}$ with difference
$O_R(\varepsilon^{-1})$. The lifted drift and quadratic variation
rate are bounded. Thus the expected time displacement is at most
$C_R(\sqrt s+s)$ by the martingale decomposition. The short-time
contribution is $O_R(\sqrt\eta)$ in absolute row integral.
Above $\eta$ use boundedness and heat convergence. The same
argument for $K$ follows by its bounded difference from $C_N$.
This proves the required convergence, including uniform row
bounds for these differences. Denote the limiting remainder by $e$.

\paragraph{The cubic chart.}
On the second graph sample $k=\lambda a/f$ at cell centers.
Start with cell averages of $e$ for the base remainder.
On slightly smaller annuli inside the exact charts prescribe
instead the cubic bare mass, keeping a fixed positive buffer to
the noncubic region. More precisely let $E^h$ be the infinite
cubic kernel of $1-\Delta_h$ in mesh volume. For the physical
profile and each test profile the desired remainder on these
annuli against the second graph's own $C_N$ is
\begin{equation}\label{match:cubic}
 \begin{split}
 &d_\infty(c_0)+12 k_i(C_N(i,i)-E^h(0))\\
 &\qquad+96\left(k_i^2\int_{h\mathbb Z^3} E^h(z)^3\,dz
                         - k_i\int k_j C_N(i,j)^3\,dm_j\right).
 \end{split}
\end{equation}
Here $dz$ in the lattice integral has weights $h^3$.

Fix a radius $r_0>0$ such that the $4r_0$ neighborhood of the
prescribed annuli is still exactly cubic. For a first point there
and a second within $r_0$, the two free heat kernels differ at
$s\le1$ by at most $C_R s^{-3/2}s^2$. To see this remove
paths exiting the ball of radius $2r_0$ about the first point.
The killed kernels agree. For an exit before half time use the
heat supremum on the second half, and reverse paths to handle
an exit in the second half. A cubic walk in the lift must move
distance at least $r_0$, with probability at most $C_R s^2$.
For $s\ge h^2$ use Doob and the fourth moment $O(s^2+h^2s)$.
For $s<h^2$ at least $j=\lceil c_R/h\rceil$ jumps are needed,
and the Poisson bound $(6s/h^2)^j/j!$ is at most $C_R s^2$
for small $h$. The same probability bound controls the row mass
outside the $r_0$ neighborhood by the first exit.

Hence the local Green difference is bounded. The diagonal
converges in $L^1$ by the half-time row formula, Fourier
convergence for the cubic heat kernel and dominated integration
of the differences. The same arguments at pairs give the
continuous regular part of $C_g-E$ near the diagonal, with
$C_g=(1+L_g)^{-1}$ and $E(z)=e^{-|z|}/(4\pi|z|)$.
Indeed the local heat difference bound passes at each positive
time and then everywhere there by continuity. Thus its integral
near time zero converges uniformly. The corresponding cubic
difference converges in $L^1$ by convergence of the square
factors. The change of the second coefficient costs at most
a Lipschitz constant times displacement, integrable by
\eqref{hm:cube} and the cubic walk first moment $O(\sqrt s)$.
Outside the local ball the short-heat tails vanish by the exit
estimate. At positive truncated heat times use heat convergence,
with tightness at infinity on the infinite grid by the second
walk moment and the exponential heat weight. This proves
convergence in measure of \eqref{match:cubic} and uniform
boundedness of its absolute row costs.

\paragraph{Equality of the finite parts.}
On the chart $f=p$, and
$V=p^{-2}(1-1/(4R^2))$. In the units of
Lemma~\ref{fp:main}, the diagonal of $E-K$ is $B_R(p)/p$
and
\[
      \int_{\R^3} E(z)^3\,dz-\int_{\rm line} F(i,j)^3\,dc_j
                          =J_R(p)
\]
with a common local exclusion. Indeed writing the second point
as $p p' y$ with $p'=\exp(\tau/R)$ relative to the first, volume
contributes $(p p')^3$ and the three kernels contribute
$(p\sqrt{p'})^{-3}$. This leaves $(p')^{3/2}$ as in that lemma.
Reverse the relative time on the second arc. Subtracting the
limiting formulas \eqref{match:ring} and \eqref{match:cubic}
cancels the shared two-vertex term. Equality follows from
\[
 V-1+p^{-2}d_R(a)+12\lambda(a/p) B_R(p)/p
             -96\lambda^2(a/p)^2 J_R(p)=d_\infty(a/p),
\]
by direct substitution. In particular $d_\infty(1)=\mu$.

Keep the exterior bare mass for the base when the test has
support of its change strictly inside the prescribed annuli.
The exterior remainder must then change by
$-96k_i\int (k_j^{\rm test}-k_j^{\rm base})C_N(i,j)^3\,dm_j$.
The same change occurs in the limiting ring remainder, since
the local terms there are unchanged. To bound these rows uniformly
from exterior points choose a smooth nonnegative $\psi$ equal
to one on the support of the coefficient change and supported
strictly inside the prescribed annuli. Its samples satisfy
$\|L_N\psi\|_\infty\le C_R$, since all nonzero differences
are in the exact cubic grid. For exterior $i$ we have
\[
 (e^{-sL_N}\mathbf1_{\operatorname{supp}(k^{\rm test}-k^{\rm base})})(i)
 \le(e^{-sL_N}\psi)(i)\le C_R s
\]
by integration of the semigroup derivative. Hence in
\eqref{hm:cube} heat times below $\eta$ contribute at most
$C_R\eta$. At larger times strong kernel convergence gives
convergence in measure. Thus the limiting compact coefficients
agree globally for each of the two profiles. The quartic Dirichlet
energies are bounded at fixed geometry by the Lipschitz bounds,
on the Voronoi graph by summing conductance times squared edge
length and on the ring graph by the time differences.

Apply Theorem~\ref{gl:theorem}. All the weighted difference
estimates just given are uniform at fixed geometry for the stated
profile bounds. For the iterated continuous longitude and time
limit, at each fixed ring count the proof of Lemma~\ref{rl:limit}
gives joint convergence of the free bulk smears and the interaction:
truncate the smears in longitude with vanishing $L^2$ error by
the mode bound and apply the finite list path convergence.
Uniform integrability of the weights and positivity of their
limiting integral give convergence of normalized expectations
of bounded continuous tests. Thus we may make a diagonal choice
of the two meshes at each ring count with errors tending to
zero on any fixed finite set of these tests, with
$\varepsilon\le R\delta$. This proves the theorem.
\end{proof}

\begin{lemma}\label{match:bulk}
For $a=p$, let $Q$ denote the limiting first-arc marginal of
the normalized loop law in physical units on $1.9R<|z|<3.1R$.
For any locally normal
\emph{Gibbs solution} $P$ of \cite{G}, restricted to this region,
\[
                         P\le e^{C R^2}Q
\]
for all sufficiently large $R$, with $C$ independent of $R$
and $P$. The assertion holds also in translated coordinates.
\end{lemma}
\begin{proof}
Use the exact cubic graph in Theorem~\ref{match:theorem}.
For all sufficiently large $R$ we can prescribe the physical
mass on $1.45R<|z|<4.15R$. Condition outside
$1.6R<|z|<4R$. There the conditional equation is exactly the
lattice equation of \cite{G}. With probability tending to one
at fixed $R$ all spins of this latter annulus and its neighboring
exterior layers obey the cut $1/h$. Indeed the graph pair differs
from the free pair by a bounded kernel by \eqref{sc:pair}, and
the local free diagonal is $O_R(1/h)$ by the cubic comparison
and Fourier inversion. Single-site sub-Gaussian tails and a
union bound over $O_R(h^{-3})$ sites prove the assertion.
Thus imposing the cut on this set costs vanishing total variation.

By \cite[Proposition~5.1]{G} the Gibbs solution is a limit of
cubic boxes with possibly mixed boundary data. Compare both
approximations through a common periodic lattice torus of
sufficiently large fixed dyadic side at this $R$.
For the boxes and torus use \cite[Lemma~2.1]{G} to restrict to
admissible data and impose the cut on the annulus. Conditional
on the exterior neighbors each cut law has the same interior
kernel as the cut torus at those pins. Compare on the two
separating layers immediately outside the observation annulus.
They have a cover by $O(R^2)$ cubes of fixed side at most $1/4$
separated by at least that side from all conditioning pins.
By \cite[Proposition~2.2]{G} their density ratios are bounded
by $\exp(C R^2)$, in either direction and also for mixtures.
Conditioning on the two layers propagates this comparison inside.
The fixed reference torus has a unique limit by
\cite[Proposition~3.2]{G}, so the two comparisons pass on bounded
continuous cylinder tests even with different mesh subsequences.
Use determination on finite projections to obtain the measure
inequality. To see that $Q$ is a law on $H^{-3}_{\rm loc}$,
take a countable family of smooth smears separating points.
Their consistent limits define a probability on the countable
product. The upper comparison with the torus passes from
cylinder sets to the product sigma field by a monotone class
argument. The evaluation map from $H^{-3}_{\rm loc}$ is Borel
with Borel image and inverse on that image, by the standard
Borel isomorphism theorem for injective Borel maps. The torus
law is carried by this image, hence so is the product-space
law just constructed. Adjoining any further finite list of
smears gives the same identification by the same domination.
The earlier fixed-volume estimates are
used only in errors removed before increasing $R$.
Translation of the chart is allowed by Lemma~\ref{cov:lemma}.
\end{proof}
\section{Transport of pressure differences}\label{tr:section}

Here are details of the scalar terms required in addition to
identification of the probability laws. We use the two graph families
on the same compact geometry, their local heat comparison and the
matching of the bounded quadratic remainders as inputs. We work at
fixed $R$. Use $dm=f^3 dc$ for the common volume, $dc$ for the
cylinder volume, and $C=(1+L)^{-1}$ for the common graph reference.
On the two flat charts $f=p$ is the geometric dilation. For a test
profile $a$, the physical quartic is $k=\lambda a/p$. The kinetic
operator and the coordinate change are the same for both profiles
in any comparison. The changes are supported in compact subsets
of the exact charts. We use Lipschitz profiles at fixed $R$.
The observations about flat tori below also apply without any
change of metric.

\subsection{Local conventions}

At a site let $K$ denote a local reference. Use symbols
$\gamma_K,j_K,h_K,t_K$ for its diagonal, cube row, fourth row and
triangle row, respectively. A triangle row integrates the product
of the three squared kernels in the two vertices other than its
base. For the flat convention $E$ these are the infinite cubic
lattice rows of mass one. For the cylinder let $F$ denote the
mass-one infinite time line kernel. In physical coordinates, the
local kernel and the rows in question are
\begin{equation}\label{tr:convention}
 K_{ij}=\frac{F_{ij}}{\sqrt{f_i f_j}},\qquad
 \gamma_K=\gamma_F/f_i,\quad j_K=j_F,\quad
 h_K=h_F/f_i,\quad t_K=t_F .
\end{equation}
For instance $k^2 h_K\,dm=(\lambda a)^2h_F\,dc$.
The line kernel uses the near lift in a neighborhood of each base
point. The definitions of the complete rows on the right use the
whole line.

Use the local interaction density
\[
 k{:X^4:}_K+(b+48k^2j_K){:X^2:}_K
\]
and add $-12k^2 h_K+288k^3 t_K$ to the log integral per unit volume.
Here $b$ includes half the change of the free mass to use the common
Gaussian with covariance $C$. In the cylinder case
$b=(V-1+f^{-2}d_R(a))/2$ with the graph potential $V$ of the
conformal transformation. On an exact Euclidean chart its limiting
value is
\[
 b=\frac{1-1/(4R^2)+d_R(a)}{2p^2}-\frac12 .
\]
Changing the conventions of the free quadratic, the Gaussian
normalization and the field Jacobian adds only terms independent of
the tested profile, hence irrelevant in differences.

\paragraph{Exact comparison at finite graph.}
For uniform notation write $j_C=\int_j C_{ij}^3$,
$h_C=\int_j C_{ij}^4$ and $t_C=\int_{j\ell}
 C_{ij}^2 C_{j\ell}^2 C_{\ell i}^2$ in common volume coordinates.
Put $\delta=\gamma_C-\gamma_K$. In the convention of
Lemma~\ref{vac:lemma} the residual coefficient is
\begin{equation}\label{tr:residual}
 b_C=b+6k\delta+
       48\left(k^2 j_K-k\int_j k_j C_{ij}^3\right).
\end{equation}
The difference of the local prescription and the common
subtracted log integral, in that order, is the integral of
\begin{equation}\label{tr:scalar}
 S(K,C;k,b)=-3k\delta^2-b\delta+
    12k^2(h_C-h_K-4\delta j_K)+288k^3(t_K-t_C).
\end{equation}
Indeed the quartic Wick polynomial gains $6\delta{:X^2:}_C+3\delta^2$
and the square gains $\delta$. Insert the two local vacuum rows and
cancel terms. These equalities also apply with local prescriptions
used only in the test region and with identical data elsewhere.
All site measures in these formulas are those of the common graph.
For a change of the local integrand in a chart, leave the
\emph{bare} exterior action fixed. The residual $b_C$ on the
exterior must then change by
$-48k_i\int_j (k'_j-k_j)C_{ij}^3$, where the prime denotes the
test profile. This cancels the change of the second vertex
in the common interaction. Use the exact chart prescription
on a buffer surrounding the support, so beyond the buffer this
additional integral involves only separated sites. On the
buffer itself use the full formula \eqref{tr:residual}.
Thus matching the common residuals is needed also where the
original bare integrands coincide.

\subsection{Convergence of the scalar differences}

For clarity, we give the local estimates needed for the previous
algebra. Use the heat and matching hypotheses of the chart comparison:
the common heat bound and heat convergence of Section~\ref{vac:section},
the corresponding line and infinite cubic bounds, bounded differences
$C-K$ in a fixed neighborhood of the chart diagonal, and convergence
of their diagonals in measure to the regular parts. The same facts
are used for $E$. On the lattice chart the free operators agree
locally. On the ring graph the local $K$ is the kernel of $L+V$
with $V$ uniformly bounded at fixed geometry. The cube comparisons
in the matching proof apply unchanged. We explain why the more
singular expressions in \eqref{tr:scalar} also have limits.

Use a symmetric cutoff on pairs lying in a sufficiently small
chart neighborhood, equal to one sufficiently close to the diagonal.
For the covering cylinder this can be a cutoff in time difference
alone, with the near lift and the whole sphere retained. For the
Cartesian comparison take a cutoff in Euclidean displacement. Work
on the support of the differences of the profiles with a fixed
buffer in each case. The integral in a row outside the chosen
neighborhood converges by heat convergence away from the diagonal.
Here and below for the line or infinite lattice one truncates
positions at large distances first. The following details justify
these uses of convergence.
\begin{enumerate}
\item In a Cartesian patch the walk up to the first exit is the
cubic walk. Its probability of moving a fixed positive distance by
time $s\le1$ is $O(s^2)$ by the fourth moment above the mesh time
scale and by the Poisson jump bound below it. On the product
cylinder use the time walk for the line. For the conformally
changed graph the time jump rates are $O(\varepsilon^{-2})$ with
drift $O(1)$ for time step $\varepsilon$. The second moment up
to exit is $O(s)$ by the martingale decomposition. Thus at a
separated pair small heat slices have vanishing integrated
fourth-power tail: in \eqref{vac:dyadic} the loss $r^{-3}$
multiplies a row of size $O(r^2 r^2)$. On the noncompact models
the same argument and the second moment bound at each fixed
time give tightness of these integrals at infinity.
\item For a triangle with an edge away from the diagonal, at
least one of the two shorter-scale tree edges must span a
fixed distance if the longest-scale edge is the separated one.
Use the triangle inequality in space or in time as appropriate.
When the base is in a Cartesian chart and another vertex leaves
the chart, take the first tree step leaving a smaller neighborhood
or a preceding step already moving a fixed distance. All required
walk estimates then start inside the chart. The gain in the
tree row is at least a factor $O(t^2)$ for scales $r\le s\le t$
in the upper bound $c rs/t^2$ of Lemma~\ref{vac:lemma}.
Equivalently one may cut each tree edge to a small neighborhood
before estimating the singular part. For fixed heat truncations
the tree row bounds and the same displacement estimates at
large distances give tightness on the noncompact reference.
\end{enumerate}

\paragraph{Regular part at nearby points.}
For $D_{ij}=C_{ij}-K_{ij}$ on the near neighborhood we use
\begin{equation}\label{tr:holder}
 |D_{ij}-D_{ii}|\le c_R\|C(i,\cdot)-C(j,\cdot)\|_2 .
\end{equation}
To verify this, cut off the row $D_{i,\cdot}$ by a function $\eta$
equal to one there, with a slightly larger support still inside the
common chart. Choose it smooth in time only on the cylinder,
and smooth in Cartesian displacement on the cubic grid. Its graph
Laplacian and the rate-weighted squared increments at each site are
uniformly bounded. On the support enlarged by one mesh step,
$(L+1)D_{i,\cdot}=(V-1)K_{i,\cdot}$, with $V=1$ for the cubic
comparison. This has bounded $L^2$ norm there, by the free square
row estimates. The local energy of $D$ is bounded by testing this
equation with $\zeta^2 D$ for a cutoff $\zeta$ equal to one on the
support of $\eta$ and its neighboring sites. Indeed on an edge
the resulting gradient product equals the squared increment of
$\zeta D$ minus the product of the two values of $D$ times the
squared increment of $\zeta$. The latter error is bounded by the
local square row norm and the cutoff bound. The product rule now
gives $\|(L+1)(\eta D_{i,\cdot})\|_2\le c_R$: for the cross
gradient use Cauchy--Schwarz in the edge rates and sum the local
energy. Acting by $C$ proves \eqref{tr:holder}.

\paragraph{Fourth rows.}
In the neighborhood first compare $C^4$ with $K^4+4\delta K^3$
using common volume. Only the term $4K^3(D_{ij}-D_{ii})$
needs more than square integrability. Since $K-C$ is bounded
there, use $C^3$ instead of $K^3$ in this estimate, paying only
integrable lower powers. At scale $r$ the integral of
$C_r(i,j)|D_{ij}-D_{ii}|$ is $O_R(r^{5/2})$ by
\eqref{tr:holder}, \eqref{vac:K} at $q=0$ and Cauchy--Schwarz.
The cubic contribution is therefore $O_R(r^{1/2})$.
All these bounds are for integrated rows, as required in
\eqref{tr:scalar}.

In \eqref{tr:convention}, converting the line rows to the common
measure inserts $(f_i/f_j)^{3/2}$ for the cube and $f_i/f_j$
for the fourth power. The first discrepancy costs one power
of time displacement against a cube and has a convergent integral
by \eqref{vac:dyadic} and the time walk bound. For the fourth
power symmetrize in $i,j$ before removing a symmetric cutoff.
Writing $w_i$ for the difference of the two $k_i^2$ coefficients,
the resulting multiplier, up to a factor $1/2$, is
\[
 w_i(f_i/f_j-1)+w_j(f_j/f_i-1)
   = (f_i-f_j)(w_i/f_j-w_j/f_i).
\]
It is $O_R(|t_i-t_j|^2)$ since the profiles are Lipschitz.
This is integrable against a fourth power by \eqref{vac:diff}
or the same time walk argument. This symmetrization specifies
the limiting exclusion convention: use the same symmetric near
cutoff for all terms. One cannot discard a first-order odd term
by absolute integrability.

\paragraph{Triangle rows.}
For three nearby vertices, replacing one squared kernel at a
time costs a factor bounded by $c_R(C+K)$ in place of a squared
edge. Use the tree estimate of Lemma~\ref{vac:lemma}, gaining
one scale. More explicitly, the nearby $K$ is bounded by
$C+c_R$, so all other edges can be estimated using the dyadic
pieces of $C$ with a bounded addition at the largest scale.
The line row has the additional factor $f_i^2/(f_j f_\ell)$
when expressed in common volume against the three squared
$K$ edges. Its difference from one is bounded by a constant
times the sum of the time differences on either spanning tree.
On an edge of scale $r$ the resulting square row costs $O_R(r^2)$
instead of $O_R(r)$ by the time displacement estimate. This gain
is summable. The finite-scale integrals converge by the specified
strong heat convergence and convergence of the coefficients.
This proves the desired scalar convergence, including along
converging parameter sequences with the same bounds.

\subsection{Result of the transport}

Under these hypotheses and the scale inputs, take two profiles
that differ only inside the common charts. For each profile require
that the limiting $k$ and $b_C$ agree between graph families
on the entire compact space, including the exterior correction
in \eqref{tr:residual}. Theorem~\ref{match:theorem} gives this
matching for our annuli. The local
log-pressure differences in the two conventions differ in the
limit by the integral of the profile difference of
\begin{equation}\label{tr:local}
 S(K,E;k,b)=-3k\delta^2-b\delta
       +12k^2(h_E-h_K-4\delta j_K)+288k^3(t_K-t_E),
 \qquad \delta=\gamma_E-\gamma_K .
\end{equation}
Indeed the common subtracted integrals converge to the same values
by Lemma~\ref{vac:lemma}. In the limit subtract their two scalar
changes using one common symmetric exclusion on the exact chart.
The coefficient of $\gamma_C-\gamma_E$ cancels because
\[
 b_E=b+6k\delta+48k^2(j_K-j_E).
\]
This also proves the composition identity for changes of convention
through an intermediate reference. The exclusion can be taken
by common cylinder distance $D>\eta$ on the chart in both fourth
rows, since the symmetrized remainder is absolutely integrable.
For triangles exclude all three small distances in the same units.
The limiting differences, rather than the individual divergent
rows, occur in these identities.

The same argument gives convergence of the individual locally
subtracted log Gaussian integral on a fixed flat cubic torus or
product cylinder with its own mass-one periodic Gaussian reference.
Indeed one then takes the entire volume as the common geometry,
with $f=1$, and the only local-to-periodic change is the replacement
of infinite rows by periodic ones. The term
$-48 k^2\delta j_K$ in \eqref{tr:scalar} must still be included.
The cutoff energy proof works in translated neighborhoods, or
on a finite cover at fixed volume. In this case no change of
the free Gaussian or of the kinetic energy is made. The assertion
concerns the normalized Gaussian expectation with the local
vacuum terms added. The free transfer trace, when present, is
separate.
\section{The scalar cost of curvature}\label{curv:section}

Continue on an exact chart of physical dilation $p$, with $p$
and $a$ in fixed positive compact intervals. Let $M$ denote the
flat reference with covariance $e^{-|z|/p}/(4\pi|z|)$ at physical
displacement $z$; the parameter of this intermediate reference
is held fixed on the entire row. Write $G(z)=e^{-|z|}/(4\pi|z|)$.
The three local rows of $M$ in physical units are the cube of
$G$, $1/p$ times its fourth row and its squared-edge triangle,
respectively, with the spatial exclusion expressed in units of $p$.
Let $F$ again denote the mass-one line covariance on the cylinder.

\begin{lemma}\label{curv:cost}
With the notation of \eqref{tr:local},
\[
 |S(K,M;k,b)|\le c R^{-2},\qquad
 k=\lambda a/p,\qquad b=(1-1/(4R^2)+d_R(a))/(2p^2)-1/2 .
\]
In particular replacing the exact change from $K$ to $E$ by
the flat change from $M$ to $E$ in a comparison between two
profiles costs $O(R)$ after integration over both charts.
\end{lemma}

\begin{proof}
The diagonal $\delta=\gamma_M-\gamma_K$ equals $B_R(1)/p$,
and $j_M-j_K=J_R(1)$ by Lemma~\ref{fp:main} in the scaled
physical coordinates. Thus the new quadratic coefficient,
in the notation of the flat calculation, is exactly
\[
 b_M=b+6k\delta+48 k^2(j_K-j_M)
     = \frac{1+d_\infty(a)}{2p^2}-\frac12,\qquad
 d_\infty(a)=-1+a^2(1+\mu)-\frac{3\lambda}{\pi}a(1-a)
                  -\frac{6\lambda^2}{\pi^2}a^2\log a .
\]
Only the fourth and triangle rows in \eqref{tr:local} need bounds.

\paragraph{Choice of exclusion.}
Use $D>\eta$ in cylinder coordinates as in Section~\ref{fp:section}.
The corresponding exclusion in the flat integrals in units of $p$
can be replaced by ordinary distance greater than $\eta$.
For the fourth row a little care is needed. Write the second point
in the scaled chart as $x+s\omega$, $|x|=R$, $|\omega|=1$.
Then $D=s/\sqrt{|x+s\omega|/R}$ and the radius of the excluded
set is
\[
 s_\eta(\omega)=\eta+\frac{x\cdot\omega}{2R^2}\eta^2+
                                      O_R(\eta^3)
\]
uniformly in direction. The radial fourth integrand is
$(4\pi)^{-4}e^{-4s}s^{-2}$. The leading difference in the integrals
over the two exclusions is odd in $\omega$, and the remainder is
$O_R(\eta)$. For the cube the change is $o(1)$ by absolute bounds.
For the triangle one may use a common cutoff on all three edges
as detailed below.

\paragraph{Fourth row.}
Let $U=e^{-D}/(4\pi D)$ as in the proof of Lemma~\ref{fp:main}.
We have $\|U-F\|_\infty\le cR^{-2}$, and for $D\le1$,
\begin{equation}\label{curv:increment}
 |U-F-B_R(1)|\le cR^{-2}D^{1/2}.
\end{equation}
Indeed $U-F$ is the resolvent applied to an error of $L^2$ norm
$O(R^{-2})$. The squared distance between the two resolvent rows
at separation $D$ is at most $cD$. To see this use the spectral
expansion in the proof of Lemma~\ref{fp:main}. For frequency
$\omega_j=(1+j(j+1)/R^2)^{1/2}$, translation of the time kernel
by $\tau$ gives a squared relative difference bounded by
$c\min(1,\omega_j^2\tau^2)$ by its first derivative in $L^2$.
For the spherical evaluation vector in degree $j$, a move of
geodesic length $\ell$ gives a squared relative difference at most
$c\min(1,j(j+1)\ell^2/R^2)$ by integrating the gradient along
the geodesic. The squared gradient sum is $j(j+1)/R^2$ times
the constant sum of the squared harmonics, by the eigenfunction
equation. Thus the squared row difference is bounded by
\[
 \frac c{R^2}\sum_{j\ge0}
       (2j+1)\omega_j^{-3}\min(1,\omega_j^2 D^2)
 \le cD
\]
by splitting at $j=R/D$. This proves \eqref{curv:increment}.

Consequently the integral of $U^4-F^4-4B_R(1) F^3$ is
$O(R^{-2})$. The first-order remainder is controlled at the
origin by \eqref{curv:increment} times $F^3$, and farther out
by $cR^{-2}F^3$. The other terms are bounded by
$cR^{-4}(F^2+U^2)$. Use the square row bounds and
$F\le U+cR^{-2}$. The integral of $U^4$ with $D>\eta$ differs
from the Euclidean fourth row of $G$ with $|z|>\eta$ by
$O(R^{-2})$, uniformly in $\eta$. In the $q,\rho$ coordinates of
Lemma~\ref{fp:main} the missing radial region and the density
error together cost at most
\[
 c R^{-2}\int_{\mathbb R^3}|z|^2 G(z)^4\,dz .
\]
This proves $h_M-h_K-4\delta j_K=O(R^{-2})$ with the specified
common exclusion.

\paragraph{Triangle row.}
First replace each squared $F$ edge by the corresponding squared
$U$ edge. Uniformly in the base point,
$\|F\|_s+\|U\|_s\le c_s$ in row norms for $2\le s<3$ by the
square and supremum error estimates and the bounds for $U$.
The cost of replacing a single squared edge is bounded by
$cR^{-2}$ times the integral with an unsquared $F+U$ on that
edge. This integral is uniformly bounded. In fact both squared
kernels have bounded $L^{4/3}$ rows and columns, hence map
$L^{4/3}$ to $L^2$ by interpolation. Pair the result with
an $L^2$ row. One may take the base vertex incident to the
changed edge, since the product geometry is homogeneous and the
kernels depend only on the absolute time difference and spherical
distance. Explicitly the per-time integral of a translation
invariant triangle is unchanged by shifting the fixed time to
a different vertex, and averaging the fixed point over the sphere
does not change its value. The same conclusion for the difference
with a small cutoff follows by domination.

It remains to compare the $U$ triangle with the Euclidean one.
In normal product coordinates $z,w$ at the base, put
$m=\max(|z|,|w|)$. For $m\le c_0 R$ with $c_0$ small, each
cylinder $D$ differs from the corresponding length
$e=|z|,|w|,|z-w|$ by at most $c(m/R)^2 e$. Indeed the sphere
metric in geodesic polar coordinates has tangential length
factor $\sin(s/R)/(s/R)$, and the shortest arcs stay within
three times the larger base radius. The chord and hyperbolic
time lengths have the same relative error by Taylor expansion.
The volume factors differ from one by $O((m/R)^2)$.
By the mean value theorem the absolute integrand error with
volume included is bounded by
\[
 \frac{c}{R^2}
 \frac{m^2(1+m)e^{-c' m}}{|z|^2 |w|^2 |z-w|^2}.
\]
This is integrable: on $1/2<m<1$ the three singular sets
are disjoint and locally integrable, and summing the rescalings
gives a finite bound. Outside the normal region the two tails
are exponentially small in $R$. Indeed $D$ dominates a constant
times product geodesic distance, and the largest long edge
absorbs the exponential factor, leaving one unsquared edge
and two squared edges with half the original exponential decay.
The same row argument bounds the remaining integral.

For precision on the cutoffs, the two triangle expressions can
be subtracted after imposing ordinary distance cutoffs in each
respective space. Near the full diagonal the corresponding
changes in edge thresholds from any of the smooth chart
coordinates are bounded by a relative $O_R(m)$, using the
base dilation $p$ for all lengths. On each dyadic shell
$m\asymp r\le1$ the integral with these mismatched cutoffs is
bounded by $c_R r$. Indeed after rescaling to the unit shell,
the only changes lie in a union of radial bands about the
three edge thresholds, each of relative width $O_R(r)$.
When a band is close to its singular edge the other two lengths
are bounded below; integration of the inverse square in that
band costs $O_R(r)$. For thresholds separated from zero one
can fix the edge in question and integrate the other vertex,
using uniform integrability of the two inverse squares with
separated centers on bounded sets. At each fixed shell the
discrepancy tends to zero. Summability and the ordinary estimates
away from the full diagonal prove the cutoff assertion. Thus
$t_K-t_M=O(R^{-2})$.

Apply \eqref{tr:local} through $M$. Since the coefficients are
bounded and the chart volumes are $O(R^3)$, the assertions follow.
\end{proof}
\section{The cost of altering a collar}\label{cr:section}

We need to join a frozen coefficient to the physical profile at the
two ends of a chart. In this section all constants are independent
of volume and mesh. Work on the product graph of
Theorem~\ref{fr:thermal} with spatial area $A$, now with arbitrary
time period $P\ge2$ and sufficiently small positive time mesh
$\varepsilon$ with $P/\varepsilon$ integral.

\begin{lemma}\label{cr:collar}
Consider two prescriptions of the form in
Section~\ref{tr:section}, using the infinite time line of mass one
for the Wick ordering, the local cubic and the two local vacuum rows.
The quartic coefficients are functions of time with uniformly bounded
Lipschitz constant and total variation, taking values in a fixed
compact subinterval of $(0,\infty)$. The residual coefficients of the
Wick square are uniformly bounded. If the two prescriptions agree
outside a bounded number of time strips of bounded physical width,
their subtracted log integrals differ by at most $c A$.
\end{lemma}

We first use the compact covariance $C=(1+L)^{-1}$ and the interaction
$U+W$ of Section~\ref{vac:section} with a bounded residual $b$ and
two quartic coefficients in the indicated range. Let
$F=\log\E_C\exp(-U-W)$. Interpolate the quartics $\lambda_i$ linearly
at fixed $b$, writing a dot for this derivative with field argument
held fixed. Write $V_0(0)$ for the first three coefficients of
$-\log\E_C\exp(-hU-h^2W)$ evaluated at $h=1$.
The central estimate will be
\begin{equation}\label{cr:first}
 |\dot F+\dot V_0(0)|\le cA .
\end{equation}
This estimate only uses boundedness and localization of $\dot\lambda$.
The cancellation of the singular cubic kernel takes place before we
bound the error.

\subsection{Localization}
Choose a positive weight $w$ depending on time, bounded above,
at least one on the strips and with $M=\int w$ comparable to $A$.
We can take a constant times the sum of periodizations of
$\exp(-\kappa\sqrt{1+t^2})$ centered on the strips, adding one
such term at zero if needed. For fixed sufficiently small $\kappa$,
writing $T_u=e^{-uL}$, we have
\[
 |Lw^j|\le w^j/8,\qquad T_u w^j\le e^{u/8}w^j
 \qquad (|j|\le16).
\]
Indeed each summand has its first two derivatives bounded by a
constant times $\kappa$ times itself. Use the second difference
formula for $w^j$ and positivity of the heat semigroup.

Write $\|f\|_q$ for the norm with respect to $w_i\,di/M$ times
probability, and $\|f\|=\|f\|_2$. Field gradients and pairings
always use the unweighted volume. Thus
$\E|\langle f,g\rangle|\le M\|f\|\,\|g/w\|$.
Put
\[
 C_s=(1+s+L)^{-1},\quad H_s=C_s^2,\quad Q_s=C-C_s,\quad
 D_s(i)=Q_s(i,i),\quad l_s=\log(2+s).
\]
Powers of entries are pointwise. We give estimates for $s\ge1$,
with constant bounds understood on $[0,1]$.
The following are row bounds, valid also with the integrand
multiplied by $(w_j/w_i)^m$ for $|m|\le8$:
\begin{align*}
 \int_j C_s(i,j)&\le c/s,&
 \int_j H_s(i,j)&\le c/s^2,\\
 \int_j C_s(i,j)^2&\le c/\sqrt s,&
 \int_j (C(i,j)^3-C_s(i,j)^3)&\le c l_s.
\end{align*}
Use the heat representation and retain the shortest heat time
in a product. For the last bound differentiate the cube and
integrate, using $\sup H_s(i,j)\le c/\sqrt{1+s}$ and the square
row. The same heat bound gives $D_s(i)\le c\sqrt s$.
The row bounds imply the corresponding weighted operator bounds
by Jensen and symmetry, including conjugation $f\mapsto w^{-1}K(wf)$
for each displayed kernel $K$. Indeed the weighted column sums of
the conjugated kernel divided by the column weight are the ordinary
row sums of $K$.

For the singular part we use
\begin{equation}\label{cr:cube}
 C_s(i,j)^3\le c\int_0^\infty e^{-(1+s)u}(1+1/u)T_u(i,j)\,du
\end{equation}
for $i\ne j$ as in \eqref{hm:cube}. We omit the diagonal before
applying this bound, since every use has a vanishing difference
there. Define
$\Delta_u(g)^2=M^{-1}\int_{ij}w_i T_u(i,j)\E|g_i-g_j|^2$.
We have
\begin{equation}\label{cr:inc}
 \Delta_u(H_s f)\le c e^{u/8}s^{-2}\min(1,\sqrt{us})\|f\|.
\end{equation}
Indeed expand the squared increment as twice the weighted pairing
of $g=H_s f$ with $(I-T_u)g$ plus
$M^{-1}\int_i(T_uw-w)_i\E g_i^2$.
Integrate $T_v LH_s$ from $0$ to $u$, using
$LH_s=C_s-(1+s)H_s$, or bound the two values separately for
$us\ge1$. The assertion also holds with the weight $1/w$ and
the same divisor $M$. By \eqref{cr:cube} and Jensen,
\[
 \left\|\int_j C_s(i,j)^3|g_i-g_j|\right\|\le c s^{-2}\|f\|
 \qquad(g=H_s f).
\]

\subsection{The exact drift}
Let $\Phi$ have the interacting law and let $B_s$ be independent
Brownian motion in volume coordinates. Put
\[
 X_s=C_s(s\Phi+B_s),\qquad
 F_s(x)=-\log\E_{Y\sim N(0,C_s)}e^{-U(x+Y)-W(x+Y)},\qquad
 g_s=\nabla F_s(X_s).
\]
Under the free law $X_s$ is a martingale of covariance $Q_s$ with
diffusion coefficient $C_s$, by direct evaluation of covariances.
Write $\E_s$ for conditional expectation under the interacting
law given the path up to $s$. For a Brownian motion $Z$ in this
filtration,
\begin{equation}\label{cr:drift}
 dX_s=C_s\,dZ_s-H_sg_s\,ds,\qquad
 H_s g_s=C_s(X_s-\E_s\Phi),\qquad
 g_s=\E_s\nabla(U+W)(\Phi).
\end{equation}
The last two identities follow by differentiating the Gaussian
convolution in its two forms. The first follows by It\^o's formula
for the density process $\exp(-F_s(X_s)-F)$ and change of drift.
All such identities are at fixed graph. The terminal gradient is
a polynomial with all moments and $X_s\to\Phi$ in every finite
moment.

Uniformly in $i$ and for every finite $q$,
\begin{equation}\label{cr:rough}
 \|X_s(i)\|_{L^q(\mathrm{prob})}\le c_q s^{1/4},\qquad
 \|(H_s g_s)(i)\|_{L^q(\mathrm{prob})}\le c_q s^{-3/4}.
\end{equation}
In fact the interacting pair $G$ satisfies $\sup|G-C|\le c$
by the high and low mass estimates. For clarity, choose the
reference $\Gamma$ at large fixed $v$ above the given masses.
At a constant maximal decrement $a$ and the large positive
field of the proof of \eqref{fr:low}, the pair is bounded by
a constant plus $\Gamma+a\Gamma C_h$, with $C_h$ the connected
pair there. The product is bounded by the two square row estimates.
Griffiths brackets $G$ between $\Gamma$ and this upper bound.
The reference comparison uses only the full heat bound, the
quartic bounds and the bounded residual, as in the proof of
\eqref{fr:common}. Now $s C_s(i,\cdot)$ is nonnegative and has
free variance at most $D_s(i)$ by spectral calculus. The bounded
kernel error contributes $O(1)$. Use Wick domination for this
nonnegative linear form and the independent Gaussian noise.
Apply the same estimate to $s C_s\Phi$ and conditional Jensen in
\eqref{cr:drift} for the second assertion.

Let $Y_s=\int_0^s C_t\,dZ_t$. Both $X_s$ and $Y_s$, and any
convex combination $x$ of the two, satisfy the first estimate
in \eqref{cr:rough} and
\begin{equation}\label{cr:Xi}
 \Delta_u(x)^2\le c e^{u/8}\sqrt s\,\min(1,\sqrt{us}).
\end{equation}
For $X_s$ the covariance is $Q_s+s^2 C_s(G-C)C_s$.
The diagonal of $(I-T_u)Q_s$ is bounded by
$c\min(\sqrt s,s\sqrt u)$. Indeed the spectral mass at each
vertex through energy $N\ge1$ is at most $cN^{3/2}$ by the
heat bound. Use $Q_s\le s C^2$, summing dyadic intervals
split at $1/u$, and also the diagonal bound for $Q_s$.
For the remaining term use
$\|(I-T_u)s C_s\|_{\infty\to\infty}\le c\min(1,us)$
by $LC_s=I-(1+s)C_s$. Expand the weighted squared increments
as for \eqref{cr:inc}, including the weight correction.
For $Y_s$ only $Q_s$ occurs.

\subsection{Two polynomial terms}
Let $P_s,R_s$ be the first two scale polynomials, with gradients
$p_s,r_s$. In products we suppress $s$ and denote the Hessians
by $P'',R''$. At the random input $x$ of \eqref{cr:Xi},
for $q=2,4,8$ we claim
\begin{equation}\label{cr:pr}
 \|p\|_q+\|\dot p/w\|_q\le c s^{3/4},\qquad
 \|r\|_q+\|\dot r/w\|_q\le c s^{1/4} l_s.
\end{equation}
Here $P_s(x)=\int_i P_i(x_i)$ with
$P_i(z)=\lambda_i{:z^4:}_{D_s(i)}+b_i{:z^2:}_{D_s(i)}$.
The $j$th derivative has pointwise probability norm of any
fixed finite order at most $c_q s^{(4-j)/4}$, with an extra
$w_i$ for a dotted coefficient. Up to constants,
\begin{align*}
 R_s(x)={}&48\int_{ij}\lambda_i\lambda_j
     \big(C(i,j)^3 x_i^2-C_s(i,j)^3 x_i x_j\big)\\
 &-\frac12\sum_{j=1,2}\frac1{j!}
       \int_{ik}C_s(i,k)^j P_i^{(j)}(x_i)P_k^{(j)}(x_k).
\end{align*}
This follows by the Wick covariance expansion under $C_s$.
The terms in the sum have gradient bound with power
$(7-2j)/4+(j-3)/2=1/4$. A dot at the integrated vertex is
handled by the conjugated row bound. In the first line split off
the cube difference and use its row bound. The remaining gradient
uses the increments $x_i-x_j$ against $C_s(i,j)^3$, with a
factor at most $c(1+w_j/w_i)$ for a dot divided by the output
weight. On the probability measure
\[
 M^{-1}w_i T_u(i,j)\,di\,dj\,d\mathbb P
\]
the increment has $L^{2q}$ norm at most
$c_q e^{u/8}s^{1/4}\min(1,(us)^\eta)$ for some $\eta>0$
by interpolation of \eqref{cr:Xi} with the pointwise higher
moments. The $L^{2q}$ norm of $w_j/w_i$ is bounded by
$c e^{u/(16q)}$. H\"older and \eqref{cr:cube} give
\eqref{cr:pr}.

The first line of $R_s$ gives a deterministic part of $R''$
with the same cube difference and increment forms.
The rest of $R''$ has zero net power of $s$ after using the
normalized kernels $s C_s(i,j)$ and $\sqrt s C_s(i,j)^2$.
More explicitly, two derivatives leave factors polynomial of
degree at most four in $x_i/s^{1/4},x_j/s^{1/4}$ with bounded
coefficients, multiplying the input at either vertex.
Likewise $s^{-1/2}P''$ has degree at most two in the rescaled
variable. Put $I_s(x)=\langle p_s(x),H_s r_s(x)\rangle$. Then
\begin{equation}\label{cr:gradient}
 \|(\nabla\dot I_s)(x)/w\|\le c s^{-5/4} l_s.
\end{equation}
For the differentiated $P''H_s r$ use \eqref{cr:pr} and
H\"older, giving the factor $\sqrt s\,s^{-2}s^{1/4}l_s$.
A dot on $P''$ is local and one on $r$ passes through $H_s$
by conjugation. For the polynomial terms of $R''H_s p$ the
input has pointwise moments in norm $O(s^{-5/4})$, and
$H_s\dot p$ has the same bound times $w_i$. Use the weighted
row estimates also for the deterministic cube difference.
For the cubic increment with input $H_s\dot p$, use
\eqref{cr:inc} with weight $1/w$ and divisor $M$, giving
$\|\dot p/w\|$ on the right. With the dot on a coefficient
use \eqref{cr:inc} for $H_s p$, interpolating with its higher
pointwise moments to absorb $1+w_j/w_i$ as above.

\subsection{A backward inequality}
Write $e_s=g_s-p_s(X_s)-r_s(X_s)$. The operator
$\partial_s+\frac12\operatorname{Tr}(H_s\nabla^2)$ applied to
$P_s+R_s$ gives $\langle p,H_s p\rangle/2$ by the scale identities.
It\^o's formula for the gradient along \eqref{cr:drift} therefore
gives
\begin{equation}\label{cr:back}
 e_s=-\E_s\int_s^\infty
   \big[P'' H_t(r_t+e_t)+R'' H_t g_t\big]\,dt .
\end{equation}
Indeed the drift of that gradient is
$P''H_t p_t-(P''+R'')H_t g_t$, and its terminal value is
$\nabla(U+W)(\Phi)$. The integrals converge at fixed graph
because the moments and polynomial coefficients stay bounded
on the half-line and $H_t=O_{\rm graph}(t^{-2})$ at infinity.

Set $y(t)=\|e_t\|$. By \eqref{cr:pr} and H\"older,
$\|P'' H_t r_t\|\le c t^{-5/4}l_t$. The deterministic part
of $R''H_t g_t$ is bounded in norm by
$c l_t t^{-2}(t^{3/4}+y(t))$ by \eqref{cr:inc} and the
cube difference estimate. For the polynomial terms set
$\delta=1/32$. Restrict each summand to where all its one
or two field inputs have modulus at most $t^{1/4+\delta}$.
Here the normalized factors are bounded by $c t^{4\delta}$,
so the contributions to the norms for $P''H_t e_t$ and the
polynomial part of $R''H_t g_t$ are respectively at most
\[
 c t^{-3/2+4\delta}y(t),\qquad
 c t^{-2+4\delta}(t^{3/4}+y(t)).
\]
In a two-vertex term the restriction lies inside its integral.
Its complement costs $O(t^{-3})$ in these norms. Indeed the
probability at either vertex is $\le c_N t^{-N}$ for arbitrary
$N$ by \eqref{cr:rough}. The normalized polynomial has all
fixed moments uniformly. The last factor $H_t g_t$ has the
fourth moment bound of \eqref{cr:rough}, while $H_t e_t$ is
bounded in weighted $L^4$ by that estimate, \eqref{cr:pr}
and the row bounds. Apply H\"older with exponents $8,8,4$
to the indicator, polynomial and last factor. For an integral
kernel first use Jensen with the bounded row mass. The resulting
measure is the weighted measure times the normalized kernel
in the other vertex. Both marginals are bounded multiples of
the weighted measure. Thus the estimate costs no factor for
the number of sites.

By \eqref{cr:back} and conditional contraction, for $s\ge1$,
\[
 y(s)\le c\int_s^\infty
     \big(t^{-5/4+4\delta}+t^{-3/2+4\delta}y(t)\big)\,dt .
\]
Iterate, using the ordered integrals of the second kernel
and boundedness of $y$ at each fixed graph to remove the final
factorial remainder. Thus $y(s)\le c s^{-1/8}$.
On $[0,1]$ constant bounds give $y(s)\le c$ by the same
backward inequality. Consequently
\begin{equation}\label{cr:couple}
 \|H_s g_s\|\le c(1+s)^{-5/4},\qquad \sup_s\|X_s-Y_s\|\le c.
\end{equation}
The first bound uses $g=p+r+e$, the second integrates
\eqref{cr:drift} with the same noise in the two processes.

\subsection{Differentiated pressure}
Under the law at the current coefficients apply It\^o's formula
to $(\dot P_s+\dot R_s)(X_s)$. Its drift is
\[
 \langle\dot p,H_s p\rangle-\langle\dot p+\dot r,H_s g\rangle
 =-\dot I_s(X_s)-\langle\dot r,H_s r\rangle
                   -\langle\dot p+\dot r,H_s e\rangle .
\]
The last two terms have absolute expectations bounded for $s\ge1$ by
\[
 cM\big[s^{-3/2}l_s^2+(s^{3/4}+s^{1/4}l_s)s^{-2}s^{-1/8}\big].
\]
By \eqref{cr:gradient} on the segment from $Y_s$ to $X_s$
and \eqref{cr:couple},
\[
 \E|\dot I_s(X_s)-\dot I_s(Y_s)|\le cM s^{-5/4}l_s .
\]
These errors are integrable and cost $O(M)$ also on $[0,1]$.
Integrate and use the initial and terminal values to get
\[
 \E(\dot U+\dot W)(\Phi)
   =(\dot P_0+\dot R_0)(0)-\int_0^\infty\E\dot I_s(Y_s)\,ds+O(M).
\]
The negative integral is the derivative of the third scale
polynomial at scale zero and argument zero, since
$Y_s$ has covariance $Q_s$. This follows directly by integrating
its backward heat equation with source $I_s$ and zero terminal
value. The coefficients and their derivatives in the integral
are integrable at infinity at fixed graph. As
$\dot F=-\E(\dot U+\dot W)(\Phi)$, this proves \eqref{cr:first}.

\begin{proof}[Proof of Lemma~\ref{cr:collar}]
First use the compact prescription of Section~\ref{vac:section}.
For a change of $\lambda$ at fixed $b$, replace $V_0(0)$ in
the integrated \eqref{cr:first} by $-12 A_2+288 A_3$ up to
$O(A)$ in the difference. Here are the details.
Use the formulas in the proof of Lemma~\ref{vac:lemma} at $q=0$,
so $D=0$, $K=C$, $\beta=b$. The first polynomial vanishes.
The $b$-only term in the second cancels. The error after the
fourth row subtraction at each endpoint equals
$6\int_{ij}(\lambda_i-\lambda_j)^2 C_{ij}^4$.
In the third polynomial the term with degrees $222$ cancels
and the change in $422$ costs $O(A)$ by the two square rows
at the changed vertex. The $444$ triangle minus its local row
and the preceding fourth row error cost $O(A)$ at each endpoint.
Indeed the Dirichlet energy of each sampled time profile is
at most $A$ times its Lipschitz constant times its variation.
In the dyadic estimates \eqref{vac:dyadic}--\eqref{vac:diff}
the integrated squared difference on an edge of scale $r$ against
$C_r$ thus costs $c r^4 A$. The fourth row sums $c r A$.
For the triangle use the smaller two scales as a tree and sum
$c A(rs/t^2)t^2$ over $r\le s\le t\le1$.

The $442$ term together with its counterterm changes by at most
\[
 c\int_{ijk} w_j C_{jk}^3(C_{ij}-C_{ik})^2 .
\]
This follows by symmetrizing $j,k$, since only their coefficients
change. Regard the rows $C_j$ as vectors in $L^2(di)$.
Their norms are bounded, and the diagonal of $(I-T_u)C^2$ is
bounded by $c\min(1,\sqrt u)$ by the same spectral estimate
as in \eqref{cr:Xi}. Expand the weighted increments as for
\eqref{cr:inc} and use \eqref{cr:cube} at $s=0$ to bound the
display by $cM$. A separate bounded change of $b$ of $L^1$
norm $O(A)$ costs $O(A)$ by integration of the centered
diagonal, since $\sup|G-C|\le c$ throughout.

Replacing the two-vertex cubic term by its local compact row
changes the coefficient of the Wick square by
$48\lambda_i\int_j(\lambda_i-\lambda_j)C_{ij}^3$.
This is uniformly bounded and has $L^1$ norm $O(A)$.
Use \eqref{cr:cube}, the time walk first absolute moment
$\le\sqrt{2u}$ and the integrated translation estimate
$\int|\lambda(t+v)-\lambda(t)|\,dt\le|v|\operatorname{Var}(\lambda)$,
where the variation is total variation around the circle.
The latter estimate holds also for sampled times and shifts by
mesh multiples, by telescoping.

Finally apply \eqref{tr:scalar} with $f=1$ to change from compact
local rows to line local rows. The diagonal and cube row changes
are uniformly bounded by the image estimates of
Section~\ref{pm:section}. We use only its free kernel image
bounds here. The stronger second difference estimate requiring
bounded variation of the derivative is unnecessary for this
comparison. Specifically, a line residual $b_i$
becomes, in the local compact convention,
\[
 b_i+6\lambda_i(\gamma_C-\gamma_{\rm line})
       +48\lambda_i^2(j_{\rm line}-j_C).
\]
The shift may be nonzero everywhere, but its difference between
the two profiles vanishes off the strips. The preceding two-vertex
correction can extend beyond the strips and was bounded separately
in $L^1$. For the fourth row
combination and triangle difference it suffices to bound their
absolute spatial averages, since they are stationary in time.
We spell out the uniformity in the period.

On time displacements $\le1/4$ use \eqref{tr:holder} with
a time cutoff supported at displacements $<1/2$.
The omitted image kernel is uniformly bounded and solves
$(1+L)D=0$ there. The constants in the cutoff energy estimate
are uniform since only time derivatives of fixed cutoffs occur.
For the fourth row combination use the preceding increment
estimate for $C_j$ with weight one and divisor equal to total
volume. Its first absolute increment costs $O(u^{1/4})$ at
small heat times by Cauchy--Schwarz. This absorbs the singular
cube in \eqref{cr:cube}, and the remaining terms cost bounded
square rows. For triangles with both other times within $1/4$
of the base, use the consistent lifts. A changed squared edge
costs one power instead of two, gaining a summable scale in
the tree estimate. For the complement at least one of the two
tree edges has displacement at least $1/8$. The time walk
second moment gives an extra factor $O(t^2)$ for largest
scale $t$, on either circle or line. The separated fourth and
cube tails gain two powers in the same way. All these bounds
are independent of the spatial area. Multiplication by the
bounded profile differences on the strips therefore costs
$O(A)$ in total.
\end{proof}
\section{A reverse comparison using flat reflections}\label{fpres:section}

The physical profile becomes constant in its own Euclidean chart.
This allows us to bound the changes from that profile by reflecting
the \emph{test} coefficients on flat tori. The homogeneous pressure
needed on the right will be used only through differences.

\subsection{Flat scaling}
For mesh $\varepsilon=H/N$ on a cubic torus of side $H$,
use the infinite cubic lattice prescription $E$ of
Section~\ref{tr:section} at mass one. With parameter $a>0$
take quartic coefficient $\lambda a$ and residual coefficient
$d_\infty(a)/2$ as in Section~\ref{curv:section}. This includes
the local cubic and both vacuum terms, with the coefficient
at the first vertex throughout each row. Write $P_\varepsilon(H,a)$
for the subtracted log integral per volume \emph{minus} its
value at parameter one. Parameters and ratios below range over
fixed compact subintervals of $(0,\infty)$.

For fixed $H>0$ this converges as $N\to\infty$ to a continuous
function $P(H,a)$, uniformly in the parameters. Indeed
Lemma~\ref{vac:lemma} applies on the compact cubic torus and
Section~\ref{tr:section} changes its prescription to the infinite
cubic one with $f=1$. The common heat convergence on a cubic
torus follows directly by Fourier series. For indices in the
basic frequency cube the eigenvalues of the difference Laplacian
are bounded below by a constant times the squared frequency,
and each fixed mode converges together with its constant-cell
extension. The resulting heat bound and kernel convergence
give the scale inputs for the compact integral. The comparison
to the infinite grid uses the same local cubic walk on every
ball smaller than the injectivity radius. The residual after
\eqref{tr:residual} is bounded and converges by the local cube
and diagonal comparisons. The arguments apply along each
convergent parameter sequence, giving the uniformity.

Fix $p>0$. In units of the side $H$ torus let $M$ denote the
flat reference of mass $1/p$ and put
\[
 k=\lambda a/p,\qquad b_M=\frac{1+d_\infty(a)}{2p^2}-\frac12,
 \qquad S(p,a)=S(M,E;k,b_M)
\]
with \eqref{tr:local}. For a difference $\Delta$ of evaluations
at any $a,a'>0$, in that order, we have
\begin{equation}\label{fpres:finite}
 p^{-3}\Delta P(H/p,a)=\Delta P(H,a/p)+\Delta S(p,a).
\end{equation}
Indeed dilate the torus of mesh $\varepsilon/p$ and side $H/p$
by $p$, multiplying its field by $p^{-1/2}$. Its kinetic term
is unchanged and its free mass becomes $1/p$. The four local
rows $\gamma,j,h,t$ of the reference are multiplied respectively
by $p^{-1},1,p^{-1},1$. In the common Gaussian of mass one
the quadratic adjustment in $M$ ordering gives the displayed
$b_M$. All scalar terms from this free adjustment, the Gaussian
normalization and the Jacobian are independent of $a$ and cancel
in $\Delta$. At finite mesh the identity \eqref{tr:scalar}
therefore gives \eqref{fpres:finite} with lattice rows and
residual coefficient on the right equal to
\[
 b_M+6k(\gamma_E-\gamma_M)+48k^2(j_M-j_E).
\]
Here $\gamma_E-\gamma_M\to(1/p-1)/(4\pi)$ and
$j_M-j_E\to\log(p)/(16\pi^2)$ by the three-dimensional
Green kernels. Hence this coefficient tends to $d_\infty(a/p)/2$.

For details of these limits, the infinite lattice Green kernels
converge after positive heat truncation by Fourier inversion and
the same quadratic dispersion bound. The multiplier difference
is bounded by $c(1+|\xi|^2)^{-2}$. Thus $E-M$ is uniformly
bounded and differs from its diagonal by at most $c_\alpha |x|^\alpha$
at displacement $x$ for $0<\alpha<1$. The cube difference is
controlled by square rows. Its limit is obtained by subtracting
the radial integrals with kernels $e^{-m|x|}/(4\pi|x|)$ for
the two masses $m$. For the fourth rows put
$\delta=\gamma_E-\gamma_M$. Expand $E^4-M^4-4\delta M^3$
in entries. Only $4M^3(E-M-\delta)$ needs more than the square
row bounds. The moment of order $\alpha$ of the walk at heat
time $u$ is at most $c u^{\alpha/2}$, summable against the
shortest heat time bound \eqref{cr:cube} at zero. For the
triangle telescope one changed edge at a time. That edge is
bounded by $c(E+M)$ instead of a square. With scales
$r\le s\le t\le1$ as in \eqref{vac:dyadic} the bound per fixed
vertex is $c rs/t^2$ times the changed scale, hence summable.
In each of these integrals truncated tails at infinity are
controlled by the walk second moment on the tree and exponential
heat time tails. These arguments are uniform along convergent
parameter sequences. Taking the mesh limit proves
\eqref{fpres:finite}. At fixed $H$ the right side is continuous
also in $p$, so by setting $a'=1$ we obtain joint continuity
in the side length and parameter.

\subsection{Uniform size error}
There exists a continuous function $\Pi$ with $\Pi(1)=0$ such that
\begin{equation}\label{fpres:size}
 |P(H,a)-\Pi(a)|\le c/H\qquad(H\ge2).
\end{equation}
Indeed use rectangular tori with all sides at least two.
Change one length $B$ to $nB$ for any positive integer $n$
at fixed mesh, leaving transverse area $A$ unchanged. Let $Z(B)$
denote the full bare Lebesgue integral, including kinetic energy.
Its one-step transfer is positive semidefinite since it is Gaussian
convolution sandwiched between identical positive multipliers.
The relevant trace identities follow by kernel integration.
Write $x_i$ for the eigenvalues of the transfer across $B$ and
$x_*$ for the largest. Then
\[
 0\le\log Z(B)-n^{-1}\log Z(nB)
 \le \log\frac{\sum_i x_i}{x_*}\le 2\log Z(B)-\log Z(2B).
\]
The last inequality uses $\sum_i x_i^2\le x_*\sum_i x_i$.
The last difference decreases with the number of steps by
log convexity of trace powers. Bound it at an even number
of steps of length in total between one and two by
Theorem~\ref{fr:thermal}. The transverse heat bound follows
by multiplication of the circular estimates, uniformly in the
side lengths. For the infinite cubic subtraction the diagonal
and integrated cube differ from the short periodic reference
by bounded amounts. In fact periodize each of the three heat
kernels on its coordinate circle. At heat time $u\le1$ the
omitted images of one coordinate in the central cell sum to
at most $c\sqrt u$ by the two half walks as in
Section~\ref{rl:section}. The other two periodic suprema cost
$c/u$ together. Integrate with $e^{-u}$, using the bounded
periodic supremum above one. The cube comparison follows from
the omitted sum bound times three times the periodic square row.

Apply the bound to both values in the relative pressure.
The free normalization cancels between them, and scalar terms per
volume cancel between lengths. Thus the change in the relative
pressure per volume costs at most $c/B$. Change the three sides
in succession, then take the mesh limit to get
$|P(H,a)-P(nH,a)|\le c/H$. For $H,H'\ge2$ of rational ratio,
comparison via a common multiple bounds the difference by
$c/H+c/H'$. Continuity extends this bound to every such pair.
Letting $H'\to\infty$ proves \eqref{fpres:size} with locally
uniform convergence. In particular $\Pi$ is bounded on compact
parameter intervals. In \eqref{fpres:finite} take $a'=p$ and
let $H\to\infty$ to get
\begin{equation}\label{fpres:scale}
 p^{-3}\big(\Pi(a)-\Pi(p)\big)
 =\Pi(a/p)-\Pi(1)+S(p,a)-S(p,p).
\end{equation}

\subsection{Site reflection and physical buffers}
Let $\mathcal F_\varepsilon(c)$ denote the subtracted log integral
on a cubic torus with parameter $c_x$ at site $x$, using precisely
the local prescription above. When the side has a power of two
sites,
\begin{equation}\label{fpres:reflection}
 \mathcal F_\varepsilon(c)-\mathcal F_\varepsilon(1)
 \le \varepsilon^3\sum_x P_\varepsilon(H,c_x).
\end{equation}
Cut the torus at two opposite bond planes perpendicular to
a coordinate direction. Each crossing factor
$\exp(\varepsilon XY)$ is a positive kernel by expansion
in powers. Reflection Cauchy--Schwarz bounds the log integral
by the mean of the two log integrals obtained by reflecting
either half. The argument includes every local scalar by
assigning it to its site. All absolute expansions are integrable
by the fixed-mesh quartic tails. Subtract the proposed bound
from the left side. Among configurations taking values in the
given finite alphabet, maximize this excess, then maximize the
number of equal nearest-neighbor pairs among the maximizers.
Both reflected configurations still maximize the excess.
The mean number of equal pairs on interior edges is unchanged
while all crossing pairs become equal. A single unequal edge
would contradict maximality by taking its bond plane. Constant
configurations give zero excess, proving \eqref{fpres:reflection}.

Consider now the two disjoint Euclidean annuli of the chart
construction, with the true physical cubic coefficients
throughout them in the base graph. Modify the local integrands
only on smaller annuli leaving a buffer of fixed positive width
in each direction. Use exactly the same change, including its
local scalar terms, on two separate flat tori of dyadic side $H$
comparable to $R$ and large enough for the charts. Take the
common dyadic cubic mesh $\varepsilon$. Write $D_\varepsilon$
for the log ratio of test to base integrals on the charted graph,
and $c^{(1)},c^{(2)}$ for the respective parameter profiles on
the tori, equal to one outside the changes. We have
\begin{equation}\label{fpres:glue}
 D_\varepsilon\le
 \sum_{\nu=1,2}\big(\mathcal F_\varepsilon(c^{(\nu)})
                 -\mathcal F_\varepsilon(1)\big)+c_0 R^2+o_\varepsilon(1).
\end{equation}
Here $R$ is fixed as the mesh vanishes and $c_0$ is independent
of $R$. We use bounded Lipschitz profiles on the charts at
fixed $R$, bounded away from zero, with the matched residuals
of the chart construction.

Indeed impose the cut $|X_x|\le1/\varepsilon$ on \emph{all}
sites of both auxiliary flat tori. On the charted graph cut the
annuli in use, including their buffers and adjacent cubic boundary
layers. The cut has probability $1-o_\varepsilon(1)$
under both the base and the test on either geometry. At fixed
$R$ the free diagonal in these cubic regions is $O_R(1/\varepsilon)$
by local heat comparison and the true pair differs by a bounded
kernel. Wick domination bounds the eighth moment by
$O_R(\varepsilon^{-4})$. Thus each violation costs
$O_R(\varepsilon^4)$ over $O_R(\varepsilon^{-3})$ sites.
Consequently each
log ratio changes by $o_\varepsilon(1)$ even for unbounded
positive insertions. This uses the cut in both numerator and
denominator.

Under the cut base law condition on the inner and outer
bounding layers in the unchanged cubic buffers of each annulus.
Use all exterior neighbors of the discretized intervening
annulus so every path leaving it crosses a layer.
The two interiors are conditionally independent and have
the physical cut cubic specification with the given pins.
A second separating pair of layers inside each buffer,
still outside the support of the changes, has a cover by
$O(R^2)$ cubes of fixed side $w\le1/4$ at maximum-norm distance
at least $w$ from the first pair. Apply
\cite[Proposition~2.2]{G} on the fully cut flat
comparison torus to these second layers for arbitrary admissible
first-layer pins. Conditional on the second layers the law
between them is common by the nearest-neighbor property.
Thus even after averaging over the possibly correlated outer
pins, the base law on the two supports is bounded by
$\exp(c_0 R^2)$ times the product of the corresponding cut
torus marginals. Integrate the positive local ratios, then
undo the cuts. This proves \eqref{fpres:glue}. The comparison
of conditional laws uses only the constant physical coefficients
of the base.

By \eqref{fpres:reflection}, uniform convergence at fixed $H$
and \eqref{fpres:size}, the resulting upper bound in the limit is
the integral of $\Pi(c)-\Pi(1)$ over both charts in physical
volume, plus $O(R^2)$. Here $O(R^3/H)=O(R^2)$ absorbs the
finite-size error. For converging profile sequences with common
Lipschitz bounds at fixed $R$, the Riemann sums pass to the
same integral by uniform convergence.
\section{Angular decay across a varying interval}\label{tw:section}

Work at fixed ring count in continuous longitude and physical
time as in Section~\ref{rl:section}. Write $\mu_0$ for the
stationary Gaussian law of one time slice on the line and
$\mathcal H=L^2(\mu_0;\mathbb C)$. Its longitude coefficients
in the orthonormal ring coordinates have covariance
$(2\Omega_k)^{-1}$, with
$\Omega_k=(B+k^2D)^{1/2}$, $B\ge I$ and $D\ge R^{-2}I$.
Across a time interval of length $d$ the free transition $P_d$
acts on first chaos by $e^{-d\Omega_k}$ and on higher chaoses
by its symmetric tensor powers. Indeed the line covariance on
this mode is $(2\Omega_k)^{-1} e^{-|t|\Omega_k}$ and Gaussian
regression gives the assertion on Wick monomials.

All coefficients in this section depend only on the ring and
time and are constant in longitude, including the quadratic
coefficients. For bounded continuous time profiles with strictly
positive quartics bounded away from zero use the line Wick
interaction \eqref{rl:interaction}, now integrated over an
interval $I$ of length $d$, and denote it by $V_I$. The cube
and mass terms may use any bounded continuous quadratic
coefficients at fixed rings. Write $U_I$ for the operator with
matrix elements
\[
 \langle F,U_I G\rangle
   =\E_{\rm line}[\overline{F(X_{\rm left})}\, e^{-V_I} G(X_{\rm right})].
\]
In particular $d=R\log(r_2/r_1)$ on the outward arc between
radii $r_1<r_2$. Angular index $n$ means the character
$\theta\mapsto e^{in\theta}$ under rotation of longitude.
These operators have positive kernels, compose on adjacent
intervals, and time reversal takes the adjoint. They intertwine
longitude rotations. We establish
\begin{equation}\label{tw:decay}
 \|U_I\text{ on angular index } n\|\le e^{-|n|d/R}\|U_I\|
                  \qquad(n\in\mathbb Z).
\end{equation}
The idea of using a second reflection in the presence of an
imaginary spatial shift comes from \cite[Section~VI]{JJM}.
We use repeated intervals with their adjoints, so no stationarity
of the interacting coefficients is needed.

\subsection{Operator construction at fixed rings}

First replace the time integral by a finite sum over distinct
interior times with positive time weights. Each multiplier $W_j$
is real, rotationally invariant, and factors as $F_j\Theta F_j$,
where $\Theta$ denotes reflection of longitude
$\theta\mapsto-\theta$ followed by complex conjugation, and $F_j$
is measurable from $0<\theta<\pi$. Indeed take the negative
exponential of the integral on this half. Both the half and full
multipliers belong to all finite $L^p(\mu_0)$. The proof of
Lemma~\ref{rl:limit} applies on a single time slice: the covariance
tail in longitude has $L^2$ norm $O(N^{-1/2})$ and the kernels
have bounded $L^6$ norms, also giving the same Wick approximation
error on either half. The lower bound on truncated polynomials
and the hypercontractive tail estimate there are unchanged.
For half measurability first integrate on a compact subinterval
of the half and regularize by smooth compactly supported
approximate identities in longitude. Wick order at their own
variances. The same covariance proof, using the two multipliers
in the cross covariance, gives the same $L^2$ limit as Fourier
truncation. Then exhaust the half by integrability of the
covariance powers.

The midpoint sums on partitions of mesh tending to zero
converge to the interval interaction in every finite $L^p$ of
the stationary line law. Indeed the polynomial integrands are
continuous into each such space by the uniform Wick approximation
and continuity of every finite list of Gaussian coordinates.
Their exponentials converge as well. Jensen gives for a sum
of interval weights $\Delta_j$ with $\sum_j\Delta_j=d$ and
integrands $V_j$ the bound
\[
       \E\exp(-p\textstyle\sum_j\Delta_j V_j)
          \le\sup_j\E\exp(-p d V_j)<\infty
\]
uniformly in the partitions, by the same fixed-ring tail
estimate. The argument also works for uniform piecewise constant
approximation of a continuous profile.

For precision on the operator topology, the joint endpoint
density $H_d$ of the free law relative to $\mu_0\otimes\mu_0$
belongs to $L^{2+\eta}$ for some $\eta>0$ at each $d>0$.
For a real normalized harmonic coordinate with correlation
$r=e^{-d\omega_{k,j}}$ across the gap, the likelihood of the
bivariate normal against the independent pair has $p$th moment
\[
            (1-r^2)^{(1-p)/2}(1-(p-1)^2 r^2)^{-1/2}
\]
for $(p-1)r<1$, by diagonalization. Choose $p>2$ using
$r\le e^{-d}$. The logarithms are $O_d(r^2)$ and their sum
is finite. The finite-coordinate density martingale thus gives
the joint density with the stated integrability. For a path
weight $W$ the kernel is $H_d\E[W\mid X_{\rm left},X_{\rm right}]$.
The squared Hilbert--Schmidt norm of a kernel difference is at most
\[
 \E_{\rm line}\big[ H_d(X_{\rm left},X_{\rm right}) |W-W'|^2\big]
\]
by conditional Jensen. The factor $H_d$ under this law is in
$L^{1+\eta}$. Thus the approximations converge in Hilbert--Schmidt
norm. Kernel composition follows from the free Markov property.
For positive total length, splitting in two gives trace class
and convergence in trace norm on using partitions respecting the split.

Sewing the two free halves of a period identifies the trace of
the interacting transfer with $\mathcal Z_P$ of
Section~\ref{rl:section} for that profile. In detail, give the
two endpoints joint density proportional to $H_{P/2}^2$ and use
two independent conditional free bridges. This is the free
periodic law by the scalar kernels, first for finitely many
coordinates, then by their product. The normalizer is
$\operatorname{Tr}P_P$ by composition. Each half has density
proportional to $H_{P/2}$ on its endpoints against the free
line restriction, so the preceding moment convergences carry
to both halves by H\"older. Composition of the weighted kernels
gives the claimed identity. For a constant profile the operators
form a symmetric semigroup, positive semidefinite by division
of an interval in half. It is strongly continuous at zero.
Indeed the norms are bounded for lengths in $[1,2]$ by the
preceding estimates, and $\|U_d\|^k=\|U_{kd}\|$ in this case.
Taking $kd\in[1,2]$ gives $\limsup_{d\downarrow0}\|U_d\|\le1$.
Weak convergence to identity on bounded functions follows by
free continuity and convergence of the weight to one in $L^1$.
Density and the norm bound give strong convergence.

\subsection{The imaginary shift}

It suffices to prove \eqref{tw:decay} for the finite products
of the free transitions and the multipliers $W_j$. Fix real
$|\kappa|<1$. On angular index $n$ replace every free gap $P_h$
by $P_h^\kappa=e^{\kappa h n/R}P_h$. These are selfadjoint
contractions: on first chaos
$\sqrt{1+k^2/R^2}-\kappa k/R\ge1-|\kappa|$, and indices add
on tensor products. Moreover $P_h^\kappa$ maps $L^2$ to some
$L^p$, $p>2$. Factor off the scalar contraction
$e^{-h(1-|\kappa|)}$ on first chaos and use Gaussian
hypercontractivity on its tensor powers, with the remaining
factor a contraction on $L^2$. Thus splitting each positive
gap in two and applying H\"older around every multiplier proves
boundedness of the product and continuity in some sufficiently
high finite $L^q$ norm for the multipliers. The twisted product
$K_\kappa$ for a finite product $K$ therefore equals
$e^{\kappa d n/R} K$ on mode $n$, first for bounded invariant
multipliers and then by truncation.

For a finite list of times take the joint functional defined by
inserting functions at these times with the twisted gaps between
them and constants at the ends. On polynomials it satisfies the
Gaussian Wick formula with the longitude differences shifted
by $i\kappa$ times the signed time difference divided by $R$,
up to the common orientation convention. Indeed for purely
imaginary $\kappa$ the gaps include ordinary rotations and the
identity is Gaussian regression. The polynomial matrix elements
continue holomorphically in $|\operatorname{Re}\kappa|<1$:
the free multipliers are locally bounded and holomorphic there
and multiplication by a fixed cylinder polynomial is bounded
between the relevant finite sums of chaoses. The covariance
series between distinct times converges for imaginary angular
differences of magnitude less than their time separation divided
by $R$. At equal times the covariance is unchanged. This proof
also permits the shift to be omitted on extra free intervals
at the ends, by using the cumulative signed shifts.

\paragraph{Meridional reflection.}
We verify positivity of the cross covariance between the two
halves after reflection. Fourier transform in time, with
frequency $\xi$, and set
\[
            A_\xi=[D^{-1/2}(\xi^2 I+B)D^{-1/2}]^{1/2}.
\]
For positive-half angles $\theta,\varphi$ the reflected kernel
is the inverse time Fourier transform of
\[
 D^{-1/2}
 \frac{e^{-(\theta+\varphi)A_\xi}
        +e^{-(2\pi-\theta-\varphi)A_\xi}}
      {2 A_\xi(I-e^{-2\pi A_\xi})}D^{-1/2}.
\]
This is the periodic Green kernel of
$-\partial_\theta^2+A_\xi^2$ conjugated by $D^{-1/2}$.
Replace $\theta+\varphi$ by $z_i+\overline{z_j}$, where
$z_i=\theta_i+i c_i$ and $c_i$ is the cumulative real shift
parameter at the time of point $i$. Either sign of the shift
works. Each eigencomponent gives two positive rank-one forms
on any finite list of labels, including the factor
$e^{i\xi(t_i-t_j)}$ and the corresponding ring components.
The integral converges on the open halves since
$A_\xi\ge\sqrt{\xi^2+1}\,I/\sqrt{\|D\|}$. It is the required
cross kernel: the real formulas agree by Fourier inversion,
and at distinct times agree by continuation on the common
strip. Indeed $|c_i-c_j|<|t_i-t_j|/R$ there. Equal times use
the unshifted formula.

The two same-half covariances are conjugate after reflection.
Hence the functional is reflection positive on positive-half
polynomials. Wick order within each half against its own
covariance. The remaining pairings are positive symmetric
tensor powers of the cross covariance. Inserting the factors
$F_j\Theta F_j$ preserves positivity and the corresponding
Cauchy--Schwarz inequality. For this step approximate $F_j$
in any prescribed finite $L^q$ by polynomials in smooth
positive-half smears, using finite projections and Gaussian
polynomial density. Pass by the multiplier continuity just proved.
Only the final weights need be rotation invariant to obtain
the mode identity.

\paragraph{Repeated intervals.}
Put $D_\kappa=K_\kappa^*K_\kappa$. For every integer $k\ge1$
use the list giving $D_\kappa^k$, alternating the original block
and its reverse. The gaps keep the same $\kappa$ under the adjoint
since they are selfadjoint and the interaction multipliers are
real. Add an untwisted free interval of length $b>0$ at either
end. For a polynomial $F$ in smooth positive-half tests insert
$\overline{F(X_{\rm left})}F(X_{\rm right})$ at the outer ends.
Applying meridional Cauchy--Schwarz against the constant and
putting $G=F\Theta F$ gives
\[
 |\langle P_b F,D_\kappa^k P_b F\rangle|^2
 \le \langle1,D_\kappa^k1\rangle
           \langle P_b G,D_\kappa^k P_b G\rangle
 \le \|K\|^{2k}\|D_\kappa\|^k\|P_b G\|_2^2 .
\]
Indeed $1$ has angular index zero, where the operator agrees
with the untwisted one.

The vectors $P_b F$ are dense in $\mathcal H$. A first-chaos
vector orthogonal to the propagated positive-half smears would
give a ring-valued function with Fourier coefficients
$e^{-b\Omega_k}(2\Omega_k)^{-1/2}v_k$, with $(v_k)$ square
summable, vanishing on the open half. This function is analytic
in longitude by exponential decay, so every $v_k$ vanishes.
Wick monomials give the symmetric tensor powers of the same
dense first-chaos subspace, proving density on all chaoses.
If $\|D_\kappa\|>\|K\|\sqrt{\|D_\kappa\|}$, choose a number
strictly in between and such a vector with nonzero spectral
projection strictly above that number. The matrix element
then grows relative to the upper bound as $k\to\infty$,
a contradiction. Thus $\|K_\kappa\|\le\|K\|$. Let $\kappa$
tend to either endpoint to get \eqref{tw:decay} for the finite
products and then pass in operator norm as above.
\section{The normalization on a reflected annulus}\label{pr:section}

Use a sphere of radius $R$, and set
\[
 L=R\log 5,\qquad T=2L,\qquad p(t)=\exp(\min(t,T-t)/R),
 \quad 0\le t\le T.
\]
Time on the outward arc is $t=R\log(r/R)$ in terms of Euclidean
radius $r$. The symbol $L$ in this section is a length. Use
the continuous longitude and time model on $n$ latitude rings.
Write $Z_{n,T}[a]$ for the trace integral on the circle with
quartic $\lambda a(t)$ and residual quadratic coefficient
$d_R(a(t))/2$ of Section~\ref{fp:section}, in the mass-one
line Wick prescription of Section~\ref{rl:section}. In particular
the cubic subtraction at each point uses the quartic there twice.
For a constant profile write $Z_{n,b}[\alpha]$ at period $b$.
In each case $Z$ is the normalized free loop expectation of
the exponential of minus the interaction, multiplied by the
free transfer trace, as in Lemma~\ref{rl:limit}.
All constants for estimates in $R$ may depend on the physical
coupling and mass, kept fixed.

\begin{lemma}\label{pr:change}
For all sufficiently large $R$,
\[
 \limsup_{n\to\infty}
 \left\{ \frac1T\int_0^T \log Z_{n,T}[p(s)]\,ds
                    -\log Z_{n,T}[p]\right\}\le C R^2 .
\]
Here $p(s)$ in brackets denotes one constant profile.
\end{lemma}
\begin{proof}
For this proof let $F_n[a]$ be $\log Z_{n,T}[a]$ with the
line scalar terms added, namely the integral of
$-12(\lambda a)^2 h_F+288(\lambda a)^3 t_F$ in the line row
notation of Section~\ref{tr:section}. At fixed rings these rows
are finite, since the line singularity in time and longitude is
logarithmic. Equivalently use the finite grids throughout this
comparison, with these rows computed on their infinite time
lines. At fixed rings the line rows converge by longitude
truncation as for the cube in Lemma~\ref{rl:limit}. For a fourth
row use Hausdorff--Young with exponent $4/3$, and for the triangle
use $L^4$ convergence on each edge and Cauchy--Schwarz on the
two integrated edges, with exponential tails in the time
differences. More explicitly, for the triangle the squared
kernels converge in row $L^2$ and $L^1$ and have the corresponding
column bounds, so one row $L^2$ pairing and the Schur estimate
suffice. The extra scalar terms cancel exactly in the displayed
average by time stationarity of the rows. The common free
normalization cancels as well.

Fix $1\le\alpha\le5$. Test the constant $\alpha$ against $p$,
but first replace it by
\[
 a(t)=p(t)+\chi(t)(\alpha-p(t)),
\]
where $\chi$ vanishes on collars about $0,L$ and equals one
off slightly larger collars. Choose all widths fixed in physical
units, large enough to leave the two exact flat charts and
buffers of \eqref{fpres:glue} around the support of the change,
and choose fixed smooth transitions. Thus $1\le a\le5$ and
$\int_0^T |a'|^2\,dt$, the Lipschitz norm and total variation
are uniformly bounded. By the collar estimate of
Section~\ref{cr:section},
\begin{equation}\label{pr:collar}
                   F_n[\alpha]\le F_n[a]+C R^2 .
\end{equation}
It suffices here and below that such estimates hold in the upper
limit in the meshes, uniformly for converging sequences of
$\alpha$. In particular a bound first on the time and longitude
grids passes to fixed $n$.

On the two common charts put $c=a/p$. The physical base has
$c=1$. In flat coordinates the quadratic coefficient after
conversion is exactly $d_\infty(c)/2$. Use the comparison of
Section~\ref{tr:section} for the difference $F_n[a]-F_n[p]$.
It gives, in the limit, the difference of the compact charted
graph log integrals in the local Euclidean convention, plus
\[
 \int_{\rm charts} p^3
       \big[S(K,E;k,b)\big]_{a=p}^{a=a(t)}\,dc_{\rm cyl},
 \qquad dc_{\rm cyl}=dt\,d\sigma_R .
\]
Here and below the bracket means evaluation at the test minus
evaluation at the physical base. In this use of transport the
bare exterior action on the Cartesian graph is fixed for both
laws. In particular the corresponding common residual from
\eqref{tr:residual} can change even outside the support of the
test, because its second vertex can lie inside. Keep that change
when applying Lemma~\ref{vac:lemma}. More precisely use the
matching construction for the base, imposing the exact cubic
mass throughout the flat buffers. Modify only the local cubic
integrand on the support of the test. Within the chart the
remainders then converge by the same matching formula with the
Lipschitz test, and away from the chart only an integral with
a fixed positive separation changes. All these comparisons are
at fixed $R$. To use the iterated continuous ring limit take
the auxiliary time and longitude grids sufficiently fine at
each $n$ to approximate the two pressure values with errors
tending to zero. The graph estimates apply along this diagonal.

By the flat gluing and reflection estimates of
Section~\ref{fpres:section}, the compact charted difference is
bounded above in the limit by
\[
 \int_{\rm charts}p^3[\Pi(c)-\Pi(1)]\,dc_{\rm cyl}+C R^2.
\]
Indeed the two auxiliary flat tori have side comparable to $R$
and the uniform error in their pressure per volume is $O(1/R)$.
Use Lemma~\ref{curv:cost} to replace $S(K,E)$ by $S(M,E)$ at
cost $O(R)$ over the two charts. The scaling formula
\eqref{fpres:scale} now gives
\[
 \limsup_{n\to\infty}\big(F_n[a]-F_n[p]\big)
       \le \int_0^T\int_{S_R^2}[\Pi(a(t))-\Pi(p(t))]\,d\sigma_R\,dt
                 +C R^2 .
\]
There is no integrand outside the charts since $a=p$ there.
The replacement of $a(t)$ by $\alpha$ on the right costs at
most $C R^2$ since the affected intervals have bounded length
and $\Pi$ is bounded on $[1,5]$.

Together with \eqref{pr:collar} this is a uniform upper limit
for $F_n[\alpha]-F_n[p]$ minus the last integral with $\alpha$
in place of $a(t)$. Indeed otherwise choose violating parameters
and extract a convergent subsequence in $[1,5]$. All the
fixed-volume limits just used hold on that subsequence, and
$\Pi$ is continuous. Average with $\alpha=p(s)$ over uniform $s$.
The leading integral cancels identically, proving the lemma.
\end{proof}

\begin{theorem}\label{pr:paired}
For each sufficiently large $R$ and all sufficiently large $n$
depending on $R$, the two arcs of the ring loop for $p$, run
in the same direction and restricted to radii between $1.9R$
and $3.1R$, admit a positive transfer representation with
the following properties.
\begin{enumerate}
\item The two endpoint vectors have $L^2$ norms at most one.
The total mass $z$ lies between $e^{-C R^2}$ and one.
Normalization gives the restriction of the loop law.
\item The intervening transfers on a pair of slices are
contractions intertwining rotations of the first factor. On
the character $\theta\mapsto e^{ij\theta}$, $j\in\mathbb Z$,
their norms over a gap of cylinder time $d=R\log(r_2/r_1)$
are at most $\exp(-|j|d/R)$.
\item One normalization works for every finite subdivision.
An insertion of a bounded measurable function of the paths on
an interval gives a kernel dominated in absolute value by its
supremum norm times the positive interval kernel. Thus the
full operator norm is at most that supremum norm. The angular
decay in item 2 applies to gaps without insertions.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $\pi_b(\alpha)=b^{-1}\log Z_{n,b}[\alpha]$ at fixed $n$.
For a subinterval $I$ of the rising arc, let $U_I$ denote the
unnormalized transfer, and put
\[
                W_I=\exp\left(-\int_I\pi_L(p(t))\,dt\right)U_I .
\]
For $0<|I|\le L$ the Schatten norm with exponent $L/|I|$
of $W_I$ is at most one. Indeed for a constant segment of
length $h$ the positive selfadjoint transfer has Schatten
norm with exponent $L/h$ exactly $\exp(h\pi_L)$ by the semigroup
property. Combine by Schatten H\"older and approximate the
profile by piecewise constants at fixed ring count. The kernel
convergence of the transfer construction gives the bound in
the limit by finite-rank compression. In particular the
operator norm is at most one. The angular estimate
\eqref{tw:decay} therefore gives the claimed bound for
$W_I\otimes W_I$ acting with rotations on the first factor.
All scalar normalizations multiply over subdivisions.
The positive kernel comes from the two line path measures
with their respective interaction weights as in
Section~\ref{tw:section}. Integrating an insertion against
the conditional path law given the endpoints proves the
domination, and the $L^2$ contraction of the positive kernel
then gives the norm bound. Before attaching the collar vectors,
the product path measure on a paired interval and the product
base measures on its endpoint slices are invariant under rotation
of the first factor. Indeed the coefficients are constant along
each longitude circle. We use no such symmetry of the collar
vectors, which may depend on the relative rotation.

The two omitted collars in the rising arc have respective lengths
$R\log 1.9$ and $R\log(5/3.1)$, both greater than $L/4$.
By reversing the second arc, the paired endpoint vectors are the
kernels of $W_I^*W_I$ or $W_I W_I^*$ for the two collar operators.
Their $L^2$ norms are the squares of the Schatten $4$-norms,
hence at most one. The total mass is the full loop integral
times the scalar normalization, so
\[
 -\log z=\frac1T\int_0^T 2\log Z_{n,L}[p(s)]\,ds
                   -\log Z_{n,T}[p].
\]
This is nonnegative by the contraction bounds. Since $T=2L$,
Theorem~\ref{fr:all} bounds its difference from the expression
in Lemma~\ref{pr:change} by $C R^2$ uniformly over the rings.
The lemma proves the result.
\end{proof}
\section{A signed angular estimate on thin slabs}\label{sl:section}

Use the first-copy observation law $Q$ of
Lemma~\ref{match:bulk} on the annulus of radii $1.9R,3.1R$
about a chosen center, using the corresponding placement of
the construction. Longitudes are measured about a chosen
axis through this center. We may place the rings by any
rigid motion, using this placement also for $Q$.
On observables write $U_\theta$ for evaluation on the field
rotated by $\theta$.

\begin{lemma}\label{sl:test}
Fix $R$ sufficiently large and a positive integer $N$. Use
radii from $2R$ through $3R$ at equal log increments
$\alpha=\log(3/2)/N$. Choose disjoint open spherical slabs in
the observation annulus, each containing the corresponding sphere
and leaving at least $\alpha/2$ in log radius between consecutive
slabs. Suppose a probability $P$ on the observations satisfies
$P\le e^H Q$. Let $f_j$, $0\le j\le N$, be bounded real measurable
functions of the respective slabs, with specified versions for
evaluation on the rotated observations as well. For example, a
trace function may be read by bulk recovery on the slab if this
recovery holds for $P$ and its rotated image. No trace recovery
under $Q$ is required. Then for all $t>0$
\begin{equation}\label{sl:sine}
 \sum_{j=0}^{N-1}
 \left|\E_P\sin\big(t(U_\alpha f_j-f_j)\big)\right|
 \le C\left(H+R^2+t^2\sum_{j=0}^{N-1}\E_P |f_{j+1}-f_j|^2\right).
\end{equation}
The constant depends only on the model parameters.
\end{lemma}

\begin{proof}
\emph{Slab states.}
Use Theorem~\ref{pr:paired} with the retained slabs as intervals
of physical time. The intervening gaps have length at least
$R\alpha/2$. The paired endpoint vectors at the outside of the first and last
slabs have norms at most one, by contracting the unused intervals.

We explain how to use the path on each slab as one state.
Write $W(x,y)$ for the normalized slab transfer with endpoint
base measures $\lambda,\nu$. Before end factors, the slab path
measure is
\[
           d\sigma=\lambda(dx)\,W(x,y)\,\nu(dy)\,B_{x,y}(d\omega)
\]
by disintegration, with $B_{x,y}$ the conditional bridge on the
remaining variables. The measures $\sigma,\lambda,\nu$ are
invariant under rotation of the first copy. For each fixed rotation
the bridge transforms with its endpoints, almost surely under the
joint endpoint law, by uniqueness of disintegration.
The path space may use the continuous paths of
the countable real Fourier coordinates of the free process, with
the interaction given by the measurable limits of the Wick integrals.
Set $q=\exp(1/(N+1))$. On $L^2(\lambda)\oplus L^2(\nu)$ let
$D$ have diagonal zero and off-diagonal blocks $W,W^*$, and put
\[
 (a,b)=\sum_{k\ge0} q^{-k}D^k(1,1),\qquad
                  d\sigma'=q^{-1}a(x)b(y)\,d\sigma .
\]
The series converges in $L^2$ since $\|D\|\le1$.
The invariant functions $a,b$ are at least one, and
$Wb\le qa$, $W^*a\le qb$. Thus $\sigma'$ has marginals at
most $a^2\lambda$ and $b^2\nu$. The maps
$u\mapsto u(x)/a(x)$ and $v\mapsto v(y)/b(y)$ into $L^2(\sigma')$
are contractions intertwining rotations.

For a transfer between consecutive slabs divide its kernel
$L(y,x')$ by $b(y)a'(x')$, with $a'$ from the next slab.
This composes the operator with the exit map on the left and
the adjoint of the next entrance map on the right, preserving
the norm bounds. Transform the exterior vectors by the respective
maps. Every $a,b$ cancels in the path integral. The mass is
multiplied by $q^{-(N+1)}=e^{-1}$. The finite base measures can
be normalized to probabilities by the unitary changes multiplying
each incident kernel leg or vector by the square root of the
respective mass. We thus have states $x_j$ on slabs with invariant
base probabilities $\lambda_j$ and measure
\begin{equation}\label{sl:chain}
 d\Lambda=A(x_0)\prod_{j=0}^{N-1} L_j(x_j,x_{j+1})\,
                B(x_N)\prod_{j=0}^N\lambda_j(dx_j),
 \qquad e^{-C R^2}\le z:=\Lambda(1)\le1 .
\end{equation}
Both endpoint norms are at most one, and $L_j$ has norm at
most $\exp(-|n|\alpha/2)$ on index $n$ for rotation of the
first copy. These bounds hold for all sufficiently many rings at each fixed large $R$.

\paragraph{Entropy of adjacent pairs.}
For a probability $P'\ll\Lambda/z$ with finite relative entropy,
write $p_j,p_{j,j+1}$ for the marginal and pair densities of
$P'$ in the respective base measures. On the support in measure
of each pair define
\[
 Z_j=\log\frac{\sqrt{p_j(x_j)}\,L_j(x_j,x_{j+1})\sqrt{p_{j+1}(x_{j+1})}}
                 {p_{j,j+1}(x_j,x_{j+1})},\qquad
 D_j=-\E_{P'} Z_j .
\]
Then $\E_{P'}e^{Z_j}\le1$ by contraction, so $D_j\ge0$.
Let $M$ be the Markov chain with the same initial and adjacent
pair laws as $P'$, using its one-step conditional probabilities.
Its density is the product of the pair densities divided by
the interior marginal densities where they are positive.
In particular $P'\ll M$. Multiplying the ratios gives
\begin{align*}
 \sum_j D_j
 &= D(P'\Vert\Lambda/z)-\log z-D(P'\Vert M)\\
 &\quad-\tfrac12D(p_0\lambda_0\Vert A^2\lambda_0)
          -\tfrac12D(p_N\lambda_N\Vert B^2\lambda_N)
 \le D(P'\Vert\Lambda/z)-\log z .
\end{align*}
All subtracted entropies are nonnegative since their reference
measures have mass at most one. Each pointwise log density ratio
of a probability to such a measure has integrable negative part,
as does $-Z_j$. Thus the assumed finite entropy
justifies the identity by integrating the pointwise sum. In
particular the tilted law itself need not be Markov.

Set $g_j=\sqrt{p_j}\exp(i t F_j)$ for bounded real observables
$F_j$ of the individual slabs. The real matrix element on the part with
positive pair density is $\E_{P'} e^{Z_j}\cos\theta_j$ with
$\theta_j=t(F_{j+1}-F_j)$. The contribution omitted has
absolute value at most $1-\E_{P'}e^{Z_j}\le D_j$, by applying
contraction to the two nonnegative amplitudes.
Use
$(e^{x/2}-1)^2\le e^x-1-x$,
$e^x\le 2+2(e^{x/2}-1)^2$ and
$1-\cos\theta\le\min(2,\theta^2/2)$. It follows that
\[
 1-\operatorname{Re}\langle g_j,L_j g_{j+1}\rangle
                      \le6D_j+\E_{P'}\theta_j^2 .
\]

\paragraph{Signed sines.}
Let $g=g_j$, $g'=g_{j+1}$ and $g_n^{\rm ang}$ denote the angular
projections of $g$. Rotation acts on the first copy alone.
This circle action is unitary and strongly continuous in the
invariant slab base measure. This holds first on bounded continuous
cylinders in the Fourier coordinates of the paths and then by density.
The mode bound and $2uv\le u^2+v^2$ imply
\[
 1-\operatorname{Re}\langle g,L_jg'\rangle
 \ge \tfrac12\sum_{n\in\mathbb Z}
     (1-e^{-\alpha |n|/2})\|g_n^{\rm ang}\|_2^2 .
\]
Pointwise projection of $g$ onto the real line perpendicular
to the unit complex number $\exp(i t U_\alpha F_j)$ gives
\[
 p_j\sin^2\!\big(t(U_\alpha F_j-F_j)\big)\le |g-U_\alpha g|^2 .
\]
The reverse triangle inequality gives
$|\sqrt{p_j}-U_\alpha\sqrt{p_j}|\le |g-U_\alpha g|$.
Subtract the imaginary part of $\langle g,U_\alpha g\rangle$
from the sine expectation. The remainder is the integral of
$\sqrt{p_j}(\sqrt{p_j}-U_\alpha\sqrt{p_j})\sin(t(U_\alpha F_j-F_j))$
in the slab base measure. By Cauchy--Schwarz,
\begin{align}
 \left|\E_{P'}\sin\big(t(U_\alpha F_j-F_j)\big)\right|
 &\le |\operatorname{Im}\langle g,U_\alpha g\rangle|+\|g-U_\alpha g\|_2^2
      \notag\\
 &\le C_0(1-\operatorname{Re}\langle g,L_jg'\rangle),
                 \qquad C_0=\frac{10}{1-e^{-1/2}} .\label{sl:angular}
\end{align}
Indeed $|\sin u|+|1-e^{iu}|^2\le 5\min(|u|,1)$ and
$1-e^{-|u|/2}\ge(1-e^{-1/2})\min(|u|,1)$.
Summing gives the upper bound
\[
 C_0\left(6 D(P'\Vert\Lambda/z)-6\log z+
             t^2\sum_{j=0}^{N-1}\E_{P'}|F_{j+1}-F_j|^2\right).
\]

\paragraph{Use of weak convergence.}
Under $\Lambda/z$ the first-copy observations in physical units
converge on finite lists of smooth bulk smears to the restriction
of $Q$, by Theorem~\ref{match:theorem}. These projections commute
with rotation: the factors changing the field and volume are radial,
and the latitude cells do not change under a longitude rotation.
For instance use latitude cell averages of the spatial test
and integrate in longitude and time. Approximate $f_j$ by bounded
continuous cylinders $F_j$ on the respective open slabs, in $L^2$
of the sum of the original and rotated $P$ marginal laws.
They can have the same supremum bounds, by approximation on finite
projections and then in the generated sigma field. This
approximates both the sine expectations and the squared increments
to arbitrary accuracy for fixed $N,t$.

Approximate the density of $P$ on these joint observations relative
to $Q$ in $L^1(Q)$ by a nonnegative continuous cylinder bounded
by $e^H$. Tilt $\Lambda/z$ by the same cylinder on the projected
first copy and normalize to a probability $P'$. By choosing the
density approximation sufficiently accurate and then the ring
count sufficiently large the normalizer is at least $1/2$, so
$D(P'\Vert\Lambda/z)\le H+\log 2$. All the chosen tests,
including the rotated ones, involve just a finite list of continuous
bulk observations. Thus their expectations under $P'$ can be made
arbitrarily close to the desired ones under $P$. By
\eqref{sl:chain}, $-\log z\le C R^2$. Removing the approximation
errors gives \eqref{sl:sine}. In particular no rate of convergence
uniform in the number of slabs or in $t$ has been used.
\end{proof}
\section{Quantitative translation stability in a finite ball}\label{qt:section}

Fix $\lambda>0$, $\mu\in\R$ and zero external field.
Write $B_s$ for the open ball of radius $s$ about the origin.
Let $P$ be a law of the field on $B_H$ which is locally normal
on every strictly interior chart. Suppose that for each ball
$D$ compactly contained there the conditional law in $D$ given
the field on $B_H\setminus\overline D$ is the common kernel
of \cite[Proposition~5.1]{G} evaluated at the trace. Local
normality means absolute continuity relative to an enclosing
reference torus. We require the conditional equations as well.
In particular a restriction of a whole-space Gibbs solution
satisfies these hypotheses, by the tower property and one-sided
trace recovery.

For a unit vector $v$ denote by $D_v F$ the derivative of the
observable $F$ along translation of the field by $v$.
We first take real bounded observables supported strictly inside
$B_r$, smooth under Euclidean motions, with uniformly bounded
first and second motion derivatives near the identity. It suffices
to use convolutions of bounded continuous cylinders with smooth
compactly supported densities on the motion group, with all
supports strictly interior. The bounds will be independent of
the derivative norms.

\begin{theorem}\label{qt:bound}
Under the preceding hypotheses, there are constants $C,r_0\ge1$
depending only on the model parameters such that, for every unit vector $v$, every
observable $F$ as above, $r\ge r_0$ and $H\ge64r$,
\begin{equation}\label{qt:gradient}
 |\E_P D_v F|^2\le \frac{C}{\log(H/r)}\operatorname{Var}_P F .
\end{equation}
For every $r>0$ and $h\in\R^3$, put $s=\max(r_0,r+|h|+1)$.
When $H\ge64s$,
the restrictions to $B_r$ of $P$ and of its translate by $h$
have total variation distance at most
\begin{equation}\label{qt:tv}
                      \frac{C |h|}{\sqrt{\log(H/s)}} .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Comparison for the finite ball.}
Let $2r\le R\le H/8$ be dyadic. On $B_{5R}$ we have
$P\le e^{cR^2}P^+$ with $P^+$ the greatest whole-space solution.
To see this take a reference torus of power-of-two side at least
$64R$ and comparable to $R$. In its continuum law, the joint
law of the field in $B_{5R}$ and in the collar
$7R<|x|<7R+1/4$ is bounded by $e^{cR^2}$ times the product
of the two marginals. Indeed the collar has a cover by $O(R^2)$
cubes of fixed side $w\le1/4$ at maximum-norm distance at least
$w$ from $B_{5R}$. Use \cite[Proposition~2.2]{G} on the fully
cut torus with the collar as $U$ and the inner ball as $V$,
undo the cut at
fixed $R$ by \cite[Lemma~2.1]{G} and pass to bounded continuous
cylinder tests by \cite[Proposition~3.2]{G}. The measure bound
follows on finite projections and then on the generated sigma
fields. The trace on $\partial B_{7R}$ is measurable from that
collar by \cite[Lemma~3.3]{G}. Push the product bound forward
by this trace map. Under the torus law, conditioning on the trace
gives the restriction of the common kernel to $B_{5R}$, by
\cite[Proposition~5.1]{G} and the tower property. Disintegrate
on a countable generating algebra of inner events and extend
by monotone classes. For almost every reference trace the kernel
therefore gives a law dominated by $e^{cR^2}$ times the inner
torus marginal. Since $7R+1/4<H$, the exceptional trace set
is also null under $P$ by local normality on the collar, local
equivalence of reference tori and one-sided recovery. Average
the conditional equation under $P$ for $B_{7R}$, and bound
the torus marginal by Lemma~\ref{lem:area} for $P^+$.

For any center $a$ with $|a|\le R$, the observation annulus
about $a$ lies in $B_{5R}$. Apply Lemma~\ref{match:bulk} to
the whole-space state $P^+$ there. The two comparisons give
$P\le e^{c'R^2} Q$ on that annulus uniformly in $a,H,P$, where
$Q$ is the corresponding placed observation law. This argument
requires no extension of $P$ to a whole-space Gibbs law.

\emph{Reverse martingale.}
Choose orthonormal axes with $e_2=v$ and take the rotation axis
parallel to $e_3$ through $a=R e_1$ or $-R e_1$.
For radii $\rho_j$ from $2R$ through $3R$ in $N$ equal log steps
$\alpha=\log(3/2)/N$, put
\[
 f_j=\E_P[F\mid \text{open exterior of } B(a,\rho_j)
                                   \text{ in }B_H],\qquad
 J(u)=\operatorname{Var}_P\big(\E_P[F\mid
                           B_H\setminus\overline B_u]\big).
\]
In the last conditioning we mean the field on the indicated set.
By the common kernel $f_j$ depends only on the trace. At this
fixed scale $B_R\subset B(a,\rho_j)\subset B_{4R}$. Orthogonal
projection in the decreasing exterior sigma fields therefore gives
\[
 \sum_{j=0}^{N-1}\E_P|f_{j+1}-f_j|^2\le J(R)-J(4R)=:\Delta_R .
\]
Write $U_\theta$ for evaluation on the field rotated by
$\theta$ about the chosen axis, taking the direction from
$e_1$ toward $e_2$. Write $L_a$ for its derivative at zero.
By Lemma~\ref{cov:lemma} and the conditional equation,
$U_\theta f_j$ is the conditional expectation of $U_\theta F$
given the same exterior, almost surely for each fixed $\theta$.
Indeed take the kernel version on each trace. Its exceptional set
for this rotation has measure zero under the local reference,
hence under $P$. Use the one-sided approximations of
\cite[Lemma~3.3]{G} inside each slab, in the original law and
its image under the fixed rotation. Local normality and equivalence
of the transported reference laws give common measurable versions
there, using a common almost surely converging subsequence of the
countably many determining coordinates. The whole rotated support
of $F$ stays strictly inside the ball of conditioning.
For fixed $R,t>0$, uniformly over the partition indices,
\begin{equation}\label{qt:sine}
 \E_P\sin\big(t(U_\alpha f_j-f_j)\big)
   = t\alpha\,\E_P L_a F+O_{R,t,F}(\alpha^2).
\end{equation}
Indeed the increment is bounded in absolute value by
$c_{R,F}\alpha$ and its expectation equals
$\E_P(U_\alpha F-F)$. The expansion uses no derivative of $P$.

\emph{Passage and optimization.}
At fixed $R,N,t$ apply Lemma~\ref{sl:test} with the two choices
of center separately. The observation annuli lie inside $B_{5R}$,
so the domination cost above is at most $cR^2$ in the logarithm. This is the
number called $H$ in that lemma, not the radius of the ball.
The slab widths can be chosen positive, leaving half of each
log gap available. Equation~\eqref{sl:sine} gives
\[
 \sum_{j=0}^{N-1}
  \left|\E_P\sin\big(t(U_\alpha f_j-f_j)\big)\right|
                   \le c(R^2+t^2\Delta_R).
\]
All limits in the regularization in this inequality precede
the limit in the number of gaps. Now let $N\to\infty$ at fixed $R,t,F$.
By \eqref{qt:sine} the
left side tends to $t\log(3/2)|\E_P L_a F|$.
If $O_\theta$ denotes the rotation at zero, the rotation about
$a$ is $x\mapsto O_\theta x+(I-O_\theta)a$. Hence the generators
at the two centers are $L_0\mp R D_v$. Their difference is
$-2R D_v$.
Hence
\[
             tR\,|\E_P D_v F|\le c(R^2+t^2\Delta_R)
                              \qquad(t>0).
\]
For $\Delta_R>0$ take $t=R/\sqrt{\Delta_R}$. For $\Delta_R=0$
let $t\to\infty$. In either case
$|\E_P D_v F|^2\le c\Delta_R$ with no dependence on the motion
derivative bounds of $F$. Sum over the dyadic radii above.
Their count is at least $c'\log(H/r)$. The fixed-origin
variances telescope in the two dyadic parity classes, giving
$\sum_R\Delta_R\le2\operatorname{Var}_P F$. This proves
\eqref{qt:gradient}.

Finally start with a continuous cylinder of modulus at most one
in $B_r$. Convolve with a smooth motion density supported
sufficiently near the identity to increase the support radius
by less than one. The convolved test and its fixed translates
have bounded motion derivatives by moving the derivatives onto
the density in the group integral. Integrate \eqref{qt:gradient} along the segment
of translations from zero to $h$, using the common enclosing
radius $s$ in \eqref{qt:tv} and variance at most one.
An approximate identity and bounded convergence give the same
bound for the original cylinder. Bounded continuous cylinders
determine total variation here, by regularity on finite
projections and approximation in the sigma field generated by
a countable list of smears. This proves \eqref{qt:tv}.
\end{proof}

For a whole-space Gibbs solution one may let $H\to\infty$ at
fixed $r,h$. Thus the quantitative estimate alone implies
translation invariance.
\section{Proof of the classification}
\begin{proof}[Proof of Theorem~\ref{main:theorem}]
Fix $\lambda>0$, $\mu<\mu_c$ and zero external field.
Let $P\in\G$. For any observation radius $r\ge r_0$ and
translation $h$, apply Theorem~\ref{qt:bound} to the restriction
of $P$ to $B_H$. With $r,h$ fixed, let $H\to\infty$ in
\eqref{qt:tv}. The laws of the original and translated fields
on $B_r$ agree. These balls exhaust $\R^3$, so $P$ is translation
invariant. Theorem~\ref{ti:theorem} places it on the stated
segment. Lemma~\ref{cov:lemma} fixes both endpoints under each
Euclidean isometry, and thus every point of the segment.
Conversely the conditional equations and local normality
persist under convex mixtures. By \cite[Theorem~7.1 and
Proposition~8.1]{G} the means of $P^+$ and $P^-$ are nonzero
and opposite, so the expectation of any smear of integral one
determines the mixture weight.
\end{proof}
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}